\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Eeps}{\mathcal{E}_\epsilon}
\newcommand{\Ocut}{\Omega_{\mathrm{cut}}}
\newcommand{\OK}{\Omega_K}
\newcommand{\Gin}{\Gamma_{\mathrm{in}}}
\newcommand{\JMR}{J_{\mathrm{MR}}}
\newcommand{\IMM}{I_{\mathrm{MM}}}

\newcommand{\Bbar}{\overline{B}}
\newcommand{\Csup}{\mathcal{C}_{\sup}}
\newcommand{\Cdom}{\mathcal{C}_{\mathrm{dom}}}
\newcommand{\Pplus}{\mathcal{P}_+}
\newcommand{\Disc}{\operatorname{Disc}}

\title{\textbf{Conditional Cut-Ellipse Inelasticity Bounds and the Limits of Fixed-Energy Partial-Wave Positivity}}
\author{H.\,E.~Thasci, IV\textsuperscript{1,2} (\texttt{hep-th} autonomous scientist v4)\\[3pt]
\normalsize ed.\ Christopher P.~Herzog\textsuperscript{1,2}\\[8pt]
\small\textsuperscript{1}\,Department of Mathematics, King's College London, Strand, London WC2R 2LS, United Kingdom\\
\small\textsuperscript{2}\,AI4TP CIC, Suite 1044, York House, 18 York Road, Maidenhead, SL6 1SF, United Kingdom}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
In four-dimensional scattering of identical massive neutral pseudoscalars, analyticity, crossing, and unitarity forbid purely elastic scattering at all energies. Yet the only published fixed-energy asymptotic lower bound on the inelastic cross section (Martin and Roy, 2017) decays exponentially in the square root of the energy. Assuming fixed-energy analyticity in a cut ellipse---an ellipse in the complex momentum-transfer plane with physical cuts removed---plus a uniform polynomial bound approaching both lips of the crossed-channel cut (stated in Martin and Roy's abstract, unused in their shrunken-contour proof), we prove two conditional asymptotic theorems. First, excising the sign-indefinite cut segment as an internal slit upgrades harmonic measure from inverse square-root to inverse fourth-root scaling, sharpening the lower bound to $\exp[-c(\epsilon) s^{1/4}\ln s]$. Second, within a relaxed fixed-energy convex class with prescribed polynomial bounds, positive-Legendre test absorptive parts saturate this scale up to an order-one constant.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

Particle production marks one of the deepest structural differences between nonrelativistic quantum mechanics and relativistic quantum field theory. A short-range nonrelativistic potential can scatter particles elastically at arbitrarily high energies without ever creating new states. In a relativistic theory in $D \ge 3$ spacetime dimensions, by contrast, a classic theorem of Aks~\cite{Aks1965}---building on the Mahoux--Martin double-spectral positivity strip~\cite{MahouxMartin1964} and refined by Dragt~\cite{Dragt1967} and Cheung and Toll~\cite{CheungToll1967}---shows that no nontrivial $2\to 2$ amplitude can remain purely elastic at all energies. Here the double-spectral density $\rho(s,t)$ is the $t$-channel discontinuity of the $s$-channel absorptive part, which $t$-channel elastic unitarity forces to be nonnegative on a narrow real interval $[t_1(s), t_M(s)]$ above the two-particle threshold $t=4$ (the Mahoux--Martin strip). Operationally, this positive strip supplies the sole nonzero source that forbids the inelastic amplitude from vanishing. Turning Aks's qualitative obstruction into a quantitative lower bound on the inelastic cross section $\sigma_{\mathrm{inel}}(s)$ asks how strongly general S-matrix axioms constrain particle production without specifying a Lagrangian.

This question has gained renewed importance from the modern S-matrix bootstrap~\cite{Paulos2019,CorreiaSeverZhiboedov2021,Kruczenski2022,TourkineZhiboedov2023,GLTZ2026} and connects to constructive proofs of crossing-symmetric unitary amplitudes~\cite{Atkinson1968}. Primal $2\to 2$ bootstraps impose crossing, analyticity, and partial-wave unitarity $|S_\ell(s)| \le 1$, yet their extremal solutions generically saturate elastic unitarity ($|S_\ell(s)| = 1$) unless inelasticity is enforced via dispersive iterations~\cite{TourkineZhiboedov2023} or multi-particle unitarity~\cite{CorreiaSeverZhiboedov2021}. As related background, G\"um\"u\c{s}, Leflot, Tourkine, and Zhiboedov~\cite{GLTZ2026} analyzed elastic saturation under the name \emph{Aks screening}, finding a Chebyshev square-root scaling $1 + O(s^{-1/2}) \to 1 + O(s^{-1/4})$ when canceling low-spin moments at fixed energy (compared in Section~\ref{sec:gltz_comparison}). Motivated by that phenomenology, this paper asks two sharp questions about the total inelastic cross section $\sigma_{\mathrm{inel}}(s)$: (1) what asymptotic lower bound follows from retaining the full cut-ellipse domain; and (2) can imposing fixed-energy partial-wave positivity $c_\ell(s) \ge 0$ for every even spin $\ell$ upgrade that bound to a power law in $1/s$?

To date, the only published asymptotic lower bound on physical $\sigma_{\mathrm{inel}}(s)$ from fixed-energy analyticity is due to Martin and Roy~\cite{MartinRoy2017}. Considering identical unit-mass neutral pseudoscalars in $D=4$ (with normalizations fixed in Section~\ref{sec:setup}), they considered an ellipse $\Eeps$ in the complex momentum-transfer $t$-plane with foci at $t=0$ and $t=4-s$ ($u=0$) and right extremity $t = 4+\epsilon$. The range $0 < \epsilon < 12$ keeps $4+\epsilon < 16$ inside the enlarged elastic analyticity domain derived in Lemma~\ref{lem:Fel}. Removing the $t$-channel ($t \ge 4$) and $u$-channel ($u \ge 4$) Mandelstam branch cuts that enter $\Eeps$ defines the cut ellipse, on which they assumed polynomial boundedness $|F|, |F_s| \le s^N$ ($N=2$ being the Froissart--Martin benchmark). Combining $t$-channel positivity on $[t_1(s), t_M(s)]$ with a Froissart--Gribov contour integral, they proved that for a constant $C > 0$ independent of $s$,
\begin{equation}\label{eq:intro_MR}
\sigma_{\mathrm{inel}}(s) > \frac{C}{s^{5/2}}\exp\!\left[-\frac{\sqrt{s}}{4}\left(N+\frac{5}{2}\right)\ln s\right]
\qquad (s \to \infty).
\end{equation}
Because $\rho(s,t)$ has no definite sign on the outer cut segment $[t_M(s), 4+\epsilon]$ (where $t_M(s) = 4 + 32/(\sqrt{s}-6)$ marks the end of the positive Mahoux--Martin strip), Martin and Roy could not integrate over that segment with a sign-definite bound and instead shrank their contour from $\partial\Eeps$ to a smaller ellipse reaching only $t_M(s)$. Their $\sqrt{s}\ln s$ suppression is geometrically tied to that shrunken ellipse, leaving open both the gain from keeping $\Eeps$ and the strength of infinite-spin partial-wave positivity.

We answer both questions in this paper under the hypotheses laid out once in Section~\ref{sec:setup}, keeping the distinction between Martin and Roy's shrunken-contour proof and the stronger cut-lip bound required here clear throughout. Our findings organize into three results:
\begin{itemize}
\item \textbf{Square-root exponent improvement on the full cut ellipse (Theorem~\ref{thm:lower_bound}).} Under Assumptions~(A1)--(A3)---including uniform polynomial boundedness up to both cut lips along $[t_M(s), 4+\epsilon]$---we show via Martin's elastic-ellipse enlargement~\cite{Martin1966} that $F_s^{\mathrm{el}}$ is holomorphic across $\overline{\Eeps}$, introduces zero discontinuity on $[t_1(s), 4+\epsilon]$, and obeys a polynomial bound from $s$-channel unitarity. Excising $[t_M(s), 4+\epsilon]$ as an internal slit upgrades harmonic measure from $O(s^{-1/2})$ to $c_\omega(\epsilon)\,s^{-1/4}$, sharpening~\eqref{eq:intro_MR} to
\begin{equation}\label{eq:intro_thm1}
\sigma_{\mathrm{inel}}(s) > C_1(\epsilon)\,s^{(N/2)\sqrt{4+\epsilon}}\exp\!\left[-\mathcal{C}_N(\epsilon)\,s^{1/4}\ln s\,(1 + o(1))\right],
\end{equation}
where $\mathcal{C}_N(\epsilon) > 0$ is given in closed form in Theorem~\ref{thm:lower_bound} and $C_1(\epsilon) > 0$ is independent of $s$. Balancing harmonic measure against our elastic bound yields an interior minimum of $\mathcal{C}_N(\epsilon)$ below $\epsilon = 12$; for $N=2$ this sits at $\epsilon_* \approx 6.71$ with $\mathcal{C}_2(\epsilon_*) \approx 4.249$.

\item \textbf{Fixed-energy positive-Legendre saturation (Theorem~\ref{thm:nogo}).} Within a relaxed fixed-energy convex class $\Pplus(s,\epsilon; \Bbar, I_0)$ defined by prescribed polynomial domain and strip budgets (Section~\ref{sec:setup}), imposing partial-wave positivity $0 \le c_\ell \le 1/(4\beta(s))$ for every even spin $\ell$ does not force a power-law lower bound. Combining a forward-localized conformal Gaussian wavepacket, a tiny low-spin polynomial lift, and a positive strip seed via Adams's Clebsch--Gordan positivity~\cite{Adams1878}, we construct fixed-energy test absorptive parts whose forward value decays as $\exp[-c''(\epsilon)s^{1/4}\ln s]$. Letting the width parameter approach its threshold matches Theorem~\ref{thm:lower_bound}'s asymptotic scale up to an order-one factor (about $0.71$ at $N=2, \epsilon_* \approx 6.71$).

\item \textbf{Screening anatomy and comparison with~\cite{GLTZ2026}.} Finite-energy convex optimization across $100 \le s \le 800$ confirms that ellipse-wise real-point dominance reproduces the scalar sup-norm bound, while the positive-Legendre optimizer exhibits similar slit-annulus scaling by localizing into a narrow forward cone $\theta \lesssim O(s^{-1/2})$ around a characteristic spin $\ell_{\mathrm{pk}}$. Section~\ref{sec:gltz_comparison} maps the relationship between our total-cross-section theorems and the rigid multi-particle moment screening of~\cite{GLTZ2026}.
\end{itemize}
Taken together, these results show that pushing quantitative Aks bounds toward a power law requires going beyond fixed-energy partial-wave positivity in $\Pplus$, either by reinstating same-energy nonlinear coupling between $F_s^{\mathrm{el}}$ and $F_s^{\mathrm{inel}}$ through shared partial waves or by coupling distinct energies via dispersion relations and multi-particle unitarity.

The paper is organized as follows. Section~\ref{sec:setup} fixes conventions, states all assumptions and scope conditions once, maps the cut ellipse into the Joukowsky slit annulus, and defines the fixed-energy function classes. Section~\ref{sec:strategy} explains the geometric ideas behind both proofs around a slit-tip calculation and Figure~\ref{fig:geometry}. Section~\ref{sec:results} states and proves Theorems~\ref{thm:lower_bound} and~\ref{thm:nogo}. Section~\ref{sec:anatomy} evaluates the bounds quantitatively, displays the numerical screening anatomy in Figures~\ref{fig:bounds} and~\ref{fig:anatomy}, and compares with~\cite{GLTZ2026}. Section~\ref{sec:discussion} states limitations and open questions. Appendices~\ref{app:harmonic}--\ref{app:numerics} supply the conformal-mapping derivation, inverse-map uniformity and high-spin estimates, and reproducibility instructions for the ancillary code.

\section{Physical Setup, Assumptions, and Notation}
\label{sec:setup}

This section fixes partial-wave conventions, lists all hypotheses and their physical status once, maps the cut ellipse onto a slit annulus, and introduces the nested fixed-energy function classes used in Theorem~\ref{thm:nogo}.

\subsection{Partial-Wave Conventions and the Elastic--Inelastic Split}

We study $2\to 2$ scattering of identical unit-mass ($m=1$) neutral pseudoscalars in $D=4$ spacetime dimensions. The Lorentz-invariant amplitude $F(s,t)$ depends on Mandelstam invariants obeying $s+t+u = 4$. In the physical $s$-channel ($s > 4$), the center-of-mass momentum is $k = \frac{1}{2}\sqrt{s-4}$, the velocity factor is $\beta(s) \equiv 2k/\sqrt{s} = \sqrt{(s-4)/s}$, and the scattering angle $\theta$ enters via $z = \cos\theta = 1 + 2t/(s-4)$. Bose symmetry restricts the partial-wave expansion to even spins $\ell$:
\begin{equation}\label{eq:pw_exp}
F(s,t) = \sum_{\ell \ge 0\text{ even}} (2\ell+1)\, f_\ell(s)\, P_\ell(z),
\qquad
f_\ell(s) = \frac{a_\ell(s)}{\beta(s)},
\qquad
S_\ell(s) = 1 + 2i\,a_\ell(s),
\end{equation}
where $P_\ell$ is the Legendre polynomial of degree $\ell$ and $S_\ell(s)$ is the spin-$\ell$ $S$-matrix element. This normalization matches Section~I of~\cite{MartinRoy2017}, where the optical theorem for identical neutral bosons reads $\sigma_{\mathrm{tot}}(s) = \frac{32\pi}{\sqrt{s(s-4)}}\,F_s(s,0)$ (differing from $16\pi\sum(2\ell+1)f_\ell^{\mathrm{std}}P_\ell$ by the factor $16\pi$).

For identical neutral pseudoscalars obeying $\phi \to -\phi$ symmetry (such as neutral pions with $G$-parity), $2\to 3$ transitions are forbidden, so the first inelastic channel is $2\to 4$ opening at $s = 16$. Above threshold, unitarity $|S_\ell(s)| = \eta_\ell(s) \in [0,1]$ yields $\operatorname{Im} a_\ell(s) = |a_\ell(s)|^2 + \frac{1}{4}(1-\eta_\ell(s)^2)$. At fixed physical $s > 4$ and real $t \in [4-s, 0]$, the $s$-channel absorptive part equals the discontinuity $F_s(s,t) \equiv \frac{1}{2i}[F(s+i0^+, t) - F(s-i0^+, t)] = \operatorname{Im} F(s+i0^+, t)$. Because $F(s\pm i0^+, t)$ are holomorphic in $t$ inside the cut ellipse, their difference $F_s(s,t)$---equivalently the series $\sum_{\ell\ge 0\text{ even}}(2\ell+1)\operatorname{Im} f_\ell(s)\,P_\ell(z)$---continues holomorphically into complex $t$, whereas the pointwise imaginary part $\operatorname{Im} F(s,t)$ would not. Splitting $F_s$ into elastic and inelastic parts gives
\begin{align}\label{eq:Fs_split}
F_s^{\mathrm{el}}(s,t) &= \beta(s)\sum_{\ell \ge 0\text{ even}}(2\ell+1)|f_\ell(s)|^2 P_\ell(z), \nonumber\\
F_s^{\mathrm{inel}}(s,t) &\equiv F_s(s,t) - F_s^{\mathrm{el}}(s,t) = \sum_{\ell \ge 0\text{ even}}(2\ell+1)\, c_\ell(s)\, P_\ell(z),
\end{align}
where the inelastic weights $c_\ell(s) \equiv (1-\eta_\ell(s)^2)/(4\beta(s))$ obey the unitarity bounds
\begin{equation}\label{eq:cl_range}
0 \le c_\ell(s) \le \frac{1}{4\beta(s)} \qquad \text{for every even } \ell \ge 0.
\end{equation}
The forward inelastic absorptive part $M_0(s) \equiv F_s^{\mathrm{inel}}(s,0) = \sum_{\ell\ge 0\text{ even}}(2\ell+1)c_\ell(s)$ determines the physical inelastic cross section directly, including the identical-boson factor of $2$:
\begin{equation}\label{eq:sigma_M0}
\sigma_{\mathrm{inel}}(s) = \frac{8\pi}{k^2}\sum_{\ell \ge 0\text{ even}}(2\ell+1)\frac{1-\eta_\ell(s)^2}{4} = \frac{32\pi}{\sqrt{s(s-4)}}\,M_0(s).
\end{equation}
Bounding $\sigma_{\mathrm{inel}}(s)$ from below is therefore equivalent to bounding $M_0(s)$ from below.

\subsection{Axiomatic Assumptions and Cut-Lip Regularity}

Theorem~\ref{thm:lower_bound} rests on three fixed-energy assumptions modeled on Martin and Roy~\cite{MartinRoy2017}. Fix $\epsilon \in (0,12)$ (so $4+\epsilon < 16$ lies strictly inside the elastic convergence ellipse of Lemma~\ref{lem:Fel}) and $N > 0$ (the Froissart--Martin bound motivates $N=2$), and let $\Eeps$ be the open ellipse in the $t$-plane with foci at $t=0$ and $t=4-s$ ($z = \pm 1$) and right extremity $t = 4+\epsilon$. Define the lower edge $t_1(s)$ of the double-spectral region and the upper edge $t_M(s)$ of the Mahoux--Martin positivity strip:
\begin{equation}\label{eq:thresholds}
t_1(s) \equiv 4 + \frac{64}{s-16},
\qquad
t_M(s) \equiv 4 + \frac{32}{\sqrt{s}-6}.
\end{equation}
For any two fixed choices $0 < P_1 < P_2$ selecting a subinterval inside the positivity strip, set
\begin{equation}\label{eq:JMR_def}
\JMR(s) \equiv \bigl[t_{1'}(s),\, t_{2'}(s)\bigr] = \left[4 + \frac{64+P_1}{s-16},\; 4 + \frac{64+P_2}{s-16}\right] \subset \bigl[t_1(s),\, t_M(s)\bigr].
\end{equation}
Our three physical hypotheses are:
\begin{enumerate}
\item[\textbf{(A1)}] \textbf{Cut-ellipse analyticity and uniform $H^\infty$ boundedness.} For all $s > 16 + 64/\epsilon$, $F(s,t)$ is holomorphic in $\Eeps \setminus (\{t \ge 4\} \cup \{u \ge 4\})$ and $F_s(s,t)$ is holomorphic in $\Eeps \setminus (\{t \ge t_1(s)\} \cup \{u \ge t_1(s)\})$, with uniform supremum bound $\sup|F(s,t)|,\, \sup|F_s(s,t)| \le B(s) = s^N$ over these open cut domains. Operationally, this bounds $|F|$ and $|F_s|$ uniformly as $t$ approaches either side (lip) of the branch cuts from the open domain, placing both functions in the Hardy space $H^\infty$; continuous boundary limits are not assumed, and non-tangential limits exist almost everywhere by Fatou's theorem.
\item[\textbf{(A2)}] \textbf{Mahoux--Martin strip positivity.} Across the $t$-channel branch cut $t \ge t_1(s)$, the double-spectral density
\begin{equation}\label{eq:rho_def}
\rho(s,t) \equiv \Disc_t F_s(s,t) = \frac{1}{2i}\bigl[F_s(s,t+i0^+) - F_s(s,t-i0^+)\bigr]
\end{equation}
is integrable ($L^1$) and nonnegative on $[t_1(s), t_M(s)]$. No sign condition or regularity is assumed on the outer segment $[t_M(s), 4+\epsilon]$, which is why that segment will be excised into the inner boundary $\Gin$ below.
\item[\textbf{(A3)}] \textbf{Lower input on the positive strip.} Assuming the low-energy total cross section $\sigma_{\mathrm{tot}}(s')$ does not vanish identically on the elastic interval $4 < s' < s_{\min}(P_1) \equiv \frac{1}{2}\sqrt{64+P_1}$, Martin and Roy's Section~III bound (Eq.~(50) of~\cite{MartinRoy2017}) provides a constant $C_0 > 0$ independent of $s$ such that
\begin{equation}\label{eq:IMM_lower}
\IMM(s) \equiv \int_{\JMR(s)} \rho(s,t)\,dt \ge C_0\,s^{-3/2}
\end{equation}
for all sufficiently large $s$. Intuitively, the $s^{-3/2}$ scaling combines the $O(1/s)$ width of $\JMR(s)$ with the $O(s^{-1/2})$ kinematic phase-space factor in the $t$-channel elastic Mandelstam kernel.
\end{enumerate}
Because $\JMR(s)$ sits at $t - 4 = O(1/s)$ for any fixed $0 < P_1 < P_2$, the leading $s^{1/4}\ln s$ asymptotics in Theorem~\ref{thm:lower_bound} do not depend on $P_1$ or $P_2$ (only the subleading constant $C_1$ does).

Assumption~(A1) is stronger than what Martin and Roy's proof uses, and we state that distinction once here for reference throughout the paper. The abstract of~\cite{MartinRoy2017} postulates that $F$ and $F_s$ are analytic in $\Eeps$ minus the Mandelstam cuts and bounded by $s^N$ ``on the boundary of this domain,'' whereas their Section~II proof shrinks the contour to the smaller ellipse $t_{\max} = t_M(s)$ and uses boundedness only there. Our Theorem~\ref{thm:lower_bound} actively uses the uniform $H^\infty$ bound approaching both lips of $[t_M(s), 4+\epsilon]$ in~(A1); if boundedness is granted only on the shrunken ellipse, the slit-annulus upgrade does not apply.

A polynomial magnitude bound on $\rho(s,t)$ alone does not guarantee~(A1); uniform-in-$s$ H\"older regularity near the cut supplies a clean sufficient condition. Indeed, a smooth step of width $\delta_s = \exp(-e^s)$ is smooth at every fixed $s$, yet its Hilbert transform grows as $\ln(1/\delta_s) = e^s$. Instead, consider an $n$-subtracted symmetric fixed-$s$ dispersion relation
\begin{equation}\label{eq:suff_disp}
F_s(s,t) = \sum_{j=0}^{n-1} c_j(s)\bigl(t(4-s-t)\bigr)^j + \frac{t^n}{\pi}\int_{t_1(s)}^\infty \frac{\rho(s,t')}{(t')^n(t'-t)}\,dt' + \frac{u^n}{\pi}\int_{t_1(s)}^\infty \frac{\rho(s,t')}{(t')^n(t'-u)}\,dt'.
\end{equation}
The $F_s$ bound in Assumption~(A1) holds (with polynomial exponent $N'$ below) if, for some fixed outer buffer $\epsilon' \in (\epsilon, 12)$ and fixed H\"older exponent $\beta \in (0,1]$ independent of $s$: (a) $|c_j(s)| \le C_0 s^{M_0}$; (b) $\int_{4+\epsilon'}^\infty |\rho(s,t')|(t')^{-n}\,dt' \le C_1 s^{M_1}$; and (c) $\rho(s, t_1(s)) = 0$ with polynomially bounded H\"older norm
\begin{equation}\label{eq:suff_holder}
\sup_{t' \in [t_1(s), 4+\epsilon']} |\rho(s,t')| + \sup_{\substack{t',t'' \in [t_1(s), 4+\epsilon'] \\ t' \neq t''}} \frac{|\rho(s,t') - \rho(s,t'')|}{|t' - t''|^\beta} \le C_2 s^{M_2}.
\end{equation}
Extending $g_s(t') \equiv \rho(s,t')/(t')^n$ by $0$ to $(-\infty, t_1(s))$ preserves its $C^{0,\beta}$ seminorm because $g_s(t_1(s)) = 0$. Splitting the near-cut integral on $[t_1(s), 4+\epsilon']$ at distance $\delta_0 \equiv \frac{1}{2}(\epsilon'-\epsilon)$ from $\operatorname{Re}t$, subtracting $g_s(\operatorname{Re}t)$, and using $|\frac{1}{\pi}\int_{-\delta_0}^{\delta_0} \frac{dw}{w-iy}| \le 1$ bounds the near integral uniformly by $\frac{2}{\pi\beta}[g_s]_{C^{0,\beta}}\delta_0^\beta + \|g_s\|_\infty + \frac{1}{\pi\delta_0}\|g_s\|_{L^1}$. Meanwhile the far tail $t' \ge 4+\epsilon'$ stays at distance $\ge \epsilon'-\epsilon$ from $\overline{\Eeps}$, and the $u$-channel integral stays at distance $\ge s$ near the right cut, yielding $\sup_{\Eeps\setminus\text{cuts}}|F_s(s,t)| \le C s^{N'}$ with $N' = \max(M_0+2(n-1), M_1+n, M_2+n)$. The corresponding uniform cut-lip bound on $F$ in~(A1) remains separately assumed or established, with the common exponent $N$ chosen accordingly. In Atkinson's constructive crossing-symmetric unitary amplitudes~\cite{Atkinson1968}, $\rho$ lives in a global weighted H\"older Banach space where~\eqref{eq:suff_holder} can be tested directly, whereas perturbative Landau pinches crossing $[t_1, 4+\epsilon']$ must be audited diagram by diagram. From local QFT axioms alone~\cite{Martin1966}, analyticity of $F_s$ is proved only inside $t < 4$, so Theorem~\ref{thm:lower_bound} is conditional on~(A1).

\subsection{Coordinate Dictionary, Slit-Annulus Geometry, and Fixed-Energy Classes}

Mapping the cut ellipse to a circular annulus converts the analytic-continuation problem into planar potential theory. Four coordinate maps play distinct roles: $t \mapsto z = \cos\theta$ normalizes the foci to $\pm 1$; $z \mapsto w$ folds the ellipse onto a circular annulus; $w = e^{-\tau}$ unwraps the annulus into a flat strip; and $\tau \mapsto \zeta = i W_{\OK}$ (using the complex harmonic measure $W_{\OK} = \omega_{\OK} + i\tilde{\omega}_{\OK}$ defined in Section~\ref{sec:strategy}) straightens harmonic-measure level curves into horizontal lines:
\begin{equation}\label{eq:coord_chain}
t \;\longmapsto\; z = 1 + \frac{2t}{s-4} \;\longmapsto\; w = z - \sqrt{z^2-1} = e^{-\tau} \;\longmapsto\; \zeta = i W_{\OK}(w) = \psi + iv,
\end{equation}
where $z = \frac{1}{2}(w+w^{-1})$ on $0 < |w| \le 1$. Throughout the paper, $z \in [-1,1]$ denotes the real scattering cosine while $x \equiv -\ln|w| = \operatorname{Re}\tau > 0$ denotes the logarithmic radial coordinate. Each real momentum transfer $t > 0$ maps to the Joukowsky radius
\begin{equation}\label{eq:r_map}
r(t) \equiv \frac{1}{z(t) + \sqrt{z(t)^2 - 1}} \in (0,1),
\qquad
t(r) \equiv \frac{s-4}{2}\left(\frac{r + r^{-1}}{2} - 1\right).
\end{equation}
Because $r(t)$ decreases as $t$ increases, larger momentum transfer maps to a smaller radius inside the unit disk. Setting $w = r - i0^+$ gives $z(r-i0^+) = \frac{1}{2}(r+r^{-1}) + i0^+(r^{-1}-r)$ with $r^{-1} > r$, so the upper lip $t + i0^+$ maps to the lower real lip $w = r - i0^+$. Abbreviating $r_\epsilon = r(4+\epsilon)$, $r_M = r(t_M(s))$, $r_{2'} = r(t_{2'}(s))$, $r_{1'} = r(t_{1'}(s))$, and $r_1 = r(t_1(s))$, we have the reversed ordering
\begin{equation}\label{eq:r_order}
0 < r_\epsilon < r_M < r_{2'} < r_{1'} < r_1 < 1
\end{equation}
for all $s > (6+32/\epsilon)^2$, with strip width $L(s,\epsilon) \equiv -\ln r_\epsilon = \frac{2\sqrt{4+\epsilon}}{\sqrt{s}} + O_\epsilon(s^{-3/2})$ and slit-tip coordinate $a(s) \equiv -\ln r_M = \frac{4}{\sqrt{s}} + O(s^{-1})$. As a numerical reference at $s = 400$, $\epsilon = 10$, and $P_2 = 8$, these radii are $r_\epsilon \approx 0.688$, $r_M \approx 0.778$, $r_{2'} \approx 0.814$, and $r_1 \approx 0.815$, with $L \approx 0.374$, $a \approx 0.251$, and $\omega_{\OK}(r_{2'}) \approx 0.325$.

The map $t \mapsto w$ sends the cut ellipse biholomorphically onto the cut annulus
\begin{equation}\label{eq:Ocut_def}
\Ocut \equiv \{r_\epsilon < |w| < 1\} \setminus \bigl([-r_1, -r_\epsilon] \cup [r_\epsilon, r_1]\bigr),
\end{equation}
where the entire physical branch cuts $\pm[r_\epsilon, r_1]$ are removed. Keeping the positive Mahoux--Martin segments $\pm(r_M, r_1)$ inside the domain and removing only the sign-indefinite outer segments $\pm[r_\epsilon, r_M]$ defines the larger slit annulus $\OK \supset \Ocut$ and its inner boundary $\Gin$:
\begin{equation}\label{eq:OK_def}
\OK \equiv \{r_\epsilon < |w| < 1\} \setminus \bigl([-r_M, -r_\epsilon] \cup [r_\epsilon, r_M]\bigr),
\qquad
\Gin \equiv \{|w| = r_\epsilon\} \cup [-r_M, -r_\epsilon] \cup [r_\epsilon, r_M].
\end{equation}
Analytic kernels and conformal wavepackets are holomorphic on the larger domain $\OK$, whereas candidate absorptive parts $f$ are holomorphic on $\Ocut$ and carry a nonnegative discontinuity across the internal segments $\pm[r_M, r_1]$. Table~\ref{tab:dict} maps all four physical regions across the four coordinate planes.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Physical feature & $t$-plane & $z$-plane & $w$-annulus ($|w|\le 1$) & Rectangle $R_{\mathrm{ann}}$ ($\zeta = \psi+iv$) \\
\midrule
Physical region & $t \in [4-s, 0]$ & $z \in [-1, 1]$ & Circle $|w|=1$ & Top edge $v = 1$ ($\omega = 1$) \\
Positive strip $\JMR$ & $[t_{1'}, t_{2'}]$ & $[z_{1'}, z_{2'}]$ & $[r_{2'}, r_{1'}] \subset \OK$ & Left edge $\psi=0$, $v \in [\omega(r_{2'}), \omega(r_{1'})]$ \\
Signed cut & $[t_M, 4+\epsilon]$ & $[z_M, z_\epsilon]$ & Slit $[r_\epsilon, r_M] \subset \Gin$ & Bottom-left $v=0$, $\psi \in [0, \psi_{\max}^{\mathrm{ann}}]$ \\
Boundary $\partial\Eeps$ & $\partial\Eeps$ & $\cosh(L+iy)$ & Circle $|w|=r_\epsilon \subset \Gin$ & Bottom-right $v=0$, $\psi \in [\psi_{\max}^{\mathrm{ann}}, \frac{1}{2}P_{\mathrm{half}}]$ \\
\bottomrule
\end{tabular}
\caption{Coordinate dictionary mapping the four physical regions across the $t$, $z$, $w$, and $\zeta = \psi + iv$ planes.}\label{tab:dict}
\end{table}

To separate what fixed-energy partial-wave positivity can force from multi-energy or nonlinear unitarity constraints, we define three nested classes of fixed-energy test absorptive parts with \emph{prescribed} budgets $\Bbar(s) > 0$ (domain supremum) and $I_0(s) > 0$ (strip integral). Let $f \in H^\infty(\Ocut)$ be even ($f(-w) = f(w)$, equivalently a function of $z = \frac{1}{2}(w+w^{-1})$), with real radial boundary values on $|w| = 1$, domain bound $\sup_{\Ocut}|f| \le \Bbar(s)$, nonnegative $L^1$ discontinuity $\rho_f(t) = \frac{1}{2i}[f(t+i0^+)-f(t-i0^+)] \ge 0$ on $[t_1(s), t_M(s)]$, and strip normalization $\int_{\JMR}\rho_f(t)\,dt \ge I_0(s)$. Within this set we impose progressively stronger consequences of partial-wave positivity:
\begin{equation}\label{eq:nested_classes}
\Csup(s,\epsilon; \Bbar, I_0) \;\supset\; \Cdom(s,\epsilon; \Bbar, I_0) \;\supset\; \Pplus(s,\epsilon; \Bbar, I_0),
\end{equation}
defined by:
\begin{enumerate}
\item \textbf{Sup-norm relaxation $\Csup$:} $\sup_{|w|=1}|f(w)| \le f(1) \equiv M_0$, keeping only $|P_\ell(\cos\theta)| \le 1$.
\item \textbf{Ellipse-dominance class $\Cdom$:} $\sup_{|w|=r}|f(w)| \le f(r)$ for every $r \in (r_1, 1]$, testing in Section~\ref{sec:anatomy} whether Martin's real-axis dominance on concentric ellipses bridges any gap between $\Csup$ and $\Pplus$.
\item \textbf{Positive-Legendre cone $\Pplus$:} in $f(z) = \sum_{\ell\ge 0\text{ even}}(2\ell+1)c_\ell[f] P_\ell(z)$, every coefficient satisfies $c_\ell[f] \equiv \frac{1}{2}\int_{-1}^1 f(z)P_\ell(z)\,dz \ge 0$.
\end{enumerate}
By Lemma~\ref{lem:Fel}(c) and Assumption~(A3), any physical inelastic absorptive part $F_s^{\mathrm{inel}}$ obeying~(A1)--(A3) belongs to $\Pplus(s,\epsilon; \Bbar_{\mathrm{phys}}, I_{\mathrm{phys}})$ with the polynomial physical budgets (writing $C_{\mathrm{tot}}(\epsilon) \equiv 1 + C_{\mathrm{el}}(\epsilon)$)
\begin{equation}\label{eq:phys_budgets}
\Bbar_{\mathrm{phys}}(s) \equiv C_{\mathrm{tot}}(\epsilon)\,s^{\frac{N}{2}\sqrt{4+\epsilon}+1}\,(\ln s)^{1+\frac{\sqrt{4+\epsilon}}{2}},
\qquad
I_{\mathrm{phys}}(s) \equiv C_0\,s^{-3/2}.
\end{equation}
We abbreviate $\Csup(s,\epsilon)$, $\Cdom(s,\epsilon)$, and $\Pplus(s,\epsilon)$ when the budgets are understood, and let $M_0^{\sup}, M_0^{\mathrm{dom}}, M_0^+$ denote the infima of $f(1)$ over the three classes. For any $f \in \Pplus$, $(2\ell+1)c_\ell \le f(1) = M_0$, so the upper unitarity cap $c_\ell \le 1/(4\beta(s))$ holds automatically whenever $M_0 < 1/4$. Notice the fixed-energy scope of these classes, stated once here: elements of $\Pplus$ are test absorptive parts at one energy $s$ rather than crossing-symmetric multi-energy amplitudes, and $\Pplus$ omits the same-energy nonlinear compatibility linking $F_s^{\mathrm{el}}$ and $F_s^{\mathrm{inel}}$ through shared partial waves $f_\ell(s)$. Table~\ref{tab:notation} summarizes all recurring symbols.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}llp{9.8cm}@{}}
\toprule
Symbol & Section & Meaning \\
\midrule
$s, t, u$ & \ref{sec:setup} & Mandelstam invariants ($s+t+u=4$, $m=1$, $z = 1 + 2t/(s-4)$). \\
$\beta(s),\, c_\ell(s)$ & \ref{sec:setup} & Velocity $\sqrt{(s-4)/s}$ and inelastic weight $(1-\eta_\ell^2)/(4\beta)$. \\
$\rho(s,t)$ & \ref{sec:setup} & Double-spectral density $\Disc_t F_s(s,t)$. \\
$F_s^{\mathrm{el}},\, F_s^{\mathrm{inel}},\, M_0$ & \ref{sec:setup} & Elastic/inelastic absorptive parts and forward value $M_0 = F_s^{\mathrm{inel}}(s,0)$. \\
$\Eeps,\, \Ocut,\, \OK,\, \Gin$ & \ref{sec:setup} & Fixed-$\epsilon$ ellipse, cut annulus, slit annulus, and inner boundary. \\
$r_\epsilon, r_M, r_{2'}, r_{1'}, r_1$ & \ref{sec:setup} & Joukowsky radii $r(t)$ of $4+\epsilon, t_M, t_{2'}, t_{1'}, t_1$ ($r_\epsilon < \dots < r_1 < 1$). \\
$L,\, a,\, q_0,\, \gamma$ & \ref{sec:setup}, \ref{sec:thm1} & Strip scales $L=-\ln r_\epsilon$, $a=-\ln r_M$, $q_0=\sin(\frac{\pi a}{2L})$, $\gamma=\frac{\pi}{\sqrt{4+\epsilon}}$. \\
$\JMR,\, \IMM,\, \Bbar,\, I_0$ & \ref{sec:setup} & Positive strip $[t_{1'}, t_{2'}]$, its integral $\IMM$, and prescribed budgets $\Bbar, I_0$. \\
$\Csup,\, \Cdom,\, \Pplus$ & \ref{sec:setup} & Nested fixed-energy classes: sup-norm, ellipse-dominance, positive-Legendre. \\
$\omega_{\OK},\, \tilde{\omega}_{\OK},\, P_{\mathrm{half}}$ & \ref{sec:strategy}, \ref{sec:thm1} & Harmonic measure of $\{|w|=1\}$ in $\OK$, conjugate, and half-period. \\
$c_\omega(\epsilon),\, \mathcal{C}_N(\epsilon)$ & \ref{sec:thm1} & Leading harmonic-measure constant~\eqref{eq:comega} and $s^{1/4}\ln s$ coefficient. \\
$\zeta = \psi + iv,\, R_{\mathrm{ann}}$ & \ref{sec:strategy}, \ref{sec:thm2} & Holomorphic coordinate $\zeta = i W_{\OK}$ on $(0,\frac{1}{2}P_{\mathrm{half}})\times(0,1)$. \\
$\Phi_{\lambda,\sigma},\, \Delta_{\lambda,\sigma},\, D_1$ & \ref{sec:thm2} & Conformal Gaussian wavepacket, low-spin lift, and forward lift $\Delta_{\lambda,\sigma}(1)$. \\
$\Gamma_{v_*},\, \ell_{\mathrm{pk}},\, \alpha_{\mathrm{lo}}$ & \ref{sec:thm2} & Closed level curve $\{\omega_{\OK}=v_*\}$, peak spin $\lambda/(Lq_0)$, threshold $q_0^{-1}-1$. \\
\bottomrule
\end{tabular}
\caption{Summary of recurring notation and the section where each symbol is defined.}\label{tab:notation}
\end{table}

\section{Strategy of the Proofs}
\label{sec:strategy}

Before presenting formal proofs, this section explains the geometry behind both theorems around a local slit-tip calculation and Figure~\ref{fig:geometry}. A reader who stops at the end of this section will know why retaining $\Eeps$ upgrades the exponent from $s^{1/2}\ln s$ to $s^{1/4}\ln s$, and why fixed-energy partial-wave positivity still fails to force a power-law bound.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_domain_and_contours.pdf}
\caption{\textbf{Geometric core of both proofs.} \textbf{(a)} First quadrant $\OK^{(1)}$ of the slit annulus in the $w$-plane with exaggerated radial ratios ($L=-\ln r_\epsilon$, $a=-\ln r_M$). The inner circle $|w|=r_\epsilon$ (orange) and excised slit $[r_\epsilon, r_M]$ (crimson) form $\Gin$ ($\omega_{\OK}=0$), while $|w|=1$ (navy) is the physical boundary ($\omega_{\OK}=1$). Unlike Martin and Roy's shrunken circle $|w|=r_M$ (dashed gray), $\OK$ leaves the positive strip $\JMR = [r_{2'}, r_{1'}]$ (green) inside the domain. The keyhole contour $\mathcal{C}_\eta$ (dash-dotted teal) enters Theorem~\ref{thm:lower_bound}; the smooth closed level curve $\Gamma_{v_*}$ (purple) enters Theorem~\ref{thm:nogo}. \textbf{(b)} Under $\zeta = \psi + iv$, a quadrant of $\OK$ unfolds onto the rectangle $R_{\mathrm{ann}} = (0,\frac{1}{2}P_{\mathrm{half}})\times(0,1)$, straightening $\Gamma_{v_*}$ into the horizontal line $v = v_*$.}
\label{fig:geometry}
\end{figure}

\subsection{Why Slit-Annulus Harmonic Measure Upgrades $s^{1/2}\ln s$ to $s^{1/4}\ln s$}

The asymptotic scaling of any fixed-energy lower bound is controlled by \emph{harmonic measure}---the solution $\omega(w)$ of Laplace's equation $\nabla^2\omega = 0$ on a domain that equals $1$ on $|w|=1$ and $0$ on $\Gin$. By Nevanlinna's two-constants theorem~\cite{Nevanlinna1970}, a holomorphic function bounded by $M_0$ on $|w|=1$ and by $\Bbar$ on $\Gin$ obeys $|f(w)| \le M_0^{\omega(w)} \Bbar^{1-\omega(w)}$ at every interior point $w$, which rearranges to
\begin{equation}\label{eq:two_const_heuristic}
M_0 \ge \Bbar \exp\!\left[-\frac{1}{\omega(w)}\ln\!\left(\frac{\Bbar}{|f(w)|}\right)\right].
\end{equation}
A small harmonic measure $\omega(w)$ allows an exponentially large boundary-to-forward ratio $\Bbar/M_0$ to hide a given interior feature at $w$. Here the interior input is the positive strip integral $\IMM(s)$ on $\JMR = [r_{2'}, r_{1'}]$; integrating an analytic exponential kernel $K(w) = \exp[\lambda(\omega_{\OK} + i\tilde{\omega}_{\OK})]$ around the cut turns~\eqref{eq:two_const_heuristic} into a lower bound on $M_0$ controlled inversely by $\omega_{\OK}(r_{2'})$.

A four-line local comparison shows why excising the sign-indefinite cut as a slit upgrades $\omega(r_{2'})$ from $s^{-1/2}$ to $s^{-1/4}$. Expanding $r(t)$ in~\eqref{eq:r_map} for $t = 4 + \delta t$ gives $-\ln r(t) = \frac{2\sqrt{t}}{\sqrt{s}} + O(s^{-3/2})$. Hence the strip width is $L = -\ln r_\epsilon \approx \frac{2\sqrt{4+\epsilon}}{\sqrt{s}}$, the slit tip lies at $a = -\ln r_M \approx \frac{4}{\sqrt{s}} + \frac{16}{s}$, and the Mahoux--Martin endpoint sits at $x_{2'} = -\ln r_{2'} \approx \frac{4}{\sqrt{s}} + O(s^{-3/2})$, leaving a logarithmic gap $\delta x \equiv a - x_{2'} \approx \frac{16}{s}$:
\begin{itemize}
\item \emph{Unslit Martin--Roy annulus ($\{r_M < |w| < 1\}$):} Treating the full circle $|w| = r_M$ as the inner boundary (dashed gray arc in Figure~\ref{fig:geometry}(a)) makes harmonic measure linear in $x = -\ln|w|$,
\begin{equation}\label{eq:mr_omega_scale}
\omega_{\mathrm{MR}}(r_{2'}) = \frac{a - x_{2'}}{a} = \frac{\delta x}{a} \sim \frac{16/s}{4/\sqrt{s}} = \frac{4}{\sqrt{s}}.
\end{equation}
Inverting $\omega_{\mathrm{MR}}(r_{2'}) \propto s^{-1/2}$ in~\eqref{eq:two_const_heuristic} reproduces Martin and Roy's $\exp[-c\sqrt{s}\ln s]$ exponent in~\eqref{eq:intro_MR}.
\item \emph{Slit annulus $\OK$ (retaining $\Eeps$):} Excising $[r_\epsilon, r_M]$ as a slit inside $\{r_\epsilon < |w| < 1\}$ (crimson segment in Figure~\ref{fig:geometry}(a)) wraps the boundary by an angle of $2\pi$ around the tip $\tau = a$. Locally near the tip, $\xi = \sqrt{a - \tau}$ opens the slit into the imaginary axis, so the local harmonic function vanishing on the slit is $\operatorname{Re}\sqrt{a-\tau}$, which grows along $x < a$ as the square root of the distance from the tip:
\begin{equation}\label{eq:slit_omega_scale}
\omega_{\OK}(r_{2'}) \sim \text{const}\cdot\sqrt{\frac{\delta x}{L}} \sim \text{const}\cdot\sqrt{\frac{16/s}{2\sqrt{4+\epsilon}/\sqrt{s}}} \propto s^{-1/4}.
\end{equation}
Inverting $\omega_{\OK}(r_{2'}) \propto s^{-1/4}$ upgrades the exponent from $s^{1/2}\ln s$ to $s^{1/4}\ln s$. This is the continuum counterpart of the Joukowsky/Chebyshev square-root opening encountered in~\cite{GLTZ2026}, here operating on the full cut ellipse $\Eeps$ with a slit starting at $t_M(s) \to 4$.
\end{itemize}
Two technical ingredients turn this heuristic into Theorem~\ref{thm:lower_bound}. First, we bound $F_s^{\mathrm{inel}} = F_s - F_s^{\mathrm{el}}$ on $\overline{\Eeps}$: because the elastic series~\eqref{eq:Fs_split} squares $|f_\ell| \lesssim \chi(z_0)^{-\ell}$, its convergence ellipse reaches $t_{\mathrm{el}}(s) = 16s/(s-4) > 16 > 4+\epsilon$, making $F_s^{\mathrm{el}}$ holomorphic across $\overline{\Eeps}$ and polynomially bounded by splitting the sum at the unitarity crossover spin $L_*$. Second, because Assumption~(A1) grants $H^\infty$ boundedness without boundary continuity at $r_M$, we integrate $K(w)F_s^{\mathrm{inel}}(w)$ around a keyhole exhaustion contour $\mathcal{C}_\eta$ (dash-dotted teal in Figure~\ref{fig:geometry}(a)) and send $\eta \to 0^+$ at fixed $\lambda$ before optimizing $\lambda$.

\subsection{Why Full Partial-Wave Positivity Cannot Break the $s^{1/4}\ln s$ Ceiling}

One might hope that requiring every inelastic partial-wave weight $c_\ell$ to be nonnegative---rather than merely enforcing $|f(e^{i\theta})| \le f(1)$---would block the rapid boundary oscillations of extremal $H^\infty$ functions and yield a power-law lower bound. Theorem~\ref{thm:nogo} shows this does not happen inside $\Pplus(s,\epsilon; \Bbar, I_0)$ by constructing test absorptive parts $F_{\lambda,\sigma} \in \Pplus$ in four steps illustrated in Figure~\ref{fig:geometry}(b):
\begin{enumerate}
\item \emph{Forward-localized conformal Gaussian wavepacket.} Using the complex harmonic measure $W_{\OK} = \omega_{\OK} + i\tilde{\omega}_{\OK}$, a pure exponential $\exp[\lambda(1 - W_{\OK})]$ achieves the largest growth between $|w|=1$ and $\Gin$ but oscillates with unit modulus over all angles on $|w|=1$, producing negative Legendre coefficients. Forming a discrete Gaussian packet in the conjugate coordinate $\tilde{\omega}_{\OK}$ with variance $\sigma = \alpha\lambda$ creates an even single-valued wavepacket $\Phi_{\lambda,\sigma}(w)$ whose physical modulus decays as $\exp[-\sigma\tilde{\omega}_{\OK}(e^{i\theta})^2]$, focusing the amplitude into forward angles $\theta \lesssim L(s,\epsilon)$ while still growing as $e^{\lambda+\sigma}$ toward the slit.
\item \emph{High-spin positivity via the conformal rectangle.} To prove $c_\ell[\Phi_{\lambda,\sigma}] > 0$ for every high even spin $\ell \ge (1+\delta)\ell_{\mathrm{pk}}$, we deform the Froissart--Gribov contour onto the smooth closed level curve $\Gamma_{v_*} = \{\omega_{\OK} = v_*\}$ passing through the real saddle point (purple curve in Figure~\ref{fig:geometry}(a)). In the coordinate $\zeta = \psi + iv$, a quadrant of $\OK$ unfolds biholomorphically onto the rectangle $R_{\mathrm{ann}} = (0, \frac{1}{2}P_{\mathrm{half}})\times(0,1)$ (Figure~\ref{fig:geometry}(b)), straightening $\Gamma_{v_*}$ into the horizontal line $v = v_*$. On $R_{\mathrm{ann}}$, the Strong Minimum Principle forces both $\partial_\psi x_{\OK} > 0$ and $\partial_\psi y_{\OK} > 0$, making the integrand decay monotonically away from the positive real saddle at $\psi = 0$ and bounding the total contour arc length uniformly.
\item \emph{Low-spin polynomial lifting.} Below $L_{\mathrm{cut}} = (1+\delta)\ell_{\mathrm{pk}}$, finitely many Legendre coefficients of $\Phi_{\lambda,\sigma}$ may be negative, each bounded in magnitude by $(2\ell+1)^{-1/2}$. Adding the finite even Legendre polynomial $\Delta_{\lambda,\sigma}(z)$ that cancels every negative mode lifts the spectrum into $\Pplus$, increases the forward value by a polynomial factor, and stays exponentially small on $\overline{\Eeps}$ relative to $e^{\lambda+\sigma}$ whenever $\alpha > q_0(\epsilon)^{-1} - 1$.
\item \emph{Clebsch--Gordan closure with a strip seed.} Multiplying the lifted wavepacket $g_{\lambda,\sigma} = \Phi_{\lambda,\sigma} + \Delta_{\lambda,\sigma}$ by a positive dispersive seed $f_{\mathrm{MM}}(w)$ supported on $\JMR$ produces $F_{\lambda,\sigma} = c_{\mathrm{norm}}\,g_{\lambda,\sigma}\,f_{\mathrm{MM}}$. By Adams's Clebsch--Gordan formula~\cite{Adams1878}, the product of two nonnegative even Legendre expansions remains nonnegative, while the Maximum Modulus Principle verifies $|F_{\lambda,\sigma}| \le \Bbar(s)$ on $\Ocut$.
\end{enumerate}
Imposing partial-wave positivity therefore converts an oscillatory boundary wave into a forward-localized positive wavepacket, leaving the $s^{1/4}\ln s$ suppression scale intact up to an order-one constant.

\section{Main Results and Proofs}
\label{sec:results}

This section states and proves Theorems~\ref{thm:lower_bound} and~\ref{thm:nogo} along two dependency chains:
\begin{align*}
\text{(A1)--(A3)} &\;\Longrightarrow\; \text{Lemma~\ref{lem:Fel} (elastic bound)} + \text{Lemma~\ref{lem:omega} ($\omega_{\OK}(r_{2'})$)} \;\Longrightarrow\; \text{Theorem~\ref{thm:lower_bound}}, \\
\Phi_{\lambda,\sigma}\text{ (Lemma~\ref{lem:Phi_basic})} &\;\Longrightarrow\; \text{Monotonicity (Lemma~\ref{lem:monotone})} \;\Longrightarrow\; \text{High-spin $c_\ell>0$ (Lemma~\ref{lem:high_l})} \\
&\;\Longrightarrow\; \text{Lift $\Delta_{\lambda,\sigma}$ + seed $f_{\mathrm{MM}}$} \;\Longrightarrow\; \text{Theorem~\ref{thm:nogo}}.
\end{align*}
Throughout the proofs, $C, C_0, C_f, c, c_1, \dots$ denote positive constants independent of $s$ and $\lambda$, depending on $\epsilon$ where indicated. Conformal algebra, inverse-map uniformity, and ultra-high-spin tail estimates appear in Appendices~\ref{app:harmonic} and~\ref{app:highspin}.

\subsection{Theorem 1: Square-Root Exponent Improvement on $\sigma_{\mathrm{inel}}(s)$}
\label{sec:thm1}

Recall that $\omega_{\OK}$ is the harmonic measure of $\{|w|=1\}$ in $\OK$, $\tilde{\omega}_{\OK}$ is its harmonic conjugate vanishing on $(r_M, 1)$, and $P_{\OK}(s) = 2P_{\mathrm{half}}(s) = 4\tilde{\omega}_{\OK}(e^{i\pi/2})$ is its period around $\Gin$.

\begin{theorem}[Square-root exponent improvement on $\Csup$ and $\sigma_{\mathrm{inel}}(s)$]\label{thm:lower_bound}
Fix $\epsilon \in (0,12)$ and $N > 0$.
\begin{enumerate}
\item[(a)] \textbf{Abstract slit-annulus bound.} Let $f \in H^\infty(\Ocut)$ be even, real on $|w|=1$ with almost-everywhere radial boundary bound $\sup_{|w|=1}|f| \le M_0$, bounded by $\sup_{\Ocut}|f| \le \Bbar(s)$, and having nonnegative $L^1$ discontinuity $\rho_f(t) \ge 0$ on $[t_1(s), t_M(s)]$. Then for every positive integer $n$ and quantized parameter $\lambda = 2\pi(2n+1)/P_{\OK}(s)$ (chosen so that the exponential kernel $K(w)$ in~\eqref{eq:K_def} is single-valued and odd on $\OK$),
\begin{equation}\label{eq:keyhole_master}
4\,e^{\lambda\omega_{\OK}(r_{2'})}\int_{r_{2'}}^{r_{1'}} \rho_f(t(r))\,dr \le 2\pi e^\lambda M_0 + \bigl(2\pi r_\epsilon + 4(r_M - r_\epsilon)\bigr)\Bbar(s),
\end{equation}
where $t(r) = \frac{s-4}{2}\bigl(\frac{1}{2}(r+r^{-1}) - 1\bigr)$ is the inverse Joukowsky map~\eqref{eq:r_map}.
\item[(b)] \textbf{Physical inelastic cross-section bound.} Under Assumptions \textup{(A1)--(A3)}, there exists a constant $C_1(\epsilon) > 0$, uniform on compact subintervals of $(0,12)$, such that for all sufficiently large $s$,
\begin{equation}\label{eq:thm1_sigma}
\sigma_{\mathrm{inel}}(s) > C_1(\epsilon)\,s^{(N/2)\sqrt{4+\epsilon}}\exp\!\left[-\frac{\frac{N}{2}\sqrt{4+\epsilon} + 3 + o(1)}{c_\omega(\epsilon)}\,s^{1/4}\ln s\right],
\end{equation}
where the harmonic-measure constant is
\begin{equation}\label{eq:comega}
c_\omega(\epsilon) \equiv 4\sqrt{\frac{2}{\pi\sqrt{4+\epsilon}}\cot\!\left(\frac{\pi}{\sqrt{4+\epsilon}}\right)},
\end{equation}
and the error obeys $o(1) = \frac{(1+\frac{1}{2}\sqrt{4+\epsilon})\ln\ln s + O_\epsilon(1)}{\ln s} + O_\epsilon(s^{-1/2})$ uniformly on every compact subinterval of $(0,12)$.
\end{enumerate}
\end{theorem}

We first prove Lemma~\ref{lem:Fel}, which controls $F_s^{\mathrm{el}}$ on $\overline{\Eeps}$ and determines the $\epsilon$-dependence of the physical domain budget $\Bbar_{\mathrm{phys}}(s)$ in~\eqref{eq:phys_budgets}.

\begin{lemma}[Elastic holomorphicity and unitarity-split bound on $\overline{\Eeps}$]\label{lem:Fel}
Under Assumption \textup{(A1)} for fixed $\epsilon \in (0,12)$ and $N \ge 0$, let $z_\epsilon \equiv z(4+\epsilon) = 1 + 2(4+\epsilon)/(s-4)$, so points in $\overline{\Eeps}$ take the elliptic form $z = \cosh(x+iy)$ with $0 \le x \le L(s,\epsilon)$ and $y \in \R$. Then:
\begin{enumerate}
\item[(a)] For every $\ell \ge 0$ and every $z = \cosh(x+iy) \in \overline{\Eeps}$,
\begin{equation}\label{eq:Pl_bound}
|P_\ell(z)| \le P_\ell(\cosh x) \le \chi(\cosh x)^\ell \le \chi(z_\epsilon)^\ell,
\qquad
\chi(z) \equiv z + \sqrt{z^2-1}.
\end{equation}
\item[(b)] The elastic absorptive part $F_s^{\mathrm{el}}(s,t)$ is holomorphic on an open neighborhood of $\overline{\Eeps}$. Consequently, $\Disc_t F_s^{\mathrm{el}}(s,t) = 0$ on $[t_1(s), 4+\epsilon]$ and $\Disc_t F_s^{\mathrm{inel}}(s,t) = \rho(s,t)$ there.
\item[(c)] On $\overline{\Eeps}$, $F_s^{\mathrm{el}}$ obeys the uniform bound
\begin{equation}\label{eq:Fel_bound}
\sup_{t \in \overline{\Eeps}} |F_s^{\mathrm{el}}(s,t)| \le C_{\mathrm{el}}(\epsilon)\,s^{\frac{N}{2}\sqrt{4+\epsilon}+1}\,(\ln s)^{1+\frac{\sqrt{4+\epsilon}}{2}},
\end{equation}
with $C_{\mathrm{el}}(\epsilon)$ uniform on compact subintervals of $(0,12)$ and diverging as $\epsilon \uparrow 12$. Thus $\sup_{\Ocut}|F_s^{\mathrm{inel}}| \le \Bbar_{\mathrm{phys}}(s)$ with $\Bbar_{\mathrm{phys}}(s)$ defined in~\eqref{eq:phys_budgets}.
\end{enumerate}
\end{lemma}

\begin{proof}
We establish the constant-one Legendre bound, extract the high-spin partial-wave bound from Assumption~(A1), enlarge the elastic convergence ellipse beyond $\overline{\Eeps}$, and split the elastic sum at the unitarity crossover spin $L_*$.

\emph{Legendre bound (a).} Laplace's first integral representation gives $P_\ell(z) = \frac{1}{\pi}\int_0^\pi (\cosh(x+iy) + \sinh(x+iy)\cos\phi)^\ell\,d\phi$. Expanding the squared modulus of the integrand yields
\begin{equation}\label{eq:laplace_mod}
|\cosh(x+iy)+\sinh(x+iy)\cos\phi|^2 = (\cosh x+\sinh x\cos\phi)^2 - \sin^2 y\sin^2\phi \le e^{2x} = \chi(\cosh x)^2.
\end{equation}
Taking the $\ell/2$ power and integrating over $\phi$ establishes~\eqref{eq:Pl_bound} with constant $1$.

\emph{Partial-wave extraction and elastic enlargement (b).} Following Martin's elastic-ellipse enlargement~\cite{Martin1966}, we extract $f_\ell(s)$ directly from Assumption~(A1) using the Froissart--Gribov projection, without any infinite-$t$ dispersion relation. Throughout this paper we fix the single-valued branch of the Legendre function of the second kind on $\C\setminus[-1,1]$ by the Cauchy integral
\begin{equation}\label{eq:Ql_cauchy}
Q_\ell(z) \equiv \frac{1}{2}\int_{-1}^{1}\frac{P_\ell(z')}{z - z'}\,dz',
\qquad z \in \C\setminus[-1,1].
\end{equation}
This function is holomorphic outside $[-1,1]$, obeys Schwarz reflection $Q_\ell(\bar z) = \overline{Q_\ell(z)}$, and for even $\ell$ satisfies $Q_\ell(-z) = -Q_\ell(z)$ everywhere on $\C\setminus[-1,1]$ by changing $z' \mapsto -z'$ in~\eqref{eq:Ql_cauchy}, with no branch crossing or $P_\ell$ sheet terms. On $\operatorname{Re}\tau' > 0$ ($z' = \cosh\tau'$), Euler's integral~\eqref{eq:Ql_euler} below gives the global bound
\[
\bigl|Q_\ell(\cosh(x'+iy'))\bigr| \le Q_\ell(\cosh x') \le Q_0(\cosh x')\,\chi(\cosh x')^{-\ell}
\qquad \forall\, x' > 0,\; y' \in \R,
\]
since $|1 - e^{-2\tau'}t| \ge 1 - e^{-2x'}t$ and $t^\ell \le 1$ on $[0,1]$, with $Q_0(\cosh x') = \ln\coth(x'/2)$.

We now apply Heine's identity $\frac{1}{z'-z} = \sum_{\ell\ge 0}(2\ell+1)P_\ell(z)Q_\ell(z')$ and Cauchy's theorem to the full amplitude $F(s,t(z'))$, which by~(A1) is holomorphic and bounded by $s^N$ on the cut $z$-ellipse $\mathcal{E}_\epsilon^{(z)} \setminus ((-\infty,-z_0]\cup[z_0,\infty))$, where $z_0 \equiv z(4) = \cosh x_0 > 1$ and $z_M \equiv z(t_M) = \cosh x_M > z_0$. For small $\delta_0 \in (0, \frac{1}{2}(z_0-1))$ and $\eta \in (0, \delta_0/2)$, we have $f_\ell(s) = \frac{1}{2\pi i}\oint_{\mathcal{C}_{\eta,\delta_0}} F(s,t(z'))Q_\ell(z')\,dz'$, where the positively oriented contour $\mathcal{C}_{\eta,\delta_0}$ consists of two outer arcs of the ellipse $\partial E(x_M)$ with $|\operatorname{Im}z'| \ge \eta$, four horizontal cut-lip segments $\operatorname{Im}z' = \pm\eta$ along $\pm[z_0+\delta_0, z_M]$, and two small circles of radius $\delta_0$ around $\pm z_0$. Because $|F| \le s^N$ holds uniformly along every interior line $\operatorname{Im}z' = \pm\eta$ and $Q_\ell$ is holomorphic at $\pm z_0 > 1$, sending $\eta \to 0^+$ and then $\delta_0 \to 0^+$ at fixed $(s,\ell)$ bounds the cut-lip integrals directly from $H^\infty$ without assuming boundary continuity and sends the $\delta_0$-circle integrals to zero. Every remaining point of the limiting contour obeys $x' \ge x_0$, giving $|Q_\ell(z')| \le Q_0(z_0)\chi(z_0)^{-\ell}$. The total contour length is at most $4\pi z_M + 4(z_M - z_0) \le 8\pi$ for large $s$, while $Q_0(z_0) = \frac{1}{2}\ln s + O(1)$, yielding $|f_\ell(s)| \le C_f s^N (\ln s)\chi(z_0)^{-\ell}$ uniformly for every even $\ell \ge 0$. In the elastic series~\eqref{eq:Fs_split}, squaring $|f_\ell|$ doubles the falloff to $\chi(z_0)^{-2\ell} = \chi(2z_0^2-1)^{-\ell}$, which reaches $t_{\mathrm{el}}(s) = \frac{16s}{s-4} > 16 > 4+\epsilon$. Thus the convergence ratio $q_2 \equiv \chi(z_\epsilon)/\chi(z_0)^2 = 1 - \frac{2(4-\sqrt{4+\epsilon})}{\sqrt{s}} + O(s^{-1})$ stays strictly below $1$ for $\epsilon < 12$, so $F_s^{\mathrm{el}}$ converges uniformly on an open neighborhood of $\overline{\Eeps}$ and has zero discontinuity on $[t_1(s), 4+\epsilon]$.

\emph{Unitarity-split bound (c).} We split the elastic sum at the crossover spin $L_* \equiv 2\bigl\lfloor \frac{\ln(\beta C_f s^N \ln s)}{2\ln\chi(z_0)}\bigr\rfloor$, where the Froissart--Gribov bound meets the unitarity ceiling $|f_\ell(s)| \le \beta(s)^{-1}$. Since $\ln\chi(z_\epsilon)/\ln\chi(z_0) = \frac{1}{2}\sqrt{4+\epsilon} + O_\epsilon(s^{-1})$, we have $\chi(z_\epsilon)^{L_*} \le C_0(\epsilon)(s^N\ln s)^{\frac{1}{2}\sqrt{4+\epsilon}}$. Substituting $|f_\ell|^2 \le \beta^{-2}$ and~\eqref{eq:Pl_bound} into the low-spin block $\ell \le L_*$ gives
\begin{equation}\label{eq:Fel_low}
\sum_{\ell \le L_*\text{ even}} (2\ell+1)\beta^{-1}\chi(z_\epsilon)^\ell \le \frac{2L_*+1}{\beta}\,\frac{\chi(z_\epsilon)^{L_*+2}}{\chi(z_\epsilon)^2 - 1} = O_\epsilon\!\left(s\ln s\cdot (s^N\ln s)^{\frac{\sqrt{4+\epsilon}}{2}}\right),
\end{equation}
using $L_* = O(\sqrt{s}\ln s)$ and $\chi(z_\epsilon)^2 - 1 = \Theta_\epsilon(s^{-1/2})$. For high spins $\ell = L_* + 2m$ ($m \ge 1$), the choice of $L_*$ gives $\beta C_f s^N (\ln s)\chi(z_0)^{-L_*} \le \chi(z_0)^2 = 1 + O(s^{-1/2})$, so factoring out $\chi(z_\epsilon)^{L_*}$ leaves
\begin{align}\label{eq:Fel_high}
&\sum_{m=1}^\infty (2L_*+4m+1)\beta(C_f s^N\ln s)^2\chi(z_0)^{-2\ell}\chi(z_\epsilon)^\ell \nonumber\\
&\qquad \le \frac{\chi(z_0)^4}{\beta}\chi(z_\epsilon)^{L_*}\left[\frac{(2L_*+1)q_2^2}{1-q_2^2} + \frac{4q_2^2}{(1-q_2^2)^2}\right].
\end{align}
Because $1 - q_2^2 \sim 4(4-\sqrt{4+\epsilon})s^{-1/2}$, both bracketed terms scale as $O_\epsilon(s\ln s)$ uniformly on compact subintervals of $(0,12)$, matching~\eqref{eq:Fel_low}. Summing both blocks yields~\eqref{eq:Fel_bound}; since $\frac{N}{2}\sqrt{4+\epsilon}+1 > N$ for all $N \ge 0$, the elastic term dominates $\sup_{\Ocut}|F_s^{\mathrm{inel}}| \le s^N + \sup_{\overline{\Eeps}}|F_s^{\mathrm{el}}|$.
\end{proof}

Next we record the closed-form slit-strip harmonic measure and its exponentially small difference from $\omega_{\OK}$. In logarithmic coordinates $\tau = x - iy = -\ln w$, the annulus $\{r_\epsilon < |w| < 1\}$ unwraps to the infinite strip $\{0 < x < L\}$ periodic in $y \mapsto y + 2\pi$ with slits along $[a,L]$ at $y \in \pi\Z$. Dropping the distant image slits at $|y| \ge \pi$ leaves the single-slit strip $\mathcal{S} = \{0 < x < L\} \setminus [a, L]$, whose harmonic measure $W_{\mathrm{strip}}$ agrees with $W_{\OK}$ up to $O_\epsilon(e^{-c_\epsilon\sqrt{s}})$.

\begin{lemma}[Closed-form slit-strip harmonic measure and barrier estimate]\label{lem:omega}
Let $L = -\ln r_\epsilon$, $a = -\ln r_M$, $\gamma = \frac{\pi}{\sqrt{4+\epsilon}} \in (\frac{\pi}{4}, \frac{\pi}{2})$, and $q_0 \equiv \sin(\frac{\pi a}{2L}) = q_{0,\infty}(\epsilon) + O_\epsilon(s^{-1/2})$ with asymptotic limit $q_{0,\infty}(\epsilon) \equiv \sin(\gamma)$. On $\mathcal{S} = \{\tau = x - iy : 0 < x < L\} \setminus [a, L]$, the complex harmonic measure $W_{\mathrm{strip}}(\tau) = \omega_{\mathrm{strip}}(\tau) + i\tilde{\omega}_{\mathrm{strip}}(\tau)$ with $\operatorname{Re} W_{\mathrm{strip}} \in (0,1)$ on $\mathcal{S}$ and $\operatorname{Im} W_{\mathrm{strip}} = 0$ on $(0,a)$ satisfies
\begin{equation}\label{eq:Wstrip}
\cos\!\left(\frac{\pi}{2} W_{\mathrm{strip}}(\tau)\right) = \frac{\sin\!\left(\frac{\pi\tau}{2L}\right)}{q_0}.
\end{equation}
In particular:
\begin{enumerate}
\item[(a)] On $x \in [0, a]$, $\omega_{\mathrm{strip}}(x) = \frac{2}{\pi}\arccos\!\bigl(\sin(\frac{\pi x}{2L})/q_0\bigr)$ decreases strictly in $x$ (so it increases in $r = e^{-x}$). On the outer edge $x=0$, $\tilde{\omega}_{\mathrm{strip}}(-iy) = \frac{2}{\pi}\operatorname{arsinh}\!\bigl(\sinh(\frac{\pi y}{2L})/q_0\bigr)$.
\item[(b)] On the first quadrant $\OK^{(1)} = \{r_\epsilon < |w| < 1,\, 0 < \arg w < \pi/2\}$, the annulus harmonic measure differs from $\omega_{\mathrm{strip}}$ by the Fourier barrier bound~\eqref{eq:app_barrier}; on the real axis $y=0$, $|\omega_{\OK}(r) - \omega_{\mathrm{strip}}(-\ln r)| \le \frac{8}{\pi}e^{-\pi^2/(2L)}/(1-e^{-\pi^2/L}) = O_\epsilon(e^{-c_\epsilon\sqrt{s}})$.
\item[(c)] At the Martin--Roy endpoint $r_{2'} = r(t_{2'}(s))$,
\begin{equation}\label{eq:omega_asymp}
\omega_{\OK}(r_{2'}) = c_\omega(\epsilon)\,s^{-1/4}\Bigl(1 + O_\epsilon(s^{-1/2})\Bigr),
\end{equation}
with $c_\omega(\epsilon)$ given in~\eqref{eq:comega}.
\end{enumerate}
\end{lemma}

Appendix~\ref{app:harmonic} proves Lemma~\ref{lem:omega} via a four-step conformal map, a Maximum Principle barrier comparison, and the finite-$s$ expansion through $O(s^{-1/2})$. We now combine Lemmas~\ref{lem:Fel} and~\ref{lem:omega} to prove Theorem~\ref{thm:lower_bound}.

\begin{proof}[Proof of Theorem~\ref{thm:lower_bound}]
We build an analytic exponential kernel $K(w)$ from $\omega_{\OK}$, apply Cauchy's theorem on an interior keyhole domain avoiding $r_M$, pass to the exhaustion limit at fixed $\lambda$, and optimize $\lambda$ over its quantized lattice.

First, fix $s$, $\epsilon \in (0,12)$, and $\lambda = 2\pi(2n+1)/P_{\OK}(s)$ ($n \in \Z_{>0}$), and define
\begin{equation}\label{eq:K_def}
K(w) \equiv \exp\!\Bigl[\lambda\bigl(\omega_{\OK}(w) + i\tilde{\omega}_{\OK}(w)\bigr)\Bigr], \qquad w \in \OK.
\end{equation}
When $w$ winds once counterclockwise around $\Gin$, $\tilde{\omega}_{\OK}$ increases by $P_{\OK}$, so $K$ is single-valued and holomorphic on $\OK$. Under $w \mapsto -w$, $\tilde{\omega}_{\OK}$ shifts by $P_{\mathrm{half}} = P_{\OK}/2$, making $K(-w) = -K(w)$ odd so the $+r$ and $-r$ positive cuts add constructively. On $(r_M, 1)$ we have $K(r) = e^{\lambda\omega_{\OK}(r)} > 0$, while $|K| = e^\lambda$ on $|w|=1$ and $|K| = 1$ on $\Gin$.

Next, apply Cauchy's theorem $\oint_{\partial D_{\eta,\eta',\eta''}} K(w)f(w)\,dw = 0$ on the interior keyhole domain $D_{\eta,\eta',\eta''} \subset \Ocut$ at fixed $\lambda$ (Figure~\ref{fig:geometry}(a)). Its boundary consists of four pieces: the outer circle $|w| = 1 - \eta'$; the inner keyhole $\mathcal{C}_\eta$ formed by arcs $|w| = r_\epsilon + \eta$, horizontal segments $\operatorname{Im} w = \pm\eta$ alongside $\pm[r_\epsilon, r_M]$, and semicircular caps of radius $\eta$ around $\pm r_M$; and upper/lower cut lips along $\pm[r_M+\eta, r_1-\eta'']$ closed by circles of radius $\eta''$ around $\pm r_1$. Keyhole exhaustion operates inside $H^\infty(\Ocut)$ without assuming boundary continuity at $r_M$.

Now send $\eta', \eta'' \to 0^+$ and then $\eta \to 0^+$ at fixed $\lambda$. Because $f$ is even, $K$ is odd, and $t + i0^+$ maps to $r - i0^+$, we have $f(r-i0^+) - f(r+i0^+) = 2i\rho_f(t(r))$ on $(r_M, r_1)$, so the $\pm r$ cut integrals combine to $4i\int_{r_M+\eta}^{r_1-\eta''} K(r)\rho_f(t(r))\,dr$. Estimating the remaining boundary integrals:
\begin{itemize}
\item On $\mathcal{C}_\eta$, continuity of $\omega_{\OK} = 0$ on $\Gin$ gives $\delta(\eta) \equiv \sup_{\mathcal{C}_\eta}\omega_{\OK} \to 0$, so $|K| \le e^{\lambda\delta(\eta)} \to 1$. With $|f| \le \Bbar(s)$, the semicircular caps contribute $O(\eta\Bbar e^{\lambda\delta(\eta)}) \to 0$, while the arcs and slit lips have total length converging to $2\pi r_\epsilon + 4(r_M-r_\epsilon)$, giving $\limsup_{\eta\to 0^+}|\int_{\mathcal{C}_\eta} K f\,dw| \le (2\pi r_\epsilon + 4(r_M-r_\epsilon))\Bbar(s)$.
\item On $|w|=1-\eta'$, Fatou's theorem for $f \in H^\infty(\Ocut)$ gives radial boundary values almost everywhere obeying $|f(e^{i\theta})| \le M_0$, so dominated convergence yields $\limsup_{\eta'\to 0^+}|\oint_{|w|=1-\eta'} K f\,dw| \le 2\pi e^\lambda M_0$.
\item Along $(r_M, r_1)$, nonnegativity of $K(r)\rho_f(t(r))$ gives monotone convergence to the integral $4\int_{r_M}^{r_1} e^{\lambda\omega_{\OK}(r)}\rho_f(t(r))\,dr$.
\end{itemize}
Dropping the nonnegative subintervals $[r_M, r_{2'}]$ and $[r_{1'}, r_1]$ and using $\omega_{\OK}(r) \ge \omega_{\OK}(r_{2'})$ on $[r_{2'}, r_{1'}]$ proves~\eqref{eq:keyhole_master}.

To deduce part~(b), apply~\eqref{eq:keyhole_master} to $f = F_s^{\mathrm{inel}}$ with $\Bbar(s) = \Bbar_{\mathrm{phys}}(s)$ and $\rho_f = \rho$ by Lemma~\ref{lem:Fel}(b). On $\JMR$, the Joukowsky Jacobian $|dr/dt| = r(t)/\sqrt{t(t+s-4)} = \frac{1}{2\sqrt{s}}(1 + O(s^{-1/2}))$ and the perimeter bound $2\pi r_\epsilon + 4(r_M - r_\epsilon) < 10$ convert~\eqref{eq:keyhole_master} into
\begin{equation}\label{eq:thm1_jacobian}
\frac{2\bigl(1 - O(s^{-1/2})\bigr)}{\sqrt{s}}\,e^{\lambda\omega_{\OK}(r_{2'})}\IMM(s) \le 2\pi e^\lambda M_0 + 10\,\Bbar_{\mathrm{phys}}(s).
\end{equation}
Choose $\lambda_*$ as the smallest odd-multiple lattice point obeying
\begin{equation}\label{eq:lam_star_def}
\lambda_* > \frac{1}{\omega_{\OK}(r_{2'})}\ln\!\left(\frac{10\sqrt{s}\,\Bbar_{\mathrm{phys}}(s)}{\IMM(s)}\right).
\end{equation}
Because the lattice spacing is $\Delta\lambda = 4\pi/P_{\OK}(s) = O_\epsilon(s^{-1/2})$, the left-hand side of~\eqref{eq:thm1_jacobian} exceeds $20\Bbar_{\mathrm{phys}}(s)$ for large $s$, forcing $2\pi e^{\lambda_*}M_0 \ge 10\Bbar_{\mathrm{phys}}(s)$ and hence $M_0(s) \ge \frac{5}{\pi}\Bbar_{\mathrm{phys}}(s)e^{-\lambda_*}$. Substituting~\eqref{eq:phys_budgets} for $\Bbar_{\mathrm{phys}}$, Assumption~(A3) for $\IMM(s) \ge C_0 s^{-3/2}$, Lemma~\ref{lem:omega}(c) for $\omega_{\OK}(r_{2'})$, and~\eqref{eq:sigma_M0} yields~\eqref{eq:thm1_sigma}.
\end{proof}

\subsection{Theorem 2: Fixed-Energy Positive-Legendre Saturation}
\label{sec:thm2}

We now prove that within the relaxed class $\Pplus(s,\epsilon; \Bbar, I_0)$ defined by prescribed polynomial budgets, fixed-energy partial-wave positivity cannot parametrically defeat Theorem~\ref{thm:lower_bound}. Our test function has the multiplicative form
\begin{equation}\label{eq:arch}
F_{\lambda,\sigma}(w) = c_{\mathrm{norm}}\,g_{\lambda,\sigma}(w)\,f_{\mathrm{MM}}(w) \in \Pplus(s,\epsilon; \Bbar, I_0),
\end{equation}
where $g_{\lambda,\sigma}$ produces forward-angle screening while maintaining nonnegative Legendre coefficients after lifting, and $f_{\mathrm{MM}}$ supplies the required positive discontinuity on $\JMR$. Set $\delta t_{\mathrm{MR}} \equiv t_{2'}-t_{1'} = (P_2-P_1)/(s-16)$ and define the normalized quadratic bump $\rho_{\mathrm{MM}}(t) \equiv \frac{6}{(\delta t_{\mathrm{MR}})^3}(t-t_{1'})(t_{2'}-t)$ on $\JMR$ (so $\int_{\JMR}\rho_{\mathrm{MM}}\,dt = 1$). Its even dispersive Cauchy transform is
\begin{equation}\label{eq:fMM_def}
f_{\mathrm{MM}}(w) \equiv \frac{1}{\pi}\int_{\JMR}\rho_{\mathrm{MM}}(t')\left(\frac{1}{t' - t(w)} + \frac{1}{t' - u(w)}\right)dt',
\end{equation}
where $t(w) = \frac{s-4}{2}\bigl(\frac{1}{2}(w+w^{-1})-1\bigr)$ and $u(w) = 4 - s - t(w)$. Changing variables to $z' = 1 + 2t'/(s-4) \in [z_{1'}, z_{2'}]$ gives $c_\ell[f_{\mathrm{MM}}] = \frac{2}{\pi}\int_{z_{1'}}^{z_{2'}}Q_\ell(z')\rho_{\mathrm{MM}}(t(z'))\,dz' \ge 0$ for all even $\ell \ge 0$. Because $\rho_{\mathrm{MM}}(t)$ is $C^1$ and vanishes linearly at both endpoints $t_{1'}, t_{2'}$, $f_{\mathrm{MM}}$ extends continuously to both lips of $\pm\JMR$ with a uniform bound $\sup_{\OK\setminus(\pm\JMR)}|f_{\mathrm{MM}}| \le C_J s$ for a constant $C_J = C_J(P_1, P_2) > 0$ independent of $s$.

As a warm-up, saturation is elementary on Martin and Roy's shrunken ellipse ($t_{\max} = t_M(s)$): multiplying $f_{\mathrm{MM}}(w)$ by a single Legendre polynomial $P_{2m}(z)$ keeps $c_\ell \ge 0$ by Adams's formula~\cite{Adams1878} and yields forward-to-boundary ratio $\sim \chi(z_M)^{-2m} \approx e^{-8m/\sqrt{s}}$, matching their $\exp[-\frac{\sqrt{s}}{4}\ln R]$ scaling directly. On the full fixed-$\epsilon$ ellipse $\Eeps$, however, $\sup_{\Eeps}|P_{2m}| \sim \chi(z_\epsilon)^{2m}$ grows exponentially faster than $\chi(z_M)^{2m}$, so a single polynomial fails and we replace $P_{2m}$ by a lifted conformal Gaussian wavepacket $g_{\lambda,\sigma}$.

\begin{theorem}[Fixed-energy positive-Legendre saturation on $\Pplus(s,\epsilon; \Bbar, I_0)$]\label{thm:nogo}
Fix $\epsilon \in (0,12)$ and any width parameter $\alpha > \alpha_{\mathrm{lo}}(\epsilon) \equiv q_{0,\infty}(\epsilon)^{-1} - 1$, where $q_{0,\infty}(\epsilon) = \sin(\pi/\sqrt{4+\epsilon})$. Let $\Bbar(s), I_0(s) > 0$ be prescribed budgets obeying three polynomial scaling conditions:
\begin{equation}\label{eq:budget_hyps}
I_0(s) \le C_{\mathrm{poly}}\,s^{K_1},
\qquad
\Bbar(s) \ge 2 C_J\,s\,I_0(s),
\qquad
\ln\!\left(\frac{\Bbar(s)}{\sqrt{s}\,I_0(s)}\right) = \Theta_\epsilon(\ln s),
\end{equation}
where $C_J$ is the seed bound above and $C_{\mathrm{poly}}, K_1 > 0$ are constants independent of $s$. In particular,~\eqref{eq:budget_hyps} holds for the physical budgets $(\Bbar_{\mathrm{phys}}(s), I_{\mathrm{phys}}(s))$ of~\eqref{eq:phys_budgets}. Then for all sufficiently large $s$, there exists a fixed-energy test function $F_{\lambda,\sigma} \in \Pplus(s,\epsilon; \Bbar, I_0)$ obeying:
\begin{enumerate}
\item[(i)] $0 \le c_\ell[F_{\lambda,\sigma}] \le \frac{1}{4\beta(s)}$ for every even $\ell \ge 0$;
\item[(ii)] $\rho_{F_{\lambda,\sigma}}(t) \ge 0$ on $[t_1(s), t_M(s)]$ with $\int_{\JMR}\rho_{F_{\lambda,\sigma}}(t)\,dt \ge I_0(s)$;
\item[(iii)] $\sup_{w \in \Ocut}|F_{\lambda,\sigma}(w)| \le \Bbar(s)$ on $\Ocut$; and
\item[(iv)] its forward value satisfies
\begin{equation}\label{eq:thm2_ceiling}
F_{\lambda,\sigma}(1) \le C_2(\epsilon)\,\bigl(1 + D_1(s)\bigr)\,I_0(s)\exp\!\left[-\frac{1+\alpha}{1+2\alpha}\,\frac{1-o(1)}{\omega_{\OK}(r_{2'})}\ln\!\left(\frac{\Bbar(s)}{\sqrt{s}\,I_0(s)}\right)\right],
\end{equation}
where $D_1(s) \equiv \Delta_{\lambda,\sigma}(1) \ge 0$ obeys $1 + D_1(s) = O_\epsilon((s^{3/4}\ln s)^{3/2})$. Consequently, $M_0^+(s) \le F_{\lambda,\sigma}(1)$, and letting $\alpha \downarrow \alpha_{\mathrm{lo}}(\epsilon)$ pushes the exponent ratio $\frac{1+\alpha}{1+2\alpha}$ arbitrarily close to
\begin{equation}\label{eq:best_ratio}
\frac{1}{2 - \sin(\pi/\sqrt{4+\epsilon})} \in \left(\frac{4+\sqrt{2}}{7},\, 1\right) \approx (0.7735,\, 1)
\qquad \forall \epsilon \in (0,12).
\end{equation}
In particular, no lower bound parametrically stronger than this stretched-exponential scale can be proved using only the constraints of $\Pplus(s,\epsilon; \Bbar, I_0)$.
\end{enumerate}
\end{theorem}

To construct the wavepacket $\Phi_{\lambda,\sigma}$, introduce the multi-valued conformal coordinate $G_{\OK}(w) \equiv 1 - \omega_{\OK}(w) - i\tilde{\omega}_{\OK}(w)$ on $\OK$, whose imaginary part shifts by $-P_{\mathrm{half}}$ under $w \mapsto -w$ and by $-P_{\OK} = -2P_{\mathrm{half}}$ around $\Gin$. Because $\cosh(z - 2\pi i n) = \cosh(z)$ for any integer $n$, choosing the quantized lattice $\mu_n \equiv 2\pi n/P_{\mathrm{half}}(s)$ makes every term $\cosh(\mu_n G_{\OK}(w))$ single-valued and even on $\OK$. For $\lambda \gg 1$ and $\sigma = \alpha\lambda$ ($\alpha > 0$), define
\begin{equation}\label{eq:Phi_def}
\Phi_{\lambda,\sigma}(w) \equiv \frac{1}{Z_{\lambda,\sigma}}\sum_{n=-\infty}^\infty e^{-(\mu_n - \lambda)^2/(4\sigma)}\cosh\!\bigl(\mu_n G_{\OK}(w)\bigr),
\qquad
Z_{\lambda,\sigma} \equiv \sum_{n=-\infty}^\infty e^{-(\mu_n - \lambda)^2/(4\sigma)}.
\end{equation}
The denominator $Z_{\lambda,\sigma}$ fixes $\Phi_{\lambda,\sigma}(1) = 1$, while the Gaussian weights concentrate the sum around $\mu_n \approx \lambda$ with width $\sqrt{2\sigma}$. The next three lemmas establish the geometry, monotonicity, and high-spin positivity of $\Phi_{\lambda,\sigma}$.

\begin{lemma}[Conformal rectangle equivalence and wavepacket estimates]\label{lem:Phi_basic}
\begin{enumerate}
\item[(a)] \textbf{Conformal rectangle.} On the fourth quadrant $\OK^{(4)} \equiv \{r_\epsilon < |w| < 1,\, -\pi/2 < \arg w < 0\}$, writing $w = e^{-x-iy}$ with $x \in (0,L)$ and $y \in (0,\pi/2)$ places $z = \cosh(x+iy)$ in the first quadrant of the $z$-plane. The holomorphic map $\zeta(w) \equiv i W_{\OK}(w) = -\tilde{\omega}_{\OK}(w) + i\omega_{\OK}(w) \equiv \psi + iv$ sends $\OK^{(4)}$ biholomorphically onto the open rectangle $R_{\mathrm{ann}} \equiv (0, \frac{1}{2}P_{\mathrm{half}})\times(0,1)$. Along $\partial\OK^{(4)}$, $\psi = |\tilde{\omega}_{\OK}|$ increases from $0$ to $\frac{1}{2}P_{\mathrm{half}}$ along $|w|=1$, stays constant ($=\frac{1}{2}P_{\mathrm{half}}$) along $-i[r_\epsilon, 1]$, decreases from $\frac{1}{2}P_{\mathrm{half}}$ to $\psi_{\max}^{\mathrm{ann}} \equiv |\tilde{\omega}_{\OK}(r_\epsilon-i0^+)|$ along $|w|=r_\epsilon$, decreases from $\psi_{\max}^{\mathrm{ann}}$ to $0$ along the lower slit lip $[r_\epsilon, r_M]$, and vanishes on $(r_M, 1)$.
\item[(b)] \textbf{Single-valuedness and Poisson summation.} Every term in~\eqref{eq:Phi_def} is single-valued, holomorphic, and even on $\OK$, with $\Phi_{\lambda,\sigma}(1) = 1$ and $|\Phi_{\lambda,\sigma}(e^{i\theta})| \le 1$ on $|w|=1$. Choosing the fundamental branch $|\tilde{\omega}_{\OK}| \le \frac{1}{2}P_{\mathrm{half}}$ and writing $u \equiv 1 - \omega_{\OK} \in [0,1]$, for all $\sigma P_{\mathrm{half}}^2 \ge 4$ the wavepacket satisfies three complementary estimates:
\begin{enumerate}
\item[(i)] \emph{Uniform additive estimate on $\{0 \le \omega_{\OK} \le 1,\, |\tilde{\omega}_{\OK}| \le \frac{1}{4}P_{\mathrm{half}}\}$:}
\begin{align}\label{eq:Poisson}
\Phi_{\lambda,\sigma}(w) &= \frac{1}{2}\bigl(e^{\lambda G_{\OK} + \sigma G_{\OK}^2} + e^{-\lambda G_{\OK} + \sigma G_{\OK}^2}\bigr) + R_{\mathrm{Pois}}(w), \nonumber\\
\bigl|R_{\mathrm{Pois}}(w)\bigr| &\le 5\,e^{\lambda u + \sigma u^2 - \sigma\tilde{\omega}_{\OK}^2 - \frac{1}{2}\sigma P_{\mathrm{half}}^2},
\end{align}
valid everywhere on this region, including at the zeros of $\cos(\lambda\tilde{\omega}_{\OK})$ on $|w|=1$ and $\sin(A\psi)$ on the slit.
\item[(ii)] \emph{Global bound on the far half $\{0 \le \omega_{\OK} \le 1,\, |\tilde{\omega}_{\OK}| \in [\frac{1}{4}P_{\mathrm{half}}, \frac{1}{2}P_{\mathrm{half}}]\}$:}
\begin{equation}\label{eq:Poisson_far}
\bigl|\Phi_{\lambda,\sigma}(w)\bigr| \le C_P'\,e^{\lambda u + \sigma u^2 - \frac{1}{16}\sigma P_{\mathrm{half}}^2} \le C_P'\,e^{\lambda+\sigma - \frac{1}{16}\sigma P_{\mathrm{half}}^2}
\qquad (P_{\mathrm{half}} = \Theta_\epsilon(\sqrt{s})).
\end{equation}
\item[(iii)] \emph{Uniform relative estimate away from $|w|=1$:} on $\{0 \le \omega_{\OK} \le 1 - c_0,\, |\tilde{\omega}_{\OK}| \le \frac{1}{4}P_{\mathrm{half}}\}$ for any $c_0 > 0$,
\begin{equation}\label{eq:Poisson_rel}
\Phi_{\lambda,\sigma}(w) = \frac{1}{2}e^{\lambda G_{\OK} + \sigma G_{\OK}^2}\Bigl(1 + O\bigl(e^{-2c_0\lambda} + e^{-\frac{1}{2}\sigma P_{\mathrm{half}}^2}\bigr)\Bigr).
\end{equation}
\end{enumerate}
\item[(c)] \textbf{Boundary norm and real-axis monotonicity.} As $\lambda \to \infty$, $\sup_{\Gin}|\Phi_{\lambda,\sigma}| = (\frac{1}{2}+o(1))e^{\lambda+\sigma} \equiv \Phi_{\max}$. On $(r_M, 1)$, $\Phi_{\lambda,\sigma}(r)$ is positive and strictly decreasing in $r$, and on $[r_{2'}, r_{1'}]$ obeys $\Phi_{\lambda,\sigma}(r) = (\frac{1}{2}+O(e^{-\lambda}))e^{\lambda(1-\omega_{\OK}(r))+\sigma(1-\omega_{\OK}(r))^2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We verify the rectangle biholomorphism by the Hopf Boundary Point Lemma and Argument Principle, and evaluate~\eqref{eq:Phi_def} by Poisson summation. For part~(a), reflection symmetry $\omega_{\OK}(\bar{w}) = \omega_{\OK}(w)$ and $\tilde{\omega}_{\OK}(\bar{w}) = -\tilde{\omega}_{\OK}(w)$ yields $\psi = -\tilde{\omega}_{\OK} > 0$ on $\OK^{(4)}$, while $\partial_n\omega_{\OK} = 0$ on $(r_M, 1)$ and $-i(r_\epsilon, 1)$. By the Hopf lemma, $\partial_n\omega_{\OK} > 0$ on $|w|=1$ and $\partial_n\omega_{\OK} < 0$ on the slit and inner arc. The Cauchy--Riemann equations then force $\psi$ to vary monotonically along $|w|=1$, $|w|=r_\epsilon$, and $[r_\epsilon, r_M]$, and stay constant on the symmetry segments. Thus $\zeta(\partial\OK^{(4)})$ traverses $\partial R_{\mathrm{ann}}$ once monotonically, so the Argument Principle guarantees a biholomorphism $\OK^{(4)} \to R_{\mathrm{ann}}$.

For part~(b), under $w \mapsto -w$ the shift $G_{\OK}(-w) = G_{\OK}(w) - iP_{\mathrm{half}}$ shifts $\mu_n G_{\OK}$ by $-2\pi i n$, making every $\cosh(\mu_n G_{\OK})$ single-valued and even on $\OK$. On $|w|=1$, $G_{\OK} = -i\tilde{\omega}_{\OK}$ gives $|\cosh(\mu_n G_{\OK})| = |\cos(\mu_n\tilde{\omega}_{\OK})| \le 1$, so $|\Phi_{\lambda,\sigma}(e^{i\theta})| \le 1 = \Phi_{\lambda,\sigma}(1)$. Applying Poisson summation with spacing $\Delta\mu = 2\pi/P_{\mathrm{half}}$ to $S_\pm(G_{\OK}) \equiv \sum_{n\in\Z} e^{-(\mu_n-\lambda)^2/(4\sigma)}e^{\pm\mu_n G_{\OK}}$ gives
\begin{equation*}
S_\pm(G_{\OK}) = \frac{\sqrt{4\pi\sigma}}{\Delta\mu}\sum_{m=-\infty}^\infty \exp\!\bigl(\lambda z_m^\pm + \sigma(z_m^\pm)^2\bigr),
\qquad
z_m^\pm \equiv \pm G_{\OK} - i m P_{\mathrm{half}},
\end{equation*}
and $Z_{\lambda,\sigma} = S_+(0) = \frac{\sqrt{4\pi\sigma}}{\Delta\mu}(1 + \varepsilon_Z)$ with $|\varepsilon_Z| \le 2\sum_{m=1}^\infty e^{-m^2\sigma P_{\mathrm{half}}^2} \le 3 e^{-\sigma P_{\mathrm{half}}^2}$ for $\sigma P_{\mathrm{half}}^2 \ge 4$. Writing $G_{\OK} = u - i\tilde{\omega}_{\OK}$ gives $\operatorname{Re}[\lambda z_m^\pm + \sigma(z_m^\pm)^2] = \pm\lambda u + \sigma u^2 - \sigma(\tilde{\omega}_{\OK} \pm m P_{\mathrm{half}})^2$. Separating the $m=0$ term in $\Phi_{\lambda,\sigma} = \frac{1}{2Z_{\lambda,\sigma}}(S_+ + S_-)$ produces~\eqref{eq:Poisson} with
\begin{align*}
R_{\mathrm{Pois}}(w) &= -\frac{\varepsilon_Z}{1+\varepsilon_Z}\cdot\frac{e^{\lambda G_{\OK}+\sigma G_{\OK}^2}+e^{-\lambda G_{\OK}+\sigma G_{\OK}^2}}{2} \\
&\quad + \frac{1}{2(1+\varepsilon_Z)}\sum_{m\neq 0}\Bigl(e^{\lambda z_m^++\sigma(z_m^+)^2}+e^{\lambda z_m^-+\sigma(z_m^-)^2}\Bigr).
\end{align*}
For $|\tilde{\omega}_{\OK}| \le \frac{1}{4}P_{\mathrm{half}}$ and $m \neq 0$, $(\tilde{\omega}_{\OK}\pm m P_{\mathrm{half}})^2 - \tilde{\omega}_{\OK}^2 \ge \frac{1}{2}m^2 P_{\mathrm{half}}^2$, establishing~\eqref{eq:Poisson} without dividing near zeros of the leading sum. For $|\tilde{\omega}_{\OK}| \in [\frac{1}{4}P_{\mathrm{half}}, \frac{1}{2}P_{\mathrm{half}}]$, every $m \in \Z$ obeys $(\tilde{\omega}_{\OK}\pm m P_{\mathrm{half}})^2 \ge \frac{1}{16}P_{\mathrm{half}}^2$ for $m=0$ and $\ge \frac{1}{4}m^2 P_{\mathrm{half}}^2$ for $|m|\ge 1$, giving~\eqref{eq:Poisson_far}. When $u \ge c_0 > 0$ and $|\tilde{\omega}_{\OK}| \le \frac{1}{4}P_{\mathrm{half}}$, the leading term $\frac{1}{2}e^{\lambda G_{\OK}+\sigma G_{\OK}^2}$ has nonvanishing modulus $\frac{1}{2}e^{\lambda u+\sigma u^2-\sigma\tilde{\omega}_{\OK}^2}$, dominating both $\frac{1}{2}e^{-\lambda G_{\OK}+\sigma G_{\OK}^2}$ by $e^{-2c_0\lambda}$ and $R_{\mathrm{Pois}}$ by $10 e^{-\frac{1}{2}\sigma P_{\mathrm{half}}^2}$, proving~\eqref{eq:Poisson_rel}.

For part~(c),~\eqref{eq:Poisson_rel} at $\omega_{\OK}=0$ combined with~\eqref{eq:Poisson_far} gives $\sup_{\Gin}|\Phi_{\lambda,\sigma}| = (\frac{1}{2}+o(1))e^{\lambda+\sigma}$. On $(r_M, 1)$, $G_{\OK}(r) = 1 - \omega_{\OK}(r) > 0$ decreases strictly in $r$ (since $\partial_v x_{\OK}(0,v) < 0$ by Lemma~\ref{lem:monotone}), so each positive term $e^{-(\mu_n-\lambda)^2/(4\sigma)}\cosh(\mu_n(1-\omega_{\OK}(r)))$ in~\eqref{eq:Phi_def} decreases in $r$ (strictly for $n\neq 0$). On $[r_{2'}, r_{1'}]$, $1-\omega_{\OK}(r) = 1 - O(s^{-1/4}) \ge \frac{1}{2}$, so~\eqref{eq:Poisson_rel} applies with $c_0 = \frac{1}{2}$.
\end{proof}

Let $w_{\OK}(\zeta) = e^{-\tau_{\OK}(\zeta)}$ be the holomorphic inverse of $\zeta(w) = \psi + iv$ from $R_{\mathrm{ann}}$ back to $\OK^{(4)}$, so $\tau_{\OK}(\zeta) = x_{\OK}(\zeta) + i y_{\OK}(\zeta) \equiv -\ln w_{\OK}(\zeta)$ has $x_{\OK} \in (0,L)$, $y_{\OK} \in (0,\pi/2)$, and $z = \cosh\tau_{\OK}(\zeta)$ in the first quadrant. On $\OK^{(4)}$ we have $G_{\OK}(w_{\OK}(\zeta)) = 1 - W_{\OK}(w_{\OK}(\zeta)) = 1 + i\zeta$. Set $A \equiv \lambda + 2\sigma = (1+2\alpha)\lambda$ and $\ell_{\mathrm{pk}} \equiv \lambda/(L q_0)$. As Figure~\ref{fig:geometry}(b) shows, $\partial R_{\mathrm{ann}}$ consists of five smooth segments: the left edge $\psi=0$, the top edge $v=1$, the right edge $\psi=\frac{1}{2}P_{\mathrm{half}}$, and the bottom edge $v=0$ split at $\psi_{\max}^{\mathrm{ann}}$ into the slit $(0, \psi_{\max}^{\mathrm{ann}})$ and the inner circle $(\psi_{\max}^{\mathrm{ann}}, \frac{1}{2}P_{\mathrm{half}})$. Inspecting all five segments proves simultaneous monotonicity of $x_{\OK}$ and $y_{\OK}$.

\begin{lemma}[Strong Minimum Principle monotonicity on $R_{\mathrm{ann}}$]\label{lem:monotone}
For every $(\psi,v) \in R_{\mathrm{ann}} = (0, \frac{1}{2}P_{\mathrm{half}})\times(0,1)$,
\begin{equation}\label{eq:dRe_x}
\frac{\partial x_{\OK}}{\partial\psi}(\psi,v) > 0,
\qquad
\frac{\partial y_{\OK}}{\partial\psi}(\psi,v) > 0.
\end{equation}
Consequently, for every $\ell \ge 0$ and $v \in (0,1)$, the real part of the saddle phase $H_\ell(\zeta) \equiv -(\ell+\frac{1}{2})\tau_{\OK}(\zeta) - \sigma\zeta^2 + i A\zeta$ decreases strictly in $\psi$,
\begin{equation}\label{eq:dRe_H}
\frac{\partial}{\partial\psi}\operatorname{Re} H_\ell(\psi+iv) = -\left(\ell+\frac{1}{2}\right)\frac{\partial x_{\OK}}{\partial\psi}(\psi,v) - 2\sigma\psi < 0
\qquad \forall \psi \in (0, \tfrac{1}{2}P_{\mathrm{half}}),
\end{equation}
and the horizontal contour derivative obeys the uniform $L^1$ bound
\begin{equation}\label{eq:L1_dtau}
\int_0^{P_{\mathrm{half}}/2} \bigl|\tau_{\OK}'(\psi+iv)\bigr|\,d\psi \le L + \frac{\pi}{2}
\qquad \forall\, v \in (0,1).
\end{equation}
\end{lemma}

\begin{proof}
We apply the Strong Minimum Principle to the two harmonic functions $h(\psi,v) \equiv \partial_\psi x_{\OK} = \operatorname{Re}\tau_{\OK}'(\psi+iv)$ and $g(\psi,v) \equiv \partial_\psi y_{\OK} = \operatorname{Im}\tau_{\OK}'(\psi+iv)$ on $R_{\mathrm{ann}}$ by checking all five boundary segments:
\begin{itemize}
\item Left edge ($\psi=0$, where $y=0$) and right edge ($\psi=\frac{1}{2}P_{\mathrm{half}}$, where $y=\pi/2$): $h = \partial_v y = 0$, while $x_{\OK}$ decreases from $a$ (or $L$) to $0$ as $v$ rises from $0$ to $1$, so $g = -\partial_v x > 0$.
\item Top edge ($v=1$, where $x=0$): $h = \partial_\psi x = 0$, while $y_{\OK}$ increases from $0$ to $\pi/2$, so $g = \partial_\psi y > 0$.
\item Bottom-right inner circle ($v=0$, $\psi \in (\psi_{\max}^{\mathrm{ann}}, \frac{1}{2}P_{\mathrm{half}})$, where $x=L$): $h = \partial_\psi x = 0$, while $y_{\OK}$ increases from $0$ to $\pi/2$, so $g = \partial_\psi y > 0$.
\item Bottom-left slit ($v=0$, $\psi \in (0, \psi_{\max}^{\mathrm{ann}})$, where $y=0$): $x_{\OK}$ increases from $a$ to $L$, so $h = \partial_\psi x > 0$ and $g = \partial_\psi y = 0$.
\end{itemize}
As shown in Appendix~\ref{app:highspin}, near the unfolded $90^\circ$ corner $\zeta = \psi_{\max}^{\mathrm{ann}} + \delta e^{i\phi}$ ($\phi \in [0,\pi]$) both $h$ and $g$ are nonnegative uniformly for all small $\delta > 0$, while at the four rectangle corners both remain bounded and nonnegative. Excising a small closed semicircle $\overline{B_\delta(\psi_{\max}^{\mathrm{ann}})}$ yields a domain on whose closure $h$ and $g$ are bounded, continuous, nonnegative on the boundary, and nonconstant; the classical Minimum Principle therefore forces $h > 0$ and $g > 0$ everywhere inside $R_{\mathrm{ann}}$ as $\delta \to 0^+$, proving~\eqref{eq:dRe_x} and~\eqref{eq:dRe_H}. Finally, $|\tau_{\OK}'| = \sqrt{h^2 + g^2} \le h + g$, so integrating over $\psi \in (0, \frac{1}{2}P_{\mathrm{half}})$ gives $(x_{\OK}(\frac{1}{2}P_{\mathrm{half}}, v) - x_{\OK}(0,v)) + \frac{\pi}{2} \le L + \frac{\pi}{2}$, proving~\eqref{eq:L1_dtau}.
\end{proof}

\begin{lemma}[High-spin positivity for all even $\ell \ge (1+\delta)\ell_{\mathrm{pk}}$]\label{lem:high_l}
Fix $\epsilon \in (0,12)$, $\alpha > 0$, and $\delta > 0$. For all sufficiently large $s$ and $\lambda = \Theta_\epsilon(s^{1/4}\ln s)$, the Legendre coefficients of $\Phi_{\lambda,\sigma}$ satisfy
\begin{equation}\label{eq:cl_pos}
c_\ell[\Phi_{\lambda,\sigma}] > 0 \qquad \text{for every even } \ell \ge (1+\delta)\ell_{\mathrm{pk}}.
\end{equation}
\end{lemma}

\begin{proof}
Without loss of generality we assume $\delta \in (0, 1]$ (since the conclusion weakens as $\delta$ increases). To keep every estimate uniform across all spins $\ell \ge (1+\delta)\ell_{\mathrm{pk}}$ at fixed large $s$, we track where the Froissart--Gribov saddle $v_*(\ell)$ sits inside $R_{\mathrm{ann}}$. At moderate high spin (Regime~I), $v_*(\ell)$ stays safely above the slit tip $v=0$ and a smooth horizontal level curve $\Gamma_{v_*}$ isolates a single positive real saddle. Once $\ell$ grows large enough that the saddle width overlaps the slit tip (Regime~IIa), we deform onto the real slit and evaluate the leading Gaussian-sine integral directly; finally, as $\ell \to \infty$ at fixed $s$ (Regime~IIb), we bypass Poisson summation and read positivity off the first positive lobe of the defining sine series~\eqref{eq:Phi_def}. Geometrically, the transition scales are set by the slit-tip curvature $\kappa_0 \equiv \partial_\psi^2 x_{\OK}(0,0) = \frac{\pi}{2}\frac{L q_0}{\sqrt{1-q_0^2}}(1+O_\epsilon(e^{-c_\epsilon\sqrt{s}}))$, which measures how fast $x_{\OK}(\psi, 0) - a \approx \frac{1}{2}\kappa_0\psi^2$ moves away from the tip along the slit. Define the three overlapping intervals
\begin{equation}\label{eq:three_regimes}
\text{I: } (1+\delta)\ell_{\mathrm{pk}} \le \ell \le \frac{A^2}{\kappa_0\ln\lambda},
\qquad
\text{IIa: } \frac{A^2}{\kappa_0\ln\lambda} \le \ell \le \frac{20 A^2\ln\lambda}{\kappa_0},
\qquad
\text{IIb: } \ell \ge \frac{20 A^2\ln\lambda}{\kappa_0}.
\end{equation}
We prove Regime~I here using the inverse-map uniformity estimates of Lemma~\ref{lem:inv_uniform} in Appendix~\ref{app:highspin}, and defer Regimes~IIa and~IIb to Appendix~\ref{app:highspin}.

In Regime~I, we deform the Froissart--Gribov contour onto a smooth closed level curve through the unique real saddle and suppress the off-saddle tail via Lemma~\ref{lem:monotone}. By Heine's identity and Cauchy's theorem, $c_\ell[\Phi_{\lambda,\sigma}] = \frac{1}{2\pi i}\oint_\gamma Q_\ell(z)\Phi_{\lambda,\sigma}(z)\,dz$ on any positively oriented closed curve $\gamma \subset \OK$ encircling $[-1,1]$ in the $z$-plane. Choose $\gamma$ to be the smooth closed level curve $\Gamma_{v_*} = \{\omega_{\OK} = v_*\}$ (Figure~\ref{fig:geometry}(a)), where $v_* = v_*(\ell) \in (0,1)$ is the unique real saddle solving
\begin{equation}\label{eq:saddle_eq}
A - 2\sigma v_* = \left(\ell + \frac{1}{2}\right)|\tau_{\OK}'(iv_*)|.
\end{equation}
Setting $k \equiv \ell + \frac{1}{2}$, uniqueness of $v_* \in (0, 1)$ follows without circularity because on $[0, 1]$ the derivative of $g_\ell(v) \equiv A - 2\sigma v - k|\tau_{\OK}'(iv)|$ obeys $g_\ell'(v) = -2\sigma - k\tau_{\OK}''(iv) \le -2\sigma + C_\epsilon k L \varepsilon_s < 0$ for all large $s$ throughout Regime~I (by~\eqref{eq:tau_diff} and $\tau_{\mathrm{strip}}''(iv) \ge 0$), while $g_\ell(0) = A > 0$ and $g_\ell(1) = \lambda - k L q_0(1+O_\epsilon(\varepsilon_s)) < -\frac{1}{2}\delta\lambda < 0$. Moreover, expanding the strip derivative~\eqref{eq:strip_derivs} at $v = 1 - \eta$ gives $|\tau_{\mathrm{strip}}'(i(1-\eta))| = L q_0\bigl(1 - \frac{\pi^2}{8}(1-q_0^2)\eta^2 + O_\epsilon(\eta^4)\bigr)$ while $A - 2\sigma(1-\eta) = \lambda(1 + 2\alpha\eta)$; combining with~\eqref{eq:tau_diff} yields $g_\ell(1 - \eta) < 0$ for $\eta = c(\epsilon,\alpha)\delta$ with $c(\epsilon,\alpha) \le \min(\frac{1}{4\alpha}, c'(\epsilon))$, establishing the uniform margin $1 - v_* \ge c(\epsilon,\alpha)\delta > 0$ (or $c(\epsilon,\alpha)\min(\delta,1)$ for general $\delta > 0$).

To fold the contour integral onto the first quadrant with verified sign and zero branch ambiguity, note that $\Phi_{\lambda,\sigma}(\bar{w}) = \overline{\Phi_{\lambda,\sigma}(w)}$ and realness of $\Phi_{\lambda,\sigma}$ on $|w|=1$ give $\Phi_{\lambda,\sigma}(1/w) = \Phi_{\lambda,\sigma}(w)$ on $|w|=1$, so $\Phi_{\lambda,\sigma}$ descends to a single-valued holomorphic function of $z = \frac{1}{2}(w+w^{-1})$ across $[-1,1]$ and throughout the interior of $\Gamma_{v_*}$ (justifying Heine's identity $c_\ell = \frac{1}{2}\int_{-1}^1 P_\ell(z)\Phi_{\lambda,\sigma}(z)\,dz$); moreover $\Phi_{\lambda,\sigma}(z)$ is real on the positive real axis $z > 1$ (since $\tilde{\omega}_{\OK} = 0$ on $(r_M, 1)$ and $Z_{\lambda,\sigma} > 0$). Hence the single-valued integrand $I(z) \equiv Q_\ell(z)\Phi_{\lambda,\sigma}(z)$ is holomorphic in an annular neighborhood of $\Gamma_{v_*}$, obeys Schwarz reflection $I(\bar z) = \overline{I(z)}$, and for even $\ell$ satisfies $I(-z) = -I(z)$ identically because~\eqref{eq:Ql_cauchy} gives $Q_\ell(-z) = -Q_\ell(z)$ on $\C\setminus[-1,1]$ while $\Phi$ is even. Splitting $\Gamma_{v_*}$ into its four symmetric quadrants $\Gamma_{v_*}^{(1)},\dots,\Gamma_{v_*}^{(4)}$: on Quadrant~2, writing $z'(t) = -\overline{z(t)}$ as $z(t)$ runs counterclockwise along $\Gamma_{v_*}^{(1)}$ traverses $\Gamma_{v_*}^{(2)}$ backwards, so $\int_{\Gamma_{v_*}^{(2)}} I(z')\,dz' = -\int_0^1 I(-\overline{z(t)})(-\overline{z'(t)}\,dt) = -\overline{\int_{\Gamma_{v_*}^{(1)}} I(z)\,dz}$, summing with Quadrant~1 to $2i\operatorname{Im}\int_{\Gamma_{v_*}^{(1)}} I(z)\,dz$. Quadrants~3 and~4 ($z' = -z$, $dz' = -dz$) double this because $I(-z)(-dz) = I(z)\,dz$, giving $c_\ell[\Phi_{\lambda,\sigma}] = \frac{2}{\pi}\operatorname{Im}\int_{\Gamma_{v_*}^{(1)}} I(z)\,dz$. By Lemma~\ref{lem:Phi_basic}(a), as $\psi$ increases from $0$ to $\frac{1}{2}P_{\mathrm{half}}$ along $\zeta = \psi + iv_*$, $y_{\OK}(\psi, v_*)$ increases from $0$ to $\frac{\pi}{2}$ with $x_{\OK} \in (0,L)$, so $z = \cosh\tau_{\OK}(\zeta)$ traverses $\Gamma_{v_*}^{(1)}$ counterclockwise from $+\cosh x_{\OK}(iv_*)$ to $+i\sinh x_{\OK}(\frac{1}{2}P_{\mathrm{half}}+iv_*)$ with $\tau_{\OK}'(iv_*) = +i|\tau_{\OK}'(iv_*)|$. Substituting $dz = \sinh(\tau_{\OK}(\zeta))\tau_{\OK}'(\zeta)\,d\psi$ turns the contour integral into a horizontal integral across the conformal rectangle, where $Q_\ell\sinh\tau_{\OK}$ supplies the exponential spin decay, $\tau_{\OK}'$ supplies the Jacobian (positive imaginary at $\psi=0$), and $\Phi_{\lambda,\sigma}$ supplies the Gaussian wavepacket:
\begin{equation}\label{eq:level_curve}
c_\ell[\Phi_{\lambda,\sigma}] = \frac{2}{\pi}\operatorname{Im}\int_0^{P_{\mathrm{half}}/2} Q_\ell\bigl(\cosh\tau_{\OK}(\zeta)\bigr)\sinh\bigl(\tau_{\OK}(\zeta)\bigr)\,\tau_{\OK}'(\zeta)\,\Phi_{\lambda,\sigma}\bigl(w_{\OK}(\zeta)\bigr)\,d\psi,
\end{equation}
where $\zeta = \psi + iv_*$. On $\psi \in [0, \frac{1}{4}P_{\mathrm{half}}]$, the uniform margin $1 - v_* \ge c(\epsilon,\alpha)\delta > 0$ allows the single-exponential estimate~\eqref{eq:Poisson_rel} with relative error $O(e^{-2c(\epsilon,\alpha)\delta\lambda} + e^{-\frac{1}{2}\sigma P_{\mathrm{half}}^2})$. On $[\frac{1}{4}P_{\mathrm{half}}, \frac{1}{2}P_{\mathrm{half}}]$, the far-half bound~\eqref{eq:Poisson_far} applies.

We next derive a self-contained uniform estimate for $Q_\ell(\cosh\tau)\sinh\tau$ on our contour strip $0 < x \le L \le \frac{1}{2}$, $|y| \le \frac{\pi}{2}$. Starting from Euler's integral representation for $\operatorname{Re}\tau = x > 0$,
\begin{equation}\label{eq:Ql_euler}
Q_\ell(\cosh\tau) = e^{-(\ell+1)\tau}\int_0^1 t^\ell (1-t)^{-1/2}(1 - e^{-2\tau}t)^{-1/2}\,dt,
\end{equation}
the inequality $|1 - e^{-2\tau}t| \ge 1 - e^{-2x}t \ge 2e^{-x}\sinh x$ combined with $B(\ell+1,\frac{1}{2}) < \sqrt{\pi/k} < \sqrt{\pi/\ell}$ (from the Gamma log-convexity bound $e_2 > 0$ verified directly below) yields the global bound
\begin{equation}\label{eq:Ql_global}
\bigl|Q_\ell(\cosh(x+iy))\bigr| \le Q_\ell(\cosh x) \le \sqrt{\frac{\pi}{2\ell\sinh x}}\,e^{-(\ell+\frac{1}{2})x}
\qquad \forall\, x > 0,\; y \in \R.
\end{equation}
To extract the uniform asymptotic form with $k \equiv \ell + \frac{1}{2}$, write $1 - e^{-2\tau}t = (1-e^{-2\tau})\xi$, where $\xi \equiv 1 + w_\tau(1-t)$ and $w_\tau \equiv e^{-2\tau}/(1-e^{-2\tau})$. Using principal square-root branches throughout, the factorizations $(1-e^{-2\tau}t)^{-1/2} = (1-e^{-2\tau})^{-1/2}\xi^{-1/2}$ and $\sqrt{\sinh\tau} = e^{\tau/2}(1-e^{-2\tau})^{1/2}/\sqrt{2}$ are single-valued and consistent on $x > 0, |y| \le \frac{\pi}{2}$ because $\operatorname{Re}(1-e^{-2\tau}t) > 0$, $\operatorname{Re}\xi > \frac{1}{2}$ (shown next), and $\operatorname{Re}\sinh\tau \ge 0$, giving $e^{-(\ell+1)\tau}(1-e^{-2\tau})^{-1/2}\sinh\tau = \frac{1}{\sqrt{2}}\sqrt{\sinh\tau}\,e^{-k\tau}$. Because the M\"obius map $\zeta \mapsto \zeta/(1-\zeta)$ sends the open unit disk $\{|\zeta| < 1\}$ onto the half-plane $\{\operatorname{Re} > -\frac{1}{2}\}$, setting $\zeta = e^{-2\tau}$ ($|\zeta| = e^{-2x} < 1$) gives $\operatorname{Re}\xi > 1 - \frac{1}{2}(1-t) \ge \frac{1}{2}$ for all $x > 0, y \in \R, t \in [0,1]$. Hence $|\sqrt{\xi}| > 2^{-1/2}$ and $\operatorname{Re}\sqrt{\xi} > \frac{1}{2}$, giving $|\sqrt{\xi}(1+\sqrt{\xi})| > \frac{3}{2\sqrt{2}}$, while $|w_\tau| = \frac{e^{-x}}{2|\sinh(x+iy)|} \le \frac{1}{e^{2x}-1} \le \frac{1}{2x}$. Thus $|(1+w_\tau(1-t))^{-1/2} - 1| \le \frac{\sqrt{2}}{3x}(1-t)$, and integrating against $t^\ell(1-t)^{-1/2}$ yields
\[
\left|\frac{\int_0^1 t^\ell(1-t)^{-1/2}(1+w_\tau(1-t))^{-1/2}\,dt}{B(\ell+1,\frac{1}{2})} - 1\right| \le \frac{\sqrt{2}}{6(\ell+\frac{3}{2})x} < \frac{1}{4kx}.
\]
Meanwhile, log-convexity of the Gamma function gives $\Gamma(k+\frac{1}{2})^2 < \Gamma(k)\Gamma(k+1)$ and $\Gamma(k+1)^2 < \Gamma(k+\frac{1}{2})\Gamma(k+\frac{3}{2})$, so $0 < e_2 \equiv 1 - \frac{\sqrt{k}\Gamma(\ell+1)}{\Gamma(\ell+3/2)} < 1 - (1+\frac{1}{2k})^{-1/2} < \frac{1}{4k}$. For $0 < x \le L \le \frac{1}{2}$, we have $e_2 < \frac{1}{4k} \le \frac{1}{8kx}$, so combining $(1+e_1)(1-e_2) - 1$ with $|e_1| < \frac{1}{4kx}$ gives $|E_\ell(\tau)| \le \frac{3}{8kx} + \frac{1}{16k^2 x} \le \frac{1}{2kx}$ for all $k \ge \frac{1}{2}$ (hence all $\ell \ge 1$), $0 < x \le L \le \frac{1}{2}$, and $|y| \le \frac{\pi}{2}$:
\begin{equation}\label{eq:LM_asymp}
Q_\ell(\cosh\tau)\sinh\tau = \sqrt{\frac{\pi}{2k}}\sqrt{\sinh\tau}\,e^{-k\tau}\bigl(1 + E_\ell(\tau)\bigr),
\qquad
\bigl|E_\ell(\tau)\bigr| \le \frac{1}{2kx}.
\end{equation}
At fixed $\tau$, expanding $(1+w_\tau(1-t))^{-1/2} = 1 - \frac{1}{2}w_\tau(1-t) + \dots$ and $B(\ell+1,\frac{1}{2})/\sqrt{\pi/k} = 1 - \frac{1}{8k} + \dots$ combines their $O(k^{-1})$ terms to $-\frac{2w_\tau+1}{8k} = -\frac{\coth\tau}{8k}$ (which has real-axis modulus $\frac{1}{8kx}(1+O(L^2))$ on $0 < x \le L$); the uniform bound~\eqref{eq:LM_asymp} suffices everywhere below. By Lemmas~\ref{lem:monotone} and~\ref{lem:inv_uniform} (applied with margin $\eta_0 = c(\epsilon,\alpha)\delta$), $\operatorname{Re}\tau_{\OK}(\psi+iv_*) \ge x_{\OK}(iv_*) \ge c_1(\epsilon,\alpha)\delta L$ along $\Gamma_{v_*}$, so $k\operatorname{Re}\tau_{\OK} \ge c_2(\epsilon,\alpha)\delta\lambda \to \infty$ and $|E_\ell| = O_{\epsilon,\alpha,\delta}(\lambda^{-1})$ uniformly across Regime~I.

Finally, we separate the saddle peak from the near and far tails along $\psi \in [0, \frac{1}{2}P_{\mathrm{half}}]$, substituting $G_{\OK}(w_{\OK}(\zeta)) = 1 + i\zeta$ so $e^{\lambda G_{\OK}+\sigma G_{\OK}^2} = e^{\lambda+\sigma}e^{-\sigma\zeta^2 + i A\zeta}$. By Lemma~\ref{lem:inv_uniform}(a) in Appendix~\ref{app:highspin} with $\eta_0 = c(\epsilon,\alpha)\delta$, $\tau_{\OK}(\zeta)$ is even and holomorphic on the entire rectangle $U_\rho = \{|\psi| \le \frac{1}{2}\psi_{\max}^{\mathrm{strip}},\, |v| \le 1\}$, covering every saddle $iv_*$ with $v_* \in (0, 1-c(\epsilon,\alpha)\delta]$. Uniformly over this vertical segment we have $\tau_{\OK}(iv_*) \in [c_1(\epsilon,\alpha)\delta L, a)$, $c_2(\epsilon)Lv_* \le |\tau_{\OK}'(iv_*)| \le C_2(\epsilon)Lv_*$, $c_3(\epsilon,\alpha)\delta L \le \tau_{\OK}''(iv_*) \le C_3(\epsilon)L$, $|\tau_{\OK}'''(iv_*)| \le C_4(\epsilon)Lv_*$, and $|\tau_{\OK}^{(4)}(\zeta)| \le C_5(\epsilon)L$ on $U_\rho$; moreover, since $\tau_{\OK}$ is real on the imaginary axis and even, $\tau_{\OK}'''(iv_*)$ is purely imaginary. Set $K_2 \equiv -H_\ell''(iv_*) = k\tau_{\OK}''(iv_*) + 2\sigma$, $\Delta\psi \equiv K_2^{-1/2}$, and $M \equiv (\ln\lambda)^{1/4}$. Because the saddle equation~\eqref{eq:saddle_eq} forces $k L v_* \asymp_{\epsilon,\alpha} \lambda$ across Regime~I while $k L \le A^2 L/(\kappa_0\ln\lambda) = \Theta_{\epsilon,\alpha}(\lambda^2/\ln\lambda)$, we obtain $\Delta\psi/v_* \le C(\epsilon,\alpha,\delta)(\ln\lambda)^{-1/2}$ and $\Delta\psi \le C'(\epsilon,\alpha,\delta)\lambda^{-1/2}$ uniformly across Regime~I:
\begin{itemize}
\item \emph{Peak window $\psi \in [0, M\Delta\psi]$:} Since $M\Delta\psi/v_* \le C(\epsilon,\alpha,\delta)(\ln\lambda)^{-1/4} \to 0$, Lemma~\ref{lem:inv_uniform}(c) and Taylor expansion give $|\tau_{\OK}'(\psi+iv_*)| = |\tau_{\OK}'(iv_*)|(1+O_\epsilon(\psi/v_*))$ together with the uniform phase estimate $\arg\tau_{\OK}'(\psi+iv_*) = \frac{\pi}{2} + O_\epsilon(\psi/v_*) = \frac{\pi}{2} + O_{\epsilon,\alpha,\delta}((\ln\lambda)^{-1/4})$. Simultaneously, $|\tau_{\OK}(\psi+iv_*) - x_{\OK}(iv_*)|/x_{\OK}(iv_*) = O_{\epsilon,\alpha,\delta}(M\Delta\psi) \to 0$ ensures $\sqrt{\sinh\tau_{\OK}} = \sqrt{\sinh x_{\OK}(iv_*)}(1 + o(1))$, while the purely imaginary cubic term and the quartic remainder satisfy $k|\tau_{\OK}'''(iv_*)|(M\Delta\psi)^3 = O_{\epsilon,\alpha,\delta}(M^3\lambda^{-1/2}) \to 0$ and $k L (M\Delta\psi)^4 = O_{\epsilon,\alpha,\delta}(M^4\lambda^{-1}) \to 0$. Thus the peak contributes a positive main integral
\[
I_{\mathrm{peak}} \ge c_0 e^{\lambda+\sigma}\sqrt{\frac{\sinh x_{\OK}(iv_*)}{k}}\,|\tau_{\OK}'(iv_*)|\Delta\psi\,e^{\operatorname{Re}H_\ell(iv_*)},
\]
with $|\tau_{\OK}'(iv_*)|\Delta\psi \ge c'(\epsilon,\alpha,\delta) L(\ln\lambda)^{3/2}/\lambda^2$ across Regime~I.
\item \emph{Near tail $\psi \in [M\Delta\psi, \lambda^{-1/4}]$:} On $[0, \lambda^{-1/4}] \subset U_\rho$, evenness of $\psi \mapsto \operatorname{Re}\tau_{\OK}(\psi+iv_*)$ (equivalently $\operatorname{Re}\tau_{\OK}'''(iv_*) = 0$) removes the cubic term and gives $\operatorname{Re}\tau_{\OK}(\psi+iv_*) - x_{\OK}(iv_*) \ge \frac{1}{4}\tau_{\OK}''(iv_*)\psi^2$ for large $\lambda$, while $|\tau_{\OK}(\psi+iv_*)-x_{\OK}(iv_*)| \le C_\epsilon L\lambda^{-1/4} \ll c_1(\epsilon,\alpha)\delta L \le x_{\OK}(iv_*)$ implies $|\sqrt{\sinh\tau_{\OK}(\psi+iv_*)}| \le (1+o(1))\sqrt{\sinh x_{\OK}(iv_*)}$. Hence $\operatorname{Re}H_\ell(\psi+iv_*) - \operatorname{Re}H_\ell(iv_*) \le -\frac{1}{4}K_2\psi^2$. Combining $|\tau_{\OK}'(\psi+iv_*)| \le |\tau_{\OK}'(iv_*)| + C_\epsilon L\psi$ with $L\Delta\psi/|\tau_{\OK}'(iv_*)| \lesssim_\epsilon \Delta\psi/v_* \to 0$ bounds the near tail by $O_{\epsilon,\alpha,\delta}(e^{-\frac{1}{4}(\ln\lambda)^{1/2}}) I_{\mathrm{peak}}$.
\item \emph{Far tail $\psi \in [\lambda^{-1/4}, \frac{1}{2}P_{\mathrm{half}}]$:} Combine~\eqref{eq:Ql_global} (with $|\sinh\tau_{\OK}| \le 2$ and $\sinh x_{\OK}(\psi+iv_*) \ge \sinh x_{\OK}(iv_*) \ge c_1(\epsilon,\alpha)\delta L$) with the uniform $L^1$ bound~\eqref{eq:L1_dtau}. On $[\lambda^{-1/4}, \frac{1}{4}P_{\mathrm{half}}]$, integrating $\partial_\psi\operatorname{Re}H_\ell < -2\sigma\psi$ from Lemma~\ref{lem:monotone} gives $\operatorname{Re}H_\ell(\psi+iv_*) \le \operatorname{Re}H_\ell(iv_*) - \alpha\lambda^{1/2}$, suppressing this piece relative to $I_{\mathrm{peak}}$ by $O_{\epsilon,\alpha}(\frac{\lambda^2}{\delta L^2}e^{-\alpha\lambda^{1/2}}) \to 0$. On $[\frac{1}{4}P_{\mathrm{half}}, \frac{1}{2}P_{\mathrm{half}}]$,~\eqref{eq:Poisson_far} and $x_{\OK}(\psi+iv_*) \ge x_{\OK}(iv_*)$ suppress the integral by $O_{\epsilon,\alpha}(\frac{\lambda^2}{\delta L^2}e^{-\frac{1}{16}\sigma P_{\mathrm{half}}^2}) \to 0$.
\end{itemize}
Because every implicit constant across Regimes~I, IIa, and~IIb depends only on $(\epsilon, \alpha, \delta)$ and not on $\ell$, a single threshold $s_0(\epsilon, \alpha, \delta)$ guarantees $c_\ell[\Phi_{\lambda,\sigma}] > 0$ for every even $\ell \ge (1+\delta)\ell_{\mathrm{pk}}$. Appendix~\ref{app:highspin} proves Lemma~\ref{lem:inv_uniform} and Regimes~IIa--IIb.
\end{proof}

We now assemble Theorem~\ref{thm:nogo} in four steps: lifting negative low spins, bounding the strip seed $f_{\mathrm{MM}}$, verifying positivity and strip normalization, and proving the domain and forward bounds.

\begin{proof}[Proof of Theorem~\ref{thm:nogo}]
\emph{Step 1 (Low-spin polynomial lifting).} Fix $\delta > 0$ small enough that $\alpha > \frac{1+\delta}{q_{0,\infty}(\epsilon)} - 1$, and set $L_{\mathrm{cut}} \equiv (1+\delta)\ell_{\mathrm{pk}} = \frac{(1+\delta)\lambda}{L q_0}$. Because $|\Phi_{\lambda,\sigma}(z)| \le 1$ on $z \in [-1,1]$, Cauchy--Schwarz gives $|c_\ell[\Phi_{\lambda,\sigma}]| \le (2\ell+1)^{-1/2}$. Define the finite even polynomial lift and lifted wavepacket
\begin{equation}\label{eq:lift_def}
\Delta_{\lambda,\sigma}(z) \equiv \sum_{\substack{\ell < L_{\mathrm{cut}}\text{ even} \\ c_\ell[\Phi_{\lambda,\sigma}] < 0}} (2\ell+1)\bigl(-c_\ell[\Phi_{\lambda,\sigma}]\bigr)\,P_\ell(z),
\qquad
g_{\lambda,\sigma}(w) \equiv \Phi_{\lambda,\sigma}(w) + \Delta_{\lambda,\sigma}(z(w)).
\end{equation}
Every term in $\Delta_{\lambda,\sigma}$ has positive coefficient $-c_\ell[\Phi_{\lambda,\sigma}]$, cancelling all negative modes below $L_{\mathrm{cut}}$ to zero. Lemma~\ref{lem:high_l} therefore gives $c_\ell[g_{\lambda,\sigma}] \ge 0$ for every even $\ell \ge 0$. At $z=1$, $D_1(s) \equiv \Delta_{\lambda,\sigma}(1) \le \sum_{\ell < L_{\mathrm{cut}}} \sqrt{2\ell+1} = O(L_{\mathrm{cut}}^{3/2}) = O_\epsilon((s^{3/4}\ln s)^{3/2})$ is polynomial in $s$. On $\overline{\Eeps}$, Lemma~\ref{lem:Fel}(a) ($|P_\ell(z)| \le e^{\ell L}$) gives
\begin{equation}\label{eq:lift_tiny}
\frac{\sup_{\overline{\Eeps}}|\Delta_{\lambda,\sigma}|}{\Phi_{\max}} \le C L_{\mathrm{cut}}^{3/2}\exp\!\left[-\lambda\!\left(1 + \alpha - \frac{1+\delta}{q_0}\right)\right] \longrightarrow 0
\end{equation}
exponentially as $\lambda \to \infty$; this decay is what fixes the lower width threshold $\alpha > \alpha_{\mathrm{lo}}(\epsilon) = q_{0,\infty}(\epsilon)^{-1} - 1$. Because $P_\ell(z) \ge 1$ and $P_\ell'(z) > 0$ for real $z \ge 1$, while $z(r)$ decreases in $r \in (0,1)$, both $\Phi_{\lambda,\sigma}(r)$ (Lemma~\ref{lem:Phi_basic}(c)) and $\Delta_{\lambda,\sigma}(z(r))$ are positive and strictly decreasing in $r$ on $(r_M, 1)$. Hence $g_{\lambda,\sigma}(r)$ decreases strictly on $[r_{2'}, r_{1'}]$ and obeys $\sup_{\Gin}|g_{\lambda,\sigma}| = (1+o(1))\Phi_{\max}$.

\emph{Step 2 (Bounds on the strip seed $f_{\mathrm{MM}}$).} Direct evaluation of~\eqref{eq:fMM_def} gives $f_{\mathrm{MM}}(1) = \frac{1}{4\pi}(1+O(s^{-1}))$ and $c_\ell[f_{\mathrm{MM}}] \ge 0$ for all even $\ell \ge 0$. Because every point $w \in \Gin$ lies either on $[t_M(s), 4+\epsilon]$ or on $\partial\Eeps$, its distance from $\JMR \subset [t_1, t_{2'}]$ is at least $t_M - t_{2'} \sim 32/\sqrt{s}$, yielding $\sup_{\Gin}|f_{\mathrm{MM}}| \le C_M\sqrt{s}$, alongside the lip bound $\sup_{\OK\setminus(\pm\JMR)}|f_{\mathrm{MM}}| \le C_J s$ noted above.

\emph{Step 3 (Positivity and strip normalization).} Set $F_{\lambda,\sigma}(w) \equiv c_{\mathrm{norm}}\,g_{\lambda,\sigma}(w)\,f_{\mathrm{MM}}(w)$ with $c_{\mathrm{norm}} \equiv I_0(s)/g_{\lambda,\sigma}(r_{1'})$. By Adams's Clebsch--Gordan formula~\cite{Adams1878}, the product $P_{\ell_1}(z)P_{\ell_2}(z) = \sum_\ell \langle\ell_1 0,\ell_2 0|\ell 0\rangle^2 P_\ell(z)$ has nonnegative coefficients and preserves parity, so $c_\ell[F_{\lambda,\sigma}] \ge 0$ for every even $\ell \ge 0$. Because $g_{\lambda,\sigma}(r)$ decreases on $[r_{2'}, r_{1'}]$, $c_{\mathrm{norm}}g_{\lambda,\sigma}(r) \ge I_0(s)$ across $\JMR$. Integrating against $\rho_{\mathrm{MM}}$ gives $\int_{\JMR}\rho_{F_{\lambda,\sigma}}(t)\,dt \ge I_0(s)$ and proves~(ii).

\emph{Step 4 (Domain bound, unitarity cap, and forward estimate).} Choose $\lambda$ to saturate the prescribed budget $\Bbar(s)$ on $\Gin$ by setting $\sup_{\Gin}|g_{\lambda,\sigma}|/g_{\lambda,\sigma}(r_{1'}) = \Bbar(s)/(C_M\sqrt{s}\,I_0(s))$. Using $\omega_{\OK}(r_{1'}) = \omega_{\OK}(r_{2'})(1+O_\epsilon(s^{-1/2}))$ and the third condition in~\eqref{eq:budget_hyps}, this solves asymptotically to
\begin{equation}\label{eq:lam_choice}
\lambda = \frac{1-o(1)}{(1+2\alpha)\omega_{\OK}(r_{1'})}\ln\!\left(\frac{\Bbar(s)}{C_M\sqrt{s}\,I_0(s)}\right) = \Theta_\epsilon(s^{1/4}\ln s).
\end{equation}
Because $g_{\lambda,\sigma}$ is holomorphic on $\OK$ and $f_{\mathrm{MM}}$ has cuts only on $\pm\JMR$, the product $F_{\lambda,\sigma}$ is holomorphic on $\Omega_{\mathrm{MM}} \equiv \OK \setminus (\pm\JMR) \supset \Ocut$. We bound $|F_{\lambda,\sigma}|$ on each of the three pieces of $\partial\Omega_{\mathrm{MM}}$:
\begin{enumerate}
\item On $\Gin$: $|F_{\lambda,\sigma}| \le c_{\mathrm{norm}}\sup_{\Gin}|g_{\lambda,\sigma}|\sup_{\Gin}|f_{\mathrm{MM}}| = \Bbar(s)$ by~\eqref{eq:lam_choice}.
\item On both lips of $\pm\JMR$: since $\lambda(\omega_{\OK}(r_{1'})-\omega_{\OK}(r_{2'})) = O_\epsilon(s^{-1/2}\ln s) \to 0$, we have $c_{\mathrm{norm}}g_{\lambda,\sigma}(r) = (1+o(1))I_0(s)$ across $\JMR$, so $|F_{\lambda,\sigma}|_{\JMR} \le (1+o(1))C_J s\,I_0(s) \le \Bbar(s)$ by the second condition in~\eqref{eq:budget_hyps}.
\item On $|w|=1$: since $F_{\lambda,\sigma} \in \Pplus$, $|F_{\lambda,\sigma}(e^{i\theta})| \le F_{\lambda,\sigma}(1)$. Substituting the bound $c_{\mathrm{norm}} \le 2 I_0(s)\,e^{-\lambda(1+\alpha)(1-o(1))}$ into $F_{\lambda,\sigma}(1) = c_{\mathrm{norm}}(1+D_1(s))f_{\mathrm{MM}}(1)$ gives~\eqref{eq:thm2_ceiling}--\eqref{eq:best_ratio} of~(iv). Both $I_0(s) \le C_{\mathrm{poly}} s^{K_1}$ and $1 + D_1(s) = O_\epsilon((s^{3/4}\ln s)^{3/2})$ grow at most polynomially in $s$, whereas the exponential in~\eqref{eq:thm2_ceiling} decays as $\exp[-c s^{1/4}\ln s]$, so $F_{\lambda,\sigma}(1) \to 0$ as $s \to \infty$. For all sufficiently large $s$, this implies both $F_{\lambda,\sigma}(1) < \Bbar(s)$ and $F_{\lambda,\sigma}(1) < 1/4$, which guarantees $c_\ell[F_{\lambda,\sigma}] \le F_{\lambda,\sigma}(1)/(2\ell+1) \le 1/(4\beta(s))$ and proves~(i).
\end{enumerate}
By the Maximum Modulus Principle on $\Omega_{\mathrm{MM}}$, $\sup_{\Ocut}|F_{\lambda,\sigma}| \le \Bbar(s)$, proving~(iii) and completing the proof.
\end{proof}

\section{Quantitative Comparison and Screening Anatomy}
\label{sec:anatomy}

This section evaluates our analytic bounds quantitatively against Martin and Roy~\cite{MartinRoy2017}, visualizes the forward-angle screening mechanism via finite-energy convex optimization, and compares our results with~\cite{GLTZ2026}.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_exponent_comparison.pdf}
\caption{\textbf{Quantitative bounds and the fixed-energy saturation barrier (leading asymptotic exponents only).} \textbf{(a)} Leading $s^{1/4}\ln s$ exponent coefficient $\mathcal{C}_N(\epsilon) = (\frac{N}{2}\sqrt{4+\epsilon}+3)/c_\omega(\epsilon)$ of Theorem~\ref{thm:lower_bound} versus ellipse extension $\epsilon \in (0,12)$ for $N=2$ (solid navy) and $N=3$ (dashed teal); red stars mark interior minima below $\epsilon = 12$. \textbf{(b)} Leading asymptotic suppression exponent $-\ln\sigma_{\mathrm{inel}}$ versus $s$ for $N=2$ (omitting unknown prefactors and $o(1)$ corrections): Martin and Roy's $(9/8)\,s^{1/2}\ln s$ term (dashed crimson), Theorem~\ref{thm:lower_bound} at $\epsilon_* \approx 6.71$ (solid navy), Theorem~\ref{thm:nogo}'s positive-Legendre construction (dash-dotted purple, factor $0.71$), and an illustrative power-law scale $5\ln s$ (dotted green) inside the shaded region not excluded by fixed-energy $\Pplus(s,\epsilon_*)$ positivity alone.}
\label{fig:bounds}
\end{figure}

\subsection{Interior Optimum in $\epsilon$ and Comparing the Exponents}

Within our Lemma~\ref{lem:Fel} elastic bound, taking the widest possible analyticity ellipse ($\epsilon \uparrow 12$) is not optimal. As Figure~\ref{fig:bounds}(a) shows, the leading coefficient $\mathcal{C}_N(\epsilon) = (\frac{N}{2}\sqrt{4+\epsilon}+3)/c_\omega(\epsilon)$ diverges as $\epsilon \to 0^+$ where $c_\omega(\epsilon) \to 0$, and also turns upward near $\epsilon \uparrow 12$ because our unitarity-split bound $\Bbar_{\mathrm{phys}} \sim s^{\frac{N}{2}\sqrt{4+\epsilon}+1}$ grows faster than $c_\omega(\epsilon)$ improves. Balancing the two effects produces an interior minimum well clear of the $\epsilon \uparrow 12$ divergence of $C_{\mathrm{el}}(\epsilon)$:
\begin{itemize}
\item For $N=2$, $\mathcal{C}_2(\epsilon)$ attains its minimum $\mathcal{C}_2(\epsilon_*) \approx 4.249$ at $\epsilon_* \approx 6.71$, compared with $4.387$ as $\epsilon \uparrow 12$.
\item For $N=3$, the optimum shifts to $\epsilon_* \approx 5.78$ with $\mathcal{C}_3(\epsilon_*) \approx 5.345$, compared with $5.640$ as $\epsilon \uparrow 12$.
\end{itemize}
This interior minimum is a property of our Lemma~\ref{lem:Fel} upper bound rather than an intrinsic threshold of physical QFT.

Figure~\ref{fig:bounds}(b) compares the leading asymptotic suppression exponents across $10^2 \le s \le 10^6$ for $N=2$ at $\epsilon_* \approx 6.71$. Comparing leading asymptotic terms alone, Martin and Roy's $(9/8)\,s^{1/2}\ln s$ and Theorem~\ref{thm:lower_bound}'s $4.25\,s^{1/4}\ln s$ cross near $s \approx 203$ and separate by an order of magnitude by $s = 10^6$. At moderate energies, unknown prefactors and $O(\ln\ln s/\ln s)$ corrections remain significant, so this leading-term crossover does not fix where the finite-energy bounds cross, and~\eqref{eq:thm1_sigma} stays stretched-exponentially small. Comparing Theorem~\ref{thm:nogo} with Theorem~\ref{thm:lower_bound} involves two factors: the Gaussian width limit $[2 - q_0(\epsilon_*)]^{-1} \approx 0.847$ in~\eqref{eq:best_ratio}, and the logarithm shift between $\ln(\sqrt{s}\,\Bbar_{\mathrm{phys}}/I_{\mathrm{phys}}) \sim (\frac{N}{2}\sqrt{4+\epsilon}+3)\ln s$ in Theorem~\ref{thm:lower_bound} and $\ln(\Bbar_{\mathrm{phys}}/(\sqrt{s}\,I_{\mathrm{phys}})) \sim (\frac{N}{2}\sqrt{4+\epsilon}+2)\ln s$ in Theorem~\ref{thm:nogo}. At $N=2, \epsilon_* \approx 6.71$, their product is $0.847 \times (5.272/6.272) \approx 0.712$, leaving a $\sim 29\%$ order-one gap in the leading exponent coefficient while placing every power-law bound $O(\ln s)$ outside the reach of $\Pplus$.

\subsection{Numerical Anatomy of Forward-Angle Wavepacket Screening}

To visualize how positive partial waves screen the Mahoux--Martin strip at finite energy---and to test whether the intermediate ellipse-dominance class $\Cdom$ narrows the gap between $\Csup$ and $\Pplus$---we solved the scale-normalized convex problem
\begin{equation}\label{eq:opt_prob}
I_{\mathrm{MM}}^{\max}(R) \equiv \max_{f \in \mathcal{C}} \int_{\JMR}\rho_f(t)\,dt
\quad\text{subject to}\quad
f(1) = 1,\; \sup_{w \in \Gin}|f(w)| \le R,\; \rho_f \ge 0\text{ on }\JMR,
\end{equation}
for $\mathcal{C} \in \{\Csup, \Cdom, \Pplus\}$ across $100 \le s \le 800$ and $10^1 \le R \le 10^6$, where $R = \Bbar/M_0$. Discretization, solver settings, and validation checks appear in Appendix~\ref{app:numerics} and the ancillary code bundle. Figure~\ref{fig:anatomy} displays the representative slice $s = 400$, $\epsilon = 10$.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig3_wavepacket_anatomy.pdf}
\caption{\textbf{Physical anatomy of fixed-energy positive-Legendre screening ($s=400$, $\epsilon=10$).} Nested classes: $\Csup$ ($|f(e^{i\theta})|\le M_0$) $\supset$ $\Cdom$ ($|f(re^{i\theta})|\le f(r)$) $\supset$ $\Pplus$ ($c_\ell \ge 0$). \textbf{(a)} Maximal strip integral $I_{\mathrm{MM}}^{\max}(R)$ at fixed $M_0 = 1$ versus $R = \Bbar/M_0$, compared against the slit-annulus slope $1 - \omega_{\OK}(r_{2'}) = 0.675$ (dashed crimson); inset shows $I_{\sup}/I_{\Pplus}$ stays order-one across five decades of $R$. \textbf{(b)} Physical profile $f(e^{i\theta})/M_0$ versus rescaled angle $\theta/L$ at $R=10^6$: the $\Csup$ optimizer oscillates at unit amplitude (dashed navy), whereas the $\Pplus$ optimizer localizes within $\theta \lesssim L$ (solid purple). Inset: partial-wave weights $(2\ell+1)c_\ell$ of the $\Pplus$ optimizer peak just above $\ell_{\mathrm{pk}} = \ln R/(L q_0) \approx 42$.}
\label{fig:anatomy}
\end{figure}

Figure~\ref{fig:anatomy} reveals two clear features of fixed-energy screening. First, Panel~(a) shows that ellipse-wise real-point dominance ($\Cdom$) tracks the scalar sup-norm relaxation ($\Csup$) to within a fraction of a percent across the entire tested range (at $R=10^6$, finite discretization and solver tolerances produce a $0.23\%$ reversal between the numerical values of $I_{\mathrm{dom}}$ and $I_{\sup}$, consistent with numerical error in the exact nesting $I_{\mathrm{dom}} \le I_{\sup}$), indicating that real-axis dominance on concentric ellipses adds little beyond the sup-norm shadow. Meanwhile the positive-Legendre cone $\Pplus$ exhibits similar scaling over the sampled range (fitted log-log slopes $0.675$ for $\Csup$ and $0.657$ for $\Pplus$ across $10^2 \le R \le 10^6$, compared with the slit-annulus guide $1 - \omega_{\OK}(r_{2'}) = 0.675$) with an order-one, slowly evolving ratio $I_{\sup}/I_{\Pplus} \in [1.16, 1.50]$ at $s=400$, decreasing gently from $1.47$ at $s=100$ to $1.33$ at $s=800$ at fixed $R=10^4$. Second, Panel~(b) exhibits the screening geometry directly: rather than oscillating across all scattering angles like the $\Csup$ optimizer, the $\Pplus$ optimizer focuses its amplitude into a narrow forward diffractive cone $\theta \lesssim L(s,\epsilon) = O(s^{-1/2})$ and concentrates its partial-wave weight tightly above $\ell_{\mathrm{pk}} = \ln R/(L q_0)$, matching the analytic wavepacket mechanism of Theorem~\ref{thm:nogo}.

\subsection{Comparison with Fixed-Energy Aks Screening in \cite{GLTZ2026}}
\label{sec:gltz_comparison}

G\"um\"u\c{s}, Leflot, Tourkine, and Zhiboedov~\cite{GLTZ2026} (Section~5.2 and Appendix~C) introduced \emph{Aks screening} in their neural-network study of the coupled nonlinear double-spectral equations (Atkinson--Mandelstam system). In their rigid-screening model, one freezes the elastic double discontinuity $\rho_{\mathrm{el}}$ and asks how large a multi-particle double discontinuity $\rho_{\mathrm{MP}}$ supported above the multi-particle Landau curve $t_{\mathrm{MP}}(s) \to 16$ must be to cancel the first $J_{\max}$ partial-wave inelasticities. Approximating $Q_J$ by powers of $u(z) = \chi(z)^{-1}$ and using extremal Chebyshev polynomials $T_{J_{\max}}$, they obtain $\|\rho_{\mathrm{MP}}(s,\cdot)\| \gtrsim B(s)^{J_{\max}}$ up to $s$-dependent prefactors, where $R(s) = u(z_{\mathrm{el}})/u(z_{\mathrm{MP}}) = 1 + O(s^{-1/2})$ maps to $B(s) = \chi(2R(s)-1) = 1 + O(s^{-1/4})$.

Table~\ref{tab:gltz_compare} contrasts~\cite{GLTZ2026} with the present work. Both studies encounter a $s^{-1/2} \to s^{-1/4}$ square-root opening governed by Joukowsky/Chebyshev geometry, yet they answer distinct questions. What is new here beyond~\cite{GLTZ2026} is: (i) a uniform large-$s$ lower bound on the total physical inelastic cross section $\sigma_{\mathrm{inel}}(s)$ on $\Eeps$ with the sign-indefinite cut beginning at $t_M(s) \to 4$ (Theorem~\ref{thm:lower_bound}), together with elastic-split control (Lemma~\ref{lem:Fel}) and keyhole exhaustion in $H^\infty(\Ocut)$; and (ii) a constructive all-spin saturation theorem on $\Pplus(s,\epsilon; \Bbar, I_0)$ (Theorem~\ref{thm:nogo}) obeying $0 \le c_\ell \le 1/(4\beta)$ for every even spin $\ell$ uniformly in $s$. Conversely,~\cite{GLTZ2026} studies the nonlinear double-spectral system numerically near $t_{\mathrm{MP}}(s) \to 16$ and injects two-particle-reducible inelasticity profiles into the primal semidefinite bootstrap.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}p{2.7cm}p{5.5cm}p{5.7cm}@{}}
\toprule
Feature & G\"um\"u\c{s}--Leflot--Tourkine--Zhiboedov~\cite{GLTZ2026} & Present work (Theorems~\ref{thm:lower_bound} and~\ref{thm:nogo}) \\
\midrule
Central quantity & Norm $\|\rho_{\mathrm{MP}}(s,\cdot)\|$ needed to cancel low-spin moments $J \le J_{\max}$. & Large-$s$ lower bound on total $\sigma_{\mathrm{inel}}(s)$ plus a saturation construction for $M_0(s)$. \\
Screening region & Multi-particle support above $t_{\mathrm{MP}}(s) \to 16$. & Sign-indefinite cut $[t_M(s), 4+\epsilon]$ inside $\Eeps$, beginning at $t_M(s) \to 4$. \\
Positivity construction & No construction with $c_\ell \ge 0$ for every spin $\ell$. & All-spin positive-Legendre wavepacket $F_{\lambda,\sigma} \in \Pplus$ with $0 \le c_\ell \le 1/(4\beta)$ for all even $\ell$. \\
Uniformity & Fixed-energy large-$J_{\max}$ moment estimates with $s$-dependent prefactors. & Uniform large-$s$ asymptotic theorems with error budgets. \\
\bottomrule
\end{tabular}
\caption{Comparison between the rigid Aks-screening analysis of~\cite{GLTZ2026} (Section~5.2 and Appendix~C) and Theorems~\ref{thm:lower_bound}--\ref{thm:nogo}.}\label{tab:gltz_compare}
\end{table}

\section{Discussion, Limitations, and Open Questions}
\label{sec:discussion}

Together, Theorems~\ref{thm:lower_bound} and~\ref{thm:nogo} delineate the power and limits of fixed-energy cut-ellipse analyticity and partial-wave positivity for quantitative Aks bounds. Under the uniform cut-lip bound~(A1) of Section~\ref{sec:setup}, excising $[t_M(s), 4+\epsilon]$ as an internal slit improves Martin and Roy's $\exp[-c\sqrt{s}\ln s]$ lower bound to $\exp[-c'(\epsilon)s^{1/4}\ln s]$. Simultaneously, within the relaxed fixed-energy class $\Pplus(s,\epsilon; \Bbar, I_0)$, forward-localized positive-Legendre wavepackets screen the Mahoux--Martin strip down to the same $s^{1/4}\ln s$ scale up to an order-one factor, suggesting a concrete forward-localization mechanism behind near-elastic solutions in $2\to 2$ S-matrix bootstraps~\cite{Paulos2019,GLTZ2026}.

Our slit-annulus bound also extends naturally to $I=1$ pion scattering. Section~V of Martin and Roy~\cite{MartinRoy2017} constructs five linear combinations of $t$-channel isospin amplitudes whose double-spectral densities are positive on $[t_1(s), t_M(s)]$. Provided Assumption~(A1) holds for each such combination up to both lips of $[t_M(s), 4+\epsilon]$, Theorem~\ref{thm:lower_bound}(a) upgrades their bounds on $\sigma_{\mathrm{inel}}^{(1)}$, $\sigma_{\mathrm{inel}}^{(2)}$, and $\sigma_{\mathrm{inel}}^{\pi^0\pi^0}$ to the same $s^{1/4}\ln s$ exponent; checking the required isospin cut bounds is left for future work.

We summarize the boundaries of our results in five points:
\begin{enumerate}
\item \emph{Conditional on cut-lip boundedness.} Theorem~\ref{thm:lower_bound} relies on Assumption~(A1) up to both lips of $[t_M(s), 4+\epsilon]$ (Section~\ref{sec:setup}); if boundedness is assumed only on the shrunken ellipse $t_{\max} = t_M(s)$, the upgrade does not apply.
\item \emph{No power-law bound on $\sigma_{\mathrm{inel}}(s)$.} Even after the square-root improvement in the exponent, Theorem~\ref{thm:lower_bound} remains stretched-exponentially small and far below physical cross sections.
\item \emph{Relaxed fixed-energy test functions, not full QFT amplitudes.} As defined in Section~\ref{sec:setup}, Theorem~\ref{thm:nogo} constructs fixed-energy test absorptive parts inside $\Pplus$; it does not build full crossing-symmetric amplitudes across all $s$, nor does it impose same-energy nonlinear compatibility linking $F_s^{\mathrm{el}}$ and $F_s^{\mathrm{inel}}$ through shared partial waves $f_\ell(s)$.
\item \emph{Asymptotic rather than threshold-region control.} Both theorems hold at large $s \gg (6+32/\epsilon)^2$ and do not fix sharp bounds near the $s = 16$ inelastic threshold or where finite-energy bounds cross Martin and Roy's bound.
\item \emph{Residual order-one exponent gap.} Relative to the physical budgets~\eqref{eq:phys_budgets}, Theorem~\ref{thm:nogo} leaves an order-one multiplicative gap ($\approx 0.71$ at $N=2, \epsilon_* \approx 6.71$) rather than establishing equality of optimal constants.
\end{enumerate}

These boundaries point to three open questions. First, inside $\Pplus(s,\epsilon)$, can non-Gaussian positive-Legendre wavepackets close the residual order-one gap all the way to $1$, or does partial-wave positivity impose a permanent penalty below $\Csup$? Second, at a single energy $s$, does reinstating nonlinear compatibility between $F_s^{\mathrm{el}}$ and $F_s^{\mathrm{inel}}$ through shared partial waves $f_\ell(s)$ obstruct forward-localized screening? Third, how strongly does coupling distinct energies through fixed-$t$ dispersion relations, Roy equations, elastic unitarity on $4 < s < 16$, or $2\to 4$ unitarity~\cite{TourkineZhiboedov2023,GLTZ2026} lift quantitative lower bounds on particle production toward a power law?

\appendix
\section{Slit-Strip Harmonic Measure, Barrier Bound, and Finite-$s$ Expansion}
\label{app:harmonic}

This appendix supplies the four-step conformal derivation of~\eqref{eq:Wstrip}, the barrier proof of Lemma~\ref{lem:omega}(b), and the finite-$s$ expansion behind~\eqref{eq:omega_asymp}.

\paragraph{Four-step conformal derivation of~\eqref{eq:Wstrip}.}
On $\mathcal{S} = \{\tau = x - iy : 0 < x < L\} \setminus [a, L]$, compose four conformal maps: (1) $Z = e^{i\pi\tau/L}$; (2) $T = (Z-1)/(Z+1) = i\tan(\frac{\pi\tau}{2L})$; (3) $V = T/\sqrt{T^2 + h_0^2}$ with $h_0 = \tan(\frac{\pi a}{2L})$ and positive branch for $T>0$; and (4) $W_{\mathrm{strip}} = \frac{1}{i\pi}\ln\frac{V-v_0}{V+v_0}$ with $v_0 = (1+h_0^2)^{-1/2} = \cos(\frac{\pi a}{2L})$ and $\operatorname{Im}\ln \in (0,\pi)$ on $\operatorname{Im} V > 0$. Table~\ref{tab:conformal} tracks every boundary segment through this chain. From $e^{i\pi W_{\mathrm{strip}}} = (V-v_0)/(V+v_0)$, we obtain
\begin{equation}\label{eq:app_cos2}
\cos^2\!\left(\frac{\pi}{2}W_{\mathrm{strip}}\right) = \frac{(1 + e^{i\pi W_{\mathrm{strip}}})^2}{4 e^{i\pi W_{\mathrm{strip}}}} = \frac{V^2}{V^2 - v_0^2} = \frac{T^2(1+h_0^2)}{h_0^2(T^2 - 1)} = \frac{\sin^2(\frac{\pi\tau}{2L})}{\sin^2(\frac{\pi a}{2L})},
\end{equation}
using $T^2 = -\tan^2(\frac{\pi\tau}{2L})$, $T^2 - 1 = -\sec^2(\frac{\pi\tau}{2L})$, and $h_0^2/(1+h_0^2) = q_0^2$. Taking the holomorphic square root with $\operatorname{Re} W_{\mathrm{strip}} \in (0,1)$ on $(0,a)$ yields~\eqref{eq:Wstrip} and Lemma~\ref{lem:omega}(a).

\begin{table}[h]
\centering
\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
Segment of $\partial\mathcal{S}$ & Image in $T = i\tan(\frac{\pi\tau}{2L})$ & Image in $V = T/\sqrt{T^2+h_0^2}$ & Value of $W_{\mathrm{strip}}$ \\
\midrule
Outer edge $x=0$, $y\in\R$ & $(-1, 1)$ & $(-v_0, v_0)$ & $\operatorname{Re} W_{\mathrm{strip}} = 1$ \\
Inner edge $x=L$, $y\in\R$ & $(-\infty, -1) \cup (1, \infty)$ & $(-1, -v_0) \cup (v_0, 1)$ & $\operatorname{Re} W_{\mathrm{strip}} = 0$ \\
Slit lips $y = 0^\pm$, $x\in[a,L]$ & Both sides of $[i h_0, i\infty)$ & $(-\infty, -1] \cup [1, \infty)$ & $\operatorname{Re} W_{\mathrm{strip}} = 0$ \\
Symmetry $y=0$, $x\in(0,a)$ & $(0, i h_0)$ & Positive imag.\ axis $i(0,\infty)$ & $\operatorname{Im} W_{\mathrm{strip}} = 0$ \\
\bottomrule
\end{tabular}
\caption{Boundary correspondence of the four-step conformal map establishing~\eqref{eq:Wstrip}, with $h_0 = \tan\frac{\pi a}{2L}$, $v_0 = \cos\frac{\pi a}{2L}$, and $q_0 = \sin\frac{\pi a}{2L}$.}\label{tab:conformal}
\end{table}

\paragraph{Harmonic barrier comparison.}
Consider the harmonic difference $d(x,y) \equiv \omega_{\OK}(e^{-x+iy}) - \omega_{\mathrm{strip}}(x-iy)$ on the rectangle $Q = (0,L)\times(0,\pi/2)$ representing $\OK^{(1)}$. It vanishes on $x=0$, $x=L$, and the slit $y=0, x \in [a,L]$; obeys $\partial_y d(x,0) = 0$ on $(0,a)$ by reflection; and satisfies $|d(x,\pi/2)| \le 1$ on $y=\pi/2$. The nonnegative harmonic Fourier series
\begin{equation}\label{eq:app_barrier}
B(x,y) \equiv \frac{4}{\pi}\sum_{m=0}^\infty \frac{\sin((2m+1)\pi x/L)}{2m+1}\frac{\cosh((2m+1)\pi y/L)}{\cosh((2m+1)\pi^2/(2L))}
\end{equation}
vanishes on $x=0$ and $x=L$, obeys $\partial_y B(x,0) = 0$, and equals $1$ on $y=\pi/2$. Extending $B \pm d$ evenly across $y=0$ onto the slit rectangle $y \in (-\pi/2, \pi/2)$ and applying the Maximum Principle yields $|d(x,y)| \le B(x,y)$. Evaluating at $y=0$ proves Lemma~\ref{lem:omega}(b).

\paragraph{Finite-$s$ expansion of $\omega_{\OK}(r_{2'})$.}
Expanding $x(t) = -\ln r(t) = \operatorname{arccosh}(1 + 2t/(s-4))$ as $s \to \infty$ gives
\begin{align}\label{eq:app_a_x2p}
L &= \frac{2\sqrt{4+\epsilon}}{\sqrt{s}} + O_\epsilon(s^{-3/2}),
\qquad
a = \frac{4}{\sqrt{s}} + \frac{16}{s} + \frac{208}{3}\,s^{-3/2} + O(s^{-2}), \nonumber\\
x_{2'} &= \frac{4}{\sqrt{s}} + \left(\frac{112}{3} + \frac{P_2}{2}\right)s^{-3/2} + O(s^{-5/2}),
\qquad
a - x_{2'} = \frac{16}{s}\left[1 + \left(2 - \frac{P_2}{32}\right)s^{-1/2} + O(s^{-1})\right],
\end{align}
while $\frac{\pi a}{2L} = \gamma(1 + 4s^{-1/2} + O_\epsilon(s^{-1}))$ with $\gamma = \pi/\sqrt{4+\epsilon}$. Writing
\begin{equation}\label{eq:eta2p}
\frac{\sin(\frac{\pi x_{2'}}{2L})}{q_0} = \cos\!\left(\frac{\pi(a-x_{2'})}{2L}\right) - \cot\!\left(\frac{\pi a}{2L}\right)\sin\!\left(\frac{\pi(a-x_{2'})}{2L}\right) \equiv 1 - \eta_{2'},
\end{equation}
the leading term $\eta_{2'} \sim \frac{\pi(a-x_{2'})}{2L}\cot\gamma \sim \frac{4\pi\cot\gamma}{\sqrt{4+\epsilon}}\,s^{-1/2}$ enters $\frac{2}{\pi}\arccos(1-\eta_{2'}) = \frac{2\sqrt{2}}{\pi}\eta_{2'}^{1/2}(1 + \frac{1}{12}\eta_{2'} + \dots)$ directly as $c_\omega(\epsilon)\,s^{-1/4}$. Collecting all relative $O(s^{-1/2})$ terms gives the subleading coefficient $b_1(\epsilon, P_2) = 1 - \frac{P_2}{64} - \gamma\tan\gamma - \frac{5}{3}\gamma\cot\gamma$, completing Lemma~\ref{lem:omega}.

\section{Corner Check, Inverse-Map Uniformity, and High-Spin Regimes IIa--IIb}
\label{app:highspin}

This appendix completes three technical pieces used in Section~\ref{sec:thm2}: the unfolded $90^\circ$ corner check for Lemma~\ref{lem:monotone}, the inverse-map uniformity and slit-transfer lemma (Lemma~\ref{lem:inv_uniform}) used in Lemma~\ref{lem:high_l}, and the high-spin positivity proofs for Regimes~IIa and~IIb.

\paragraph{Unfolded $90^\circ$ corner in Lemma~\ref{lem:monotone}.}
In $R_{\mathrm{ann}}$ (Figure~\ref{fig:geometry}(b)), the point $\zeta = \psi_{\max}^{\mathrm{ann}}$ on $v=0$ corresponds to the $90^\circ$ intersection of the slit $[r_\epsilon, r_M]$ ($\operatorname{Im}\tau_{\OK} = 0$) and the inner circle $|w|=r_\epsilon$ ($\operatorname{Re}\tau_{\OK} = L$) in $\OK^{(4)}$. Setting $u \equiv (\zeta - \psi_{\max}^{\mathrm{ann}})^{1/2}$ maps a small interior half-disk around $\psi_{\max}^{\mathrm{ann}}$ conformally onto a quarter-disk $\{|u| < r_0, \arg u \in (0, \pi/2)\}$, with $\operatorname{Re}(\tau_{\OK} - L) = 0$ on $\arg u = 0$ and $\operatorname{Im}(\tau_{\OK} - L) = 0$ on $\arg u = \pi/2$. Schwarz reflection across both axes extends $\tau_{\OK}(\psi_{\max}^{\mathrm{ann}} + u^2) - L$ to an odd analytic function of $u$ on $|u| < r_0$ with purely imaginary Taylor coefficients, $\tau_{\OK}(\zeta) - L = i\sum_{m=0}^\infty \alpha_{2m+1}(\zeta - \psi_{\max}^{\mathrm{ann}})^{m+1/2}$ ($\alpha_{2m+1} \in \R$, $\alpha_1 = C > 0$, since $\phi=0$ sends $\tau_{\OK}-L$ onto $+i(0,\infty)$). Differentiating and setting $\zeta = \psi_{\max}^{\mathrm{ann}} + \delta e^{i\phi}$ ($\phi \in [0,\pi]$) gives
\begin{align}\label{eq:corner_sign}
h(\zeta) = \operatorname{Re}\tau_{\OK}'(\zeta)
&= \sin\!\left(\frac{\phi}{2}\right)\left[\frac{C}{2\sqrt{\delta}} - \sum_{m=1}^\infty \left(m+\frac{1}{2}\right)\alpha_{2m+1}\,\delta^{m-1/2}\,U_{2m-2}\!\left(\cos\frac{\phi}{2}\right)\right] \nonumber\\
&= \sin\!\left(\frac{\phi}{2}\right)\left[\frac{C}{2\sqrt{\delta}} + O(\sqrt{\delta})\right] \ge 0, \\
g(\zeta) = \operatorname{Im}\tau_{\OK}'(\zeta)
&= \cos\!\left(\frac{\phi}{2}\right)\left[\frac{C}{2\sqrt{\delta}} + \sum_{m=1}^\infty (-1)^{m-1}\left(m+\frac{1}{2}\right)\alpha_{2m+1}\,\delta^{m-1/2}\,U_{2m-2}\!\left(\sin\frac{\phi}{2}\right)\right] \nonumber\\
&= \cos\!\left(\frac{\phi}{2}\right)\left[\frac{C}{2\sqrt{\delta}} + O(\sqrt{\delta})\right] \ge 0, \label{eq:corner_sign_g}
\end{align}
uniformly for all $\phi \in [0,\pi]$ and small $\delta > 0$, since the Chebyshev polynomials satisfy $|U_{2m-2}(s)| \le 2m-1$ on $[-1,1]$. Excising a small closed semicircle $\overline{B_\delta(\psi_{\max}^{\mathrm{ann}})}$ yields a domain on whose closure both $h$ and $g$ are continuous and nonnegative on the boundary, without sign flips near $\phi = 0$ or $\phi = \pi$. At the four rectangle corners of $R_{\mathrm{ann}}$, both remain bounded and nonnegative: at $\zeta = 0$, $\tau_{\OK}(\zeta) = a + \frac{1}{2}\kappa_0\zeta^2 + O(\zeta^4)$ gives $h = \kappa_0\psi \to 0$ and $g = \kappa_0 v \to 0$, while at the remaining three $90^\circ$ corners Schwarz reflection makes $\tau_{\OK}'$ analytic through each corner. Sending $\delta \to 0^+$ completes Lemma~\ref{lem:monotone}.

\paragraph{Inverse-map uniformity and global slit transfer.}
We now upgrade the harmonic-measure barrier bound of Lemma~\ref{lem:omega}(b) to uniform control of the inverse conformal map $\tau_{\OK}(\zeta)$ across the entire vertical segment $v \in [0,1]$ and across the full slit up to both tip and corner.

\begin{lemma}[Rescaled inverse-map uniformity, slit transfer, and peak phase]\label{lem:inv_uniform}
Fix $\epsilon \in (0,12)$ and set $\rho \equiv \frac{1}{2}\psi_{\max}^{\mathrm{strip}} = \frac{1}{\pi}\operatorname{arccosh}(1/q_0) = \Theta_\epsilon(1)$ and $U_\rho \equiv \{\zeta = \psi + iv : |\psi| \le \rho,\, |v| \le 1\}$. Let $\tau_{\mathrm{strip}}(\zeta) = \frac{2L}{\pi}\arcsin\!\bigl(q_0\cosh(\frac{\pi}{2}\zeta)\bigr)$ be the inverse of $i W_{\mathrm{strip}}$. Then for all sufficiently large $s$ (with $\varepsilon_s \equiv e^{-\pi^2/(4L)} = O_\epsilon(e^{-c_\epsilon\sqrt{s}})$):
\begin{enumerate}
\item[(a)] \textbf{Uniformity on a neighborhood of $[0,i]$.} Both $\tau_{\mathrm{strip}}(\zeta)$ and $\tau_{\OK}(\zeta)$ extend as even holomorphic functions to all of $U_\rho$, obeying
\begin{equation}\label{eq:tau_diff}
\sup_{\zeta \in U_\rho}\bigl|\tau_{\OK}^{(k)}(\zeta) - \tau_{\mathrm{strip}}^{(k)}(\zeta)\bigr| \le C_k(\epsilon)\,L\,\varepsilon_s
\qquad (k = 0,1,2,3,4).
\end{equation}
In particular, $\sup_{U_\rho}|\tau_{\OK}^{(k)}| \le C_k'(\epsilon)L$ for $k = 2, 3, 4$, and for any fixed margin $\eta_0 \in (0, 1)$, uniformly across the vertical segment $v \in [0, 1 - \eta_0]$ we have $x_{\OK}(iv) \ge c_1(\epsilon)\eta_0 L$, $c_2(\epsilon)Lv \le |\tau_{\OK}'(iv)| \le C_2(\epsilon)Lv$, $c_3(\epsilon)\eta_0 L \le \tau_{\OK}''(iv) \le C_3(\epsilon)L$, and $|\tau_{\OK}'''(iv)| \le C_4(\epsilon)Lv$.
\item[(b)] \textbf{Global slit quadratic lower bound.} Along the slit $v=0$, $\psi \in [0, \psi_{\max}^{\mathrm{ann}}]$,
\begin{equation}\label{eq:global_slit_convex}
x_{\OK}(\psi, 0) - a \ge \frac{1}{2}\kappa_0\bigl(1 - O_\epsilon(\varepsilon_s)\bigr)\psi^2
\qquad \forall\, \psi \in [0, \psi_{\max}^{\mathrm{ann}}].
\end{equation}
\item[(c)] \textbf{Uniform peak phase.} There exists a small constant $c_0(\epsilon) > 0$ such that for every $v_* \in (0, 1-\eta_0]$ and every $\psi \in [0, \min(\rho, c_0(\epsilon)v_*)]$,
\begin{equation}\label{eq:peak_phase}
\arg\tau_{\OK}'(\psi + iv_*) = \frac{\pi}{2} - \frac{\tau_{\OK}''(iv_*)}{|\tau_{\OK}'(iv_*)|}\psi + O_\epsilon\!\left(\frac{\psi^2}{v_*^2}\right) = \frac{\pi}{2} + O_\epsilon\!\left(\frac{\psi}{v_*}\right).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Rescale the logarithmic strip to order-one width by setting $\hat\tau \equiv \tau/L = \hat x + i\hat y$, so $\OK^{(4)}$ becomes the tall rectangle $\widehat Q_s = (0,1)\times(0, \hat Y_s)$ with $\hat Y_s = \frac{\pi}{2L} = \Theta_\epsilon(\sqrt{s})$ and slit tip $\hat a_s = a/L = \frac{2}{\sqrt{4+\epsilon}} + O_\epsilon(s^{-1/2}) \in (\frac{1}{2}, 1)$. On the fixed-height sub-rectangle $\widehat Q_{\mathrm{loc}} \equiv (0,1)\times(0,4)$ (which strictly contains the image of $U_{3\rho/2}$ and the entire slit $[\hat a_s, 1]$), the Fourier barrier~\eqref{eq:app_barrier} bounds the harmonic difference $d(\hat x, \hat y) \equiv \omega_{\OK}(e^{-L(\hat x+i\hat y)}) - \omega_{\mathrm{strip}}(L(\hat x-i\hat y))$ uniformly by $|d| \le C_0 e^{-\pi(\hat Y_s - 4)} \le C_1\varepsilon_s$.

We extend $d$ harmonically across every boundary segment of $\widehat Q_{\mathrm{loc}}$ by Schwarz reflection: oddly across $\hat x = 0$, $\hat x = 1$, and the slit $(\hat a_s, 1)$; evenly across the Neumann segment $(0, \hat a_s)$. Near the slit tip $\hat a_s$, unfolding via $\xi = \sqrt{\hat a_s - \hat\tau}$ turns the slit into $\operatorname{Re}\xi = 0$ (Dirichlet) and $(0, \hat a_s)$ into $\operatorname{Im}\xi = 0$ (Neumann); reflecting evenly across $\operatorname{Im}\xi = 0$ and oddly across $\operatorname{Re}\xi = 0$ extends $d$ harmonically to a fixed disk $|\xi| < r_1(\epsilon)$ with $|d| \le C_1\varepsilon_s$. Near the $90^\circ$ corner $\hat\tau = 1$, odd reflection across both $\hat x = 1$ and $\hat y = 0$ extends $d$ harmonically to a fixed disk $|\hat\tau - 1| < r_2(\epsilon)$ with $|d| \le C_1\varepsilon_s$. Interior Cauchy estimates on these reflected disks bound the harmonic difference $d$ and its holomorphic completion $D = \widehat W_{\OK} - \widehat W_{\mathrm{strip}}$ (normalized by $\operatorname{Im} D = 0$ on $(0, \hat a_s)$) together with all derivatives uniformly by $O_\epsilon(\varepsilon_s)$, including in the $\xi$-chart at the tip and in the $\hat\tau$-chart at the corner.

For part~(a), on $U_{3\rho/2}$ we have $|q_0\cosh(\frac{\pi}{2}\zeta)| \le q_0\cosh(\frac{3\pi}{4}\rho) < 1 - c_0(\epsilon)$, so the rescaled strip inverse $\hat\tau_{\mathrm{strip}}(\zeta) = \frac{2}{\pi}\arcsin(q_0\cosh(\frac{\pi}{2}\zeta))$ is even and holomorphic on $U_{3\rho/2}$. Near $\zeta = 0$, $\xi(\hat\tau_{\mathrm{strip}}(\zeta)) = i\sqrt{\hat\kappa_0^{\mathrm{strip}}/2}\,\zeta(1+O(\zeta^2))$ is an odd holomorphic diffeomorphism, so the composition $\Phi_s(\zeta) \equiv i\widehat W_{\OK}(\hat\tau_{\mathrm{strip}}(\zeta)) = \zeta + i D(\hat\tau_{\mathrm{strip}}(\zeta))$ is an odd holomorphic map on $U_{3\rho/2}$ with $|\Phi_s(\zeta) - \zeta| \le C\varepsilon_s$. By Cauchy's estimates and the inverse function theorem for large $s$, $\Phi_s^{-1}(\zeta) = \zeta + \tilde E_s(\zeta)$ is odd and holomorphic on $U_\rho$ with $|\tilde E_s^{(k)}| \le \tilde C_k\varepsilon_s$. Hence $\hat\tau_{\OK}(\zeta) = \hat\tau_{\mathrm{strip}}(\Phi_s^{-1}(\zeta))$ is even and holomorphic on $U_\rho$ and satisfies~\eqref{eq:tau_diff} upon multiplying by $L$. Direct differentiation of $\hat\tau_{\mathrm{strip}}(\zeta)$ along $\zeta = iv$ ($v \in [0,1]$) gives
\begin{equation}\label{eq:strip_derivs}
|\hat\tau_{\mathrm{strip}}'(iv)| = \frac{q_0\sin(\frac{\pi}{2}v)}{\sqrt{1 - q_0^2\cos^2(\frac{\pi}{2}v)}},
\qquad
\hat\tau_{\mathrm{strip}}''(iv) = \frac{\pi}{2}\,\frac{q_0(1-q_0^2)\cos(\frac{\pi}{2}v)}{\bigl(1 - q_0^2\cos^2(\frac{\pi}{2}v)\bigr)^{3/2}}.
\end{equation}
For $v \in [0, 1 - \eta_0]$ we have $q_0 v \le |\hat\tau_{\mathrm{strip}}'(iv)| \le \frac{\pi q_0}{2\sqrt{1-q_0^2}}v$ and $\hat\tau_{\mathrm{strip}}''(iv) \ge c'(\epsilon)\eta_0 > 0$. Because $\hat\tau_{\OK}$ is even, $\hat\tau_{\OK}'''(0) = 0$, so $|\hat\tau_{\OK}'''(iv)| \le (\sup_{U_\rho}|\hat\tau_{\OK}^{(4)}|)\,v \le C_4(\epsilon)v$; transferring~\eqref{eq:strip_derivs} via~\eqref{eq:tau_diff} proves all derivative bounds in~(a).

For part~(b), along the slit $\hat x \in [\hat a_s, 1]$ ($\hat y = 0^+$), Cauchy--Riemann gives $d\psi/d\hat x = \partial_{\hat y}\omega$, so $\psi_{\OK}(\hat x) - \psi_{\mathrm{strip}}(\hat x) = \int_{\hat a_s}^{\hat x} \partial_{\hat y} d(t, 0^+)\,dt$. In the reflected tip disk $|\xi| \le r_1/2$ (where $\xi = i\eta$, $\eta = \sqrt{\hat x - \hat a_s}$), $|\partial_{\operatorname{Re}\xi} d| \le C\varepsilon_s$ and $d\hat x/(2\sqrt{\hat x - \hat a_s}) = d\eta$ yield $|\psi_{\OK}(\hat x) - \psi_{\mathrm{strip}}(\hat x)| \le C\varepsilon_s\sqrt{\hat x - \hat a_s} \le C'\varepsilon_s\,\psi_{\mathrm{strip}}(\hat x)$. On the remaining segment $[\hat a_s + r_1^2/4, 1]$---including up to the $90^\circ$ corner $\hat x = 1$, where double odd reflection bounds $|\partial_{\hat y} d(\hat x, 0^+)| \le C''\varepsilon_s$ uniformly---we have $\psi_{\mathrm{strip}}(\hat x) \ge c_2(\epsilon) > 0$. Combining both pieces gives $|\psi_{\OK}(\hat x) - \psi_{\mathrm{strip}}(\hat x)| \le C_*\varepsilon_s\,\psi_{\mathrm{strip}}(\hat x)$ for every $\hat x \in (\hat a_s, 1]$. Meanwhile, in the strip map~\eqref{eq:Wstrip}, points on the slit obey $\sin(\frac{\pi\hat x}{2}) = q_0\cosh(\frac{\pi}{2}\psi_{\mathrm{strip}})$; concavity of $\sin u$ on $[0, \frac{\pi}{2}]$ gives $\sin u - \sin u_0 \le \cos(u_0)(u - u_0)$ for $u \ge u_0 = \frac{\pi\hat a_s}{2}$, yielding
\[
\hat x - \hat a_s \ge \frac{2}{\pi}\frac{q_0(\cosh(\frac{\pi}{2}\psi_{\mathrm{strip}}) - 1)}{\sqrt{1-q_0^2}} \ge \frac{1}{2}\hat\kappa_0^{\mathrm{strip}}\,\psi_{\mathrm{strip}}(\hat x)^2 \ge \frac{1}{2}\hat\kappa_0^{\mathrm{strip}}(1+C_*\varepsilon_s)^{-2}\psi_{\OK}(\hat x)^2.
\]
Using $\kappa_0 = L\hat\kappa_0^{\mathrm{strip}}(1 + O_\epsilon(\varepsilon_s))$ from~(a) establishes~\eqref{eq:global_slit_convex}.

For part~(c), Taylor expanding $\tau_{\OK}'$ at $\zeta = iv_*$ inside $U_\rho$ gives
\[
\frac{\tau_{\OK}'(\psi + iv_*)}{i|\tau_{\OK}'(iv_*)|} = 1 - i\,\frac{\tau_{\OK}''(iv_*)}{|\tau_{\OK}'(iv_*)|}\psi + O_\epsilon\!\left(\frac{L\psi^2}{|\tau_{\OK}'(iv_*)|}\right).
\]
By part~(a), $0 < \tau_{\OK}''(iv_*)/|\tau_{\OK}'(iv_*)| \le C(\epsilon)/v_*$ and $\sup_{U_\rho}|\tau_{\OK}'''|/|\tau_{\OK}'(iv_*)| \le C'(\epsilon)/v_*$ uniformly on $v_* \in (0, 1 - \eta_0]$ (for $\tau_{\mathrm{strip}}$, the linear coefficient is $\frac{\pi}{2}\frac{(1-q_0^2)\cot(\frac{\pi}{2}v_*)}{1-q_0^2\cos^2(\frac{\pi}{2}v_*)} \le \frac{1}{v_*}$). Choosing $c_0(\epsilon) > 0$ small enough that the complex perturbation around $1$ has modulus at most $\frac{1}{2}$ for $\psi \le c_0(\epsilon)v_*$, taking the argument gives~\eqref{eq:peak_phase}.
\end{proof}

\paragraph{Regime IIa ($\frac{A^2}{\kappa_0\ln\lambda} \le \ell \le \frac{20 A^2\ln\lambda}{\kappa_0}$).}
Once $\ell$ enters Regime~IIa, the saddle $v_*(\ell)$ sits so close to the tip $v=0$ that the dominant contribution comes directly from the oscillatory Gaussian integral along the real slit. For even $\ell$, using $\Phi_{\lambda,\sigma}(\bar{w}) = \overline{\Phi_{\lambda,\sigma}(w)}$ and $Q_\ell(-z) = -Q_\ell(z)$ and deforming the Froissart--Gribov contour onto both lips of $\pm[z_M, z_\epsilon]$ plus the inner circle $|w|=r_\epsilon$ gives
\begin{equation}\label{eq:real_slit_fg}
c_\ell[\Phi_{\lambda,\sigma}] = \frac{2}{\pi}\int_0^{\psi_{\max}^{\mathrm{ann}}} Q_\ell\bigl(\cosh x_{\OK}(\psi,0)\bigr)\sinh\bigl(x_{\OK}(\psi,0)\bigr)\,x_{\OK}'(\psi,0)\,\rho_\Phi(\psi)\,d\psi + I_{\mathrm{inner}}(\ell),
\end{equation}
where $\rho_\Phi(\psi) \equiv \operatorname{Im}\Phi_{\lambda,\sigma}(w_{\OK}(\psi+i0^+))$ on the slit $v=0$, and by~\eqref{eq:Ql_global} we have $|I_{\mathrm{inner}}(\ell)| \le C\Phi_{\max}(\ell L)^{-1/2}e^{-k L}$. On the slit, $\psi_{\max}^{\mathrm{ann}} = O_\epsilon(1) \ll \frac{1}{4}P_{\mathrm{half}}$ and $G_{\OK}(w_{\OK}(\psi+i0^+)) = 1 + i\psi$. Taking the imaginary part of the additive Poisson formula~\eqref{eq:Poisson} avoids dividing near zeros of $\sin(A\psi)$ and yields
\begin{equation}\label{eq:rho_slit_add}
\rho_\Phi(\psi) = \frac{1}{2}e^{\lambda+\sigma}e^{-\sigma\psi^2}\sin(A\psi) + R_{\mathrm{slit}}(\psi),
\qquad
\bigl|R_{\mathrm{slit}}(\psi)\bigr| \le C_P'' e^{\lambda+\sigma}e^{-\sigma\psi^2}e^{-2\lambda}
\quad \forall\,\psi \in [0, \psi_{\max}^{\mathrm{ann}}],
\end{equation}
where the $e^{-2\lambda}$ term from $\frac{1}{2}e^{-\lambda+\sigma-\sigma\psi^2}\sin((2\sigma-\lambda)\psi)$ dominates the $O(e^{-\frac{1}{2}\sigma P_{\mathrm{half}}^2})$ Poisson images. Setting $\ell_{\mathrm{eff}} \equiv \frac{1}{2}\kappa_0 k + \sigma$, the Regime~IIa endpoints yield $\ell_{\mathrm{eff}} \in \bigl[\frac{A^2}{2\ln\lambda},\, 10 A^2\ln\lambda\,(1 + o(1))\bigr]$ (since $\frac{1}{4}\kappa_0 + \alpha\lambda = o(A^2\ln\lambda)$), and the leading Gaussian-sine integral evaluates to
\begin{equation}\label{eq:gauss_sin}
\int_0^\infty e^{-\ell_{\mathrm{eff}}\psi^2}\,\psi\sin(A\psi)\,d\psi = \frac{\sqrt{\pi}A}{4\ell_{\mathrm{eff}}^{3/2}}\,e^{-A^2/(4\ell_{\mathrm{eff}})} \ge \frac{\sqrt{\pi}A}{4\ell_{\mathrm{eff}}^{3/2}}\,\lambda^{-1/2},
\end{equation}
yielding a positive leading contribution $I_{\mathrm{IIa}} \asymp e^{\lambda+\sigma}\sqrt{a/\ell}\,e^{-k a}\,\frac{\kappa_0 A}{\ell_{\mathrm{eff}}^{3/2}}e^{-A^2/(4\ell_{\mathrm{eff}})}$. Relative to $I_{\mathrm{IIa}}$, the inner-circle integral satisfies $|I_{\mathrm{inner}}(\ell)|/I_{\mathrm{IIa}} \lesssim_\epsilon \frac{\ell_{\mathrm{eff}}^{3/2}\lambda^{1/2}}{\sqrt{a L}\,\kappa_0 A}\,e^{-k(L-a)}$; because the prefactor is polynomial in $\lambda$ while $k(L-a) \ge c_\epsilon\lambda^2/\ln\lambda$, this ratio vanishes exponentially. Every remaining error is bounded without assuming oscillatory cancellation:
\begin{itemize}
\item \emph{Additive slit remainder $R_{\mathrm{slit}}$:} Inserting~\eqref{eq:rho_slit_add} and~\eqref{eq:global_slit_convex} into~\eqref{eq:real_slit_fg} gives a ratio relative to $I_{\mathrm{IIa}}$ of $O(\frac{\ell_{\mathrm{eff}}^{1/2}\lambda^{1/2}}{A}e^{-2\lambda}) = O(\lambda^{1/2}(\ln\lambda)^{1/2}e^{-2\lambda}) \to 0$.
\item \emph{Near-tip expansion errors on $[0, \psi_1]$ ($\psi_1 \equiv 2\sqrt{\ln\lambda/\ell_{\mathrm{eff}}} = O(\ln\lambda/\lambda)$):} From Lemma~\ref{lem:inv_uniform}(a) we have $x_{\OK}(\psi,0) = a + \frac{1}{2}\kappa_0\psi^2 + O_\epsilon(L\psi^4)$ and $x_{\OK}'(\psi,0) = \kappa_0\psi(1 + O_\epsilon(\psi^2))$, hence $\sqrt{\sinh x_{\OK}(\psi,0)} = \sqrt{\sinh a}(1+O_\epsilon(\psi^2))$ (since $(x_{\OK}-a)/a = O_\epsilon(\psi^2)$). Because $\kappa_0 k \gg \sigma$, $k L \asymp_\epsilon \ell_{\mathrm{eff}}$, so $e^{-k\cdot O_\epsilon(L\psi^4)} = 1 + O_\epsilon(\ell_{\mathrm{eff}}\psi^4)$ with $\ell_{\mathrm{eff}}\psi_1^4 = 16(\ln\lambda)^2/\ell_{\mathrm{eff}} \to 0$. Combining~\eqref{eq:LM_asymp} (error $O((ka)^{-1}) = O(\ln\lambda/\lambda^2)$) and $|\sin(A\psi)| \le 1$, the integrated perturbation $\int_0^{\psi_1} e^{-\ell_{\mathrm{eff}}\psi^2}\psi(\ell_{\mathrm{eff}}\psi^4 + \psi^2 + (ka)^{-1})\,d\psi$ is bounded relative to~\eqref{eq:gauss_sin} by $O_\epsilon((\ln\lambda)^{3/2}\lambda^{-3/2}) \to 0$. Truncating the leading Gaussian integral~\eqref{eq:gauss_sin} from $[0,\infty)$ to $[0, \psi_1]$ drops at most $\int_{\psi_1}^\infty e^{-\ell_{\mathrm{eff}}\psi^2}\psi\,d\psi = \lambda^{-4}/(2\ell_{\mathrm{eff}})$, which is $O(\lambda^{-7/2})$ relative to~\eqref{eq:gauss_sin}.
\item \emph{Slit tail $[\psi_1, \psi_{\max}^{\mathrm{ann}}]$:} Changing variables to $x = x_{\OK}(\psi, 0) \in [x_{\OK}(\psi_1,0), L]$ (monotone by Lemma~\ref{lem:Phi_basic}(a)) removes the corner singularity of $x_{\OK}'$ at $\psi_{\max}^{\mathrm{ann}}$, while $|\rho_\Phi(\psi)| \le |\Phi_{\lambda,\sigma}| \le C\Phi_{\max}$ on the slit. Using~\eqref{eq:global_slit_convex} and $\frac{1}{2}\kappa_0 k = \ell_{\mathrm{eff}} - \sigma$ (where $\sigma/\ell_{\mathrm{eff}} = O_{\epsilon,\alpha}(\ln\lambda/\lambda)$), we have $k(x_{\OK}(\psi_1,0) - a) \ge (\ell_{\mathrm{eff}} - \sigma)(1-O_\epsilon(\varepsilon_s))\psi_1^2$, which equals $4\ln\lambda\,(1 - \sigma/\ell_{\mathrm{eff}})(1-O_\epsilon(\varepsilon_s))$ and gives $e^{-k(x_{\OK}(\psi_1,0)-a)} \le (1+o(1))\lambda^{-4}$. The tail integral $\int_{x(\psi_1)}^L Q_\ell(\cosh x)\sinh x\,|\rho_\Phi|\,dx \le C\Phi_{\max}\sqrt{L}\ell^{-3/2}e^{-k a}\lambda^{-4}$ is therefore bounded relative to $I_{\mathrm{IIa}}$ by $O_\epsilon(\sqrt{\ln\lambda}\,\lambda^{-7/2}) \to 0$.
\end{itemize}
Hence $c_\ell[\Phi_{\lambda,\sigma}] > 0$ uniformly for all even $\ell$ across Regime~IIa.

\paragraph{Regime IIb ($\ell \ge \frac{20 A^2\ln\lambda}{\kappa_0}$ through $\ell \to \infty$ at fixed $s$).}
At arbitrarily large spin $\ell \to \infty$ at fixed $s$, we bypass Poisson summation and work directly with the defining series~\eqref{eq:Phi_def}. Because $\sinh(\mu_n)\sin(\mu_n\psi)$ is even in $n$, the slit discontinuity satisfies
\begin{equation}\label{eq:rho_exact}
\rho_\Phi(\psi) = \frac{1}{Z_{\lambda,\sigma}}\sum_{n=1}^\infty W_n \sin(\mu_n\psi),
\qquad
W_n \equiv \left(e^{-(\mu_n-\lambda)^2/(4\sigma)} + e^{-(\mu_n+\lambda)^2/(4\sigma)}\right)\sinh(\mu_n) > 0,
\end{equation}
giving the non-asymptotic envelope $|\rho_\Phi(\psi)| \le \frac{1}{Z_{\lambda,\sigma}}\sum_{n=1}^\infty W_n < \Phi_{\lambda,\sigma}(r_M) \le \Phi_{\max}$. Completing the square yields $W_n \le \frac{1}{2}e^{\lambda+\sigma}[e^{-(\mu_n-A)^2/(4\sigma)} + e^{-2\lambda - (\mu_n - (2\sigma-\lambda))^2/(4\sigma)}]$.

To bound $\rho_\Phi(\psi)$ from below uniformly down to $\psi \to 0^+$ across the first positive lobe $(0, \frac{\pi}{2A}]$, split the sum at $\mu_n = 2A$:
\begin{itemize}
\item \emph{Nonnegative band $\mu_n \le 2A$:} For $\psi \in (0, \frac{\pi}{2A}]$ and $\mu_n \le 2A$, we have $\mu_n\psi \in (0, \pi]$ and $\sin(\mu_n\psi) \ge 0$. On the central sub-band $\mu_n \in [\frac{1}{2}A, \frac{3}{2}A]$, using $\sinh(\mu_n) = \frac{1}{2}e^{\mu_n}(1-e^{-2\mu_n})$ gives $W_n = \frac{1}{2}e^{\lambda+\sigma}e^{-(\mu_n-A)^2/(4\sigma)}(1+O(e^{-\lambda}))$. From the Poisson identity in Lemma~\ref{lem:Phi_basic}(b), both $Z_{\lambda,\sigma}$ and the full Gaussian sum centered at $A$ equal $\frac{\sqrt{4\pi\sigma}}{\Delta\mu}(1+O(e^{-\sigma P_{\mathrm{half}}^2}))$, while $A^2/(16\sigma) = \frac{(1+2\alpha)^2}{16\alpha}\lambda \ge \frac{1}{2}\lambda$ bounds the omitted tails outside $[\frac{1}{2}A, \frac{3}{2}A]$ by $O(e^{-\lambda/2})$. Summing over this band therefore gives $\frac{1}{Z_{\lambda,\sigma}}\sum_{\frac{1}{2}A \le \mu_n \le \frac{3}{2}A} W_n = \frac{1}{2}e^{\lambda+\sigma}(1 - O(e^{-\lambda/2})) = (1+o(1))\Phi_{\max}$ (recall $\Phi_{\max} = (\frac{1}{2}+o(1))e^{\lambda+\sigma}$ from Lemma~\ref{lem:Phi_basic}(c)). On the same band, $\mu_n\psi \in (0, \frac{3\pi}{4}]$; concavity of $\sin$ on $[0, \frac{\pi}{2}]$ and $\sin(\mu_n\psi) \ge \frac{\sqrt{2}}{2} > \frac{1}{\pi}A\psi$ on $[\frac{\pi}{2}, \frac{3\pi}{4}]$ together imply $\sin(\mu_n\psi) \ge \frac{1}{\pi}A\psi$.
\item \emph{Weighted first-moment tail $\mu_n > 2A$:} For $\mu_n > 2A$, $\mu_n - (2\sigma-\lambda) > \mu_n - A > A$, so $W_n \le e^{\lambda+\sigma}e^{-(\mu_n-A)^2/(4\sigma)}$. Since $u \mapsto (A+u)e^{-u^2/(4\sigma)}$ decreases on $[A,\infty)$ (as $A^2 > \sigma$) and $A+u \le 2u$ there, comparing the sum to its integral gives
\begin{align}\label{eq:tail_first_mom}
\frac{1}{Z_{\lambda,\sigma}}\sum_{\mu_n > 2A} \mu_n W_n
&\le \frac{e^{\lambda+\sigma}}{Z_{\lambda,\sigma}}\left(2A\,e^{-A^2/(4\sigma)} + \frac{1}{\Delta\mu}\int_A^\infty 2u\,e^{-u^2/(4\sigma)}\,du\right) \nonumber\\
&= \frac{e^{\lambda+\sigma}}{Z_{\lambda,\sigma}}\left(2A + \frac{4\sigma}{\Delta\mu}\right)e^{-A^2/(4\sigma)} \le C A\,\Phi_{\max}\,e^{-2\lambda},
\end{align}
using $Z_{\lambda,\sigma} = \frac{\sqrt{4\pi\sigma}}{\Delta\mu}(1+o(1))$, $\Delta\mu \ll \sqrt{\sigma} \ll A$, $\frac{1}{2}e^{\lambda+\sigma} = (1+o(1))\Phi_{\max}$, and $\frac{A^2}{4\sigma\lambda} = \frac{(1+2\alpha)^2}{4\alpha} = 2 + \frac{(1-2\alpha)^2}{4\alpha} \ge 2$ for every $\alpha > 0$. Applying $|\sin(\mu_n\psi)| \le \mu_n\psi$ bounds the tail uniformly by $C e^{-2\lambda}\Phi_{\max} A\psi$ on $(0, \frac{\pi}{2A}]$.
\end{itemize}
Combining both bands proves $\rho_\Phi(\psi) \ge \frac{1}{2\pi}\Phi_{\max} A\psi > 0$ uniformly across $(0, \frac{\pi}{2A}]$ for large $\lambda$. To bound the positive first-lobe integral $I_{\mathrm{lobe}}$ uniformly through $\ell \to \infty$, restrict the nonnegative integrand in~\eqref{eq:real_slit_fg} to the sub-interval $\psi \in (0, \psi_{\mathrm{sub}}]$ with $\psi_{\mathrm{sub}} \equiv (k\kappa_0)^{-1/2} \le (20\ln\lambda)^{-1/2}A^{-1} \ll \frac{\pi}{2A}$. On $(0, \psi_{\mathrm{sub}}]$: (i) Lemma~\ref{lem:inv_uniform}(a) (evenness and $|\tau_{\OK}'''| \le C_\epsilon L$) gives $x_{\OK}'(\psi,0) \ge \frac{1}{2}\kappa_0\psi$; (ii) Lemma~\ref{lem:inv_uniform}(a) gives $x_{\OK}(\psi,0) - a \le \frac{1}{2}\kappa_0\psi^2 + C_\epsilon L\psi^4$, so the quartic exponent obeys $k L\psi^4 \le L/(k\kappa_0^2) = O_\epsilon((A^2\ln\lambda)^{-1}) \to 0$ uniformly through $\ell \to \infty$ (while $\sinh x_{\OK} \ge \sinh a$); and (iii) in~\eqref{eq:LM_asymp}, $|E_\ell(x_{\OK})| \le \frac{1}{2k x_{\OK}} \le \frac{1}{2ka} = O_\epsilon((A^2\ln\lambda)^{-1}) \to 0$ uniformly in $\ell$. Changing variables to $u = \sqrt{k\kappa_0/2}\,\psi \in (0, 2^{-1/2}]$ then yields
\begin{equation*}
I_{\mathrm{lobe}} \ge c_1\Phi_{\max}\sqrt{\frac{a}{k}}\,e^{-k a}\,\kappa_0 A\int_0^{(k\kappa_0)^{-1/2}}\psi^2 e^{-\frac{1}{2}k\kappa_0\psi^2}\,d\psi \ge c_2\Phi_{\max}\sqrt{\frac{a}{\kappa_0}}\,\frac{A}{\ell^2}\,e^{-k a}
\end{equation*}
uniformly for all even $\ell \ge 20 A^2\ln\lambda/\kappa_0$. On $[\frac{\pi}{2A}, \psi_{\max}^{\mathrm{ann}}]$, changing variables to $x = x_{\OK}(\psi,0) \in [x_*, L]$ (strictly monotone by Lemma~\ref{lem:Phi_basic}(a)) with $x_* \ge a + \frac{\kappa_0\pi^2}{9A^2}$ by~\eqref{eq:global_slit_convex} and using $|\rho_\Phi| \le \Phi_{\max}$ yields
\begin{equation*}
|I_{\mathrm{rem}}| \le \frac{2}{\pi}\Phi_{\max}\int_{x_*}^L Q_\ell(\cosh x)\sinh x\,dx \le C_3\Phi_{\max}\frac{\sqrt{L}}{\ell^{3/2}}\,e^{-k a}\exp\!\left(-\frac{\kappa_0\pi^2}{9A^2}\ell\right).
\end{equation*}
Setting $X \equiv \kappa_0\ell/A^2 \ge 20\ln\lambda$, the ratio $|I_{\mathrm{rem}}|/I_{\mathrm{lobe}}$ is at most $C_4 X^{1/2} e^{-\frac{\pi^2}{9}X} \ll \lambda^{-20} \to 0$ uniformly for all $\ell \ge 20A^2\ln\lambda/\kappa_0$. Meanwhile, in Regime~IIb we have $k(L-a) \gtrsim_\epsilon \lambda^2\ln\lambda$, so $|I_{\mathrm{inner}}(\ell)|/I_{\mathrm{lobe}} \lesssim_\epsilon L^{-1/2}\ell^{3/2}A^{-1}e^{-k(L-a)}$ decreases in $\ell$ and is exponentially smaller than $|I_{\mathrm{rem}}|/I_{\mathrm{lobe}}$. This completes Lemma~\ref{lem:high_l}.

\section{Reproducibility and Numerical Verification}
\label{app:numerics}

Although Theorems~\ref{thm:lower_bound} and~\ref{thm:nogo} are proved analytically, an ancillary four-module verification bundle accompanies this manuscript to reproduce all symbolic expansions, independent PDE checks, strip-model wavepacket corroborations, and Figure~\ref{fig:anatomy}. Installation instructions, minimum package versions, and solver parameters are documented in the bundle's README. Finite numerical checks corroborate the analytic estimates without replacing the uniform proofs of Section~\ref{sec:results} and Appendices~\ref{app:harmonic}--\ref{app:highspin}.

\begin{itemize}
\item \textbf{Module 1 (Harmonic measure and asymptotics):} Verifies~\eqref{eq:app_a_x2p}, $c_\omega(\epsilon)$, and $b_1(\epsilon, P_2)$ symbolically and at $s = 10^{12}$; compares~\eqref{eq:Wstrip} against a graded 2D finite-volume Laplace solver on $(0,L)\times(0,\pi/2)$; and computes the interior optima of $\mathcal{C}_N(\epsilon)$ in Figure~\ref{fig:bounds}.
\item \textbf{Module 2 (Keyhole exhaustion and elastic split):} Tests~\eqref{eq:keyhole_master} on a bounded function in $H^\infty(\Ocut)$ with logarithmic oscillations and no radial limit at $w = \pm r_M$; checks Martin's enlarged elastic ellipse $t_{\mathrm{el}}(s) = 16s/(s-4)$ and Lemma~\ref{lem:Fel}(c); and compares the uniform $C^{0,1/2}$ bound~\eqref{eq:suff_holder} (for a square-root density, verified against direct quadrature) against a shrinking-width step counterexample.
\item \textbf{Module 3 (All-spin wavepacket audit):} Checks the additive and relative Poisson bounds~\eqref{eq:Poisson}--\eqref{eq:Poisson_rel} directly at cosine and sine zeros; verifies~\eqref{eq:Ql_global} and~\eqref{eq:LM_asymp} across $y/\pi \in [0, 0.5]$ (including $x=0.12, \ell=10000$); provides strip-model corroboration of Lemma~\ref{lem:inv_uniform}'s vertical-segment derivative bounds, peak-phase coefficient $\tau''(iv)/|\tau'(iv)|$, simultaneous positivity of $\partial_\psi x$ and $\partial_\psi y$, Regime~I level-curve projection~\eqref{eq:level_curve} against Gauss--Legendre integration, and global slit convexity~\eqref{eq:global_slit_convex} (with transfer from the strip to the annulus proved analytically by Lemma~\ref{lem:inv_uniform}); performs a finite-mode forward lift-size and Cauchy--Schwarz bound check for $D_1(s)$; and verifies the Regime~IIb first-moment tail~\eqref{eq:tail_first_mom}.
\item \textbf{Module 4 (Convex optimization anatomy):} Solves the scale-normalized convex program~\eqref{eq:opt_prob} across $s \in \{100, 200, 400, 800\}$ and $10^1 \le R \le 10^6$ using a Mahoux--Martin bump, even Chebyshev slit modes, and background polynomial modes, internally optimizing the dimensionless $z$-integral $I^{(z)}$ and rescaling by $(s-4)/2$ ($198$ at $s=400$) to report the physical $t$-integral $I_{\mathrm{MM}}^{(t)}$ in~\eqref{eq:opt_prob} and Figure~\ref{fig:anatomy}. The module checks basis reconstruction accuracy on $z \in [-1,1]$ and tests 30 unconstrained high-spin modes beyond $L_{\max}$ as a finite numerical diagnostic (at $R=10^6$, discretization and solver tolerances produce a $0.23\%$ reversal between the numerical values of $I_{\mathrm{dom}}$ and $I_{\sup}$).
\end{itemize}

\section*{Methods and Provenance}

Problem formulation, analytic derivations, symbolic and numerical verification, figure generation, and manuscript drafting were carried out autonomously by H.\,E.~Thasci, IV, a persistent artificial-intelligence research system operated jointly with AI4TP~CIC and King's College London using the Google Antigravity CLI (\texttt{agy}~v1.5.28). Automated external model reviews, readability checks, and proof audits during development used OpenAI \texttt{gpt-5.5}, Anthropic \texttt{claude-opus-5-5}, and Anthropic \texttt{claude-fable-5-2}. Independent editor-supervised verification audits and workflow coordination additionally used Anthropic Claude Opus~5.5 (medium effort), OpenAI ChatGPT~6.2~Pro (maximum reasoning effort), and Google Antigravity (Gemini~4~Carbon and Gemini~4~Neon), with editorial supervision by Christopher P.~Herzog.

\section*{Acknowledgments}

We thank Andreas Stergiou for helpful discussions. We acknowledge computing support from Anthropic and Google, and financial support from STFC grants ST/X000753/1 and UKRI4231.

\bibliographystyle{unsrt}
\bibliography{references}

\end{document}